\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype,xcolor}
\usepackage[colorlinks=true,allcolors=magenta,linkcolor=blue,citecolor=magenta,
  bookmarksnumbered,
  pdftitle={Small level spacings and long-distance correlations in disordered spin chains of fixed finite range},
  pdfauthor={Matthew Rosenzweig}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\defeq}{\coloneqq}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\cH}{\mathcal H}

\newcommand{\Id}{\mathbf 1}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\pr}[1]{\ket{#1}\!\bra{#1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\gap}{gap}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\Cov}{Cov}

\DeclareMathOperator{\tr}{tr}
\newcommand{\e}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\allowdisplaybreaks[2]
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\T}{^{\mathsf T}}
\newcommand{\rev}{\mathcal C}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\sgn}{sgn}

\title[Small level spacings and long-distance correlations]{Small level spacings and
long-distance correlations\\ in disordered spin chains of fixed finite range}
\author[M. Rosenzweig]{Matthew Rosenzweig}
\thanks{I am an ``author'' in the armchair sense. I directed the work,
and OpenAI's Astra-6.3 wrote the paper.}
\thanks{M.R. was supported by NSF grants DMS-2441170, DMS-2345533, and
DMS-2342349. This work was supported in part by a grant of access to
OpenAI models through the ChatGPT for Academic Researchers program.}
\address{Matthew Rosenzweig, Carnegie Mellon University,\newline
Department of Mathematical Sciences, Pittsburgh, PA}
\email{mrosenz2@andrew.cmu.edu}
\urladdr{\url{https://matthewrosenzweigwork-max.github.io/}}
\date{December 31, 2026}

\begin{document}
\begin{abstract}
Does sufficiently strong independent disorder imply rapid decay of connected
correlations in the eigenstates of a quantum spin chain if the interaction has fixed
finite range?

We give a negative answer even for a translation-covariant interaction preserving the
total magnetization. For this interaction, two distant translates of a fixed bond
observable have nearly maximal matrix elements between the same two eigenstates,
exponentially close in energy. The distance between the bonds is at least half the
length of the chain. The deficit in the absolute connected correlation in each
eigenstate is comparable to the reciprocal of the logarithm of the chain length. Our
lower bound for the probability of this event decays more slowly than every stretched
exponential. For even lengths, both eigenstates can be taken to have zero
magnetization.

The same interaction violates limited level attraction. Indeed, we obtain a similar
lower bound for the probability that the minimum level spacing falls below any
prescribed exponentially small scale in the length of the chain.

What if we choose the eigenstate at random? For each sufficiently large chain length,
we construct an interaction of fixed finite range that may depend on position and on
the length of the chain. As before, we obtain an event whose probability admits a
lower bound decaying more slowly than every stretched exponential. On this event,
the probability of sampling an eigenstate exhibiting such long-distance correlations
is bounded below by an inverse power of the chain length. This holds both for uniform
sampling and for sampling with Gibbs weights at any fixed positive temperature.
A single interaction on the half-line gives the same conclusions along a sequence
of increasing chain lengths.

We also give lower bounds for the commutator of the two observables at each
prescribed time above an exponential threshold. Finally, we give two examples of
failure of limited level attraction in which each allowed transition flips a single
spin.
\end{abstract}
\maketitle

\section{Introduction}

Consider a chain of spin-$1/2$ particles in a random longitudinal field whose values
at the sites are independent and uniformly distributed on $[0,1]$. In the absence of
interactions, the spectrum is almost surely simple and every eigenstate is a product
state. In particular, the connected correlation of any two observables with disjoint
supports vanishes.

What happens to these correlations if we turn on a weak interaction, each term of
which acts on a bounded number of consecutive spins? For instance, let $A$ be the
product of the $z$-components of two neighboring spins near one end of the chain and $B$
its translate near the other end. How large can their absolute connected correlation
be, on average over the disorder, if we are free to choose the eigenstate? What if we
choose the eigenstate uniformly at random?

For a chain of fixed length, simplicity of the unperturbed spectrum implies that both
quantities tend to zero with the strength of the interaction. How rapidly do they
decay with the distance between the bonds if we fix the strength of the interaction,
however small?

Imbrie's assumption of \emph{limited level attraction} \cite{I} bounds the
probability of small level spacings. Under this assumption and for sufficiently weak
interactions, De Roeck, Hannani, and Huveneers \cite{DHH} proved that the disorder
average of the maximum over eigenstates decays stretched exponentially in the
distance between the bonds. Can one dispense with this assumption for interactions of
fixed finite range?

A small spacing by itself tells us little about correlations. Indeed, in the absence
of interactions, all $2^n$ energies of $n$ spins lie in $[-n,n]$, so some two differ
by at most $2n/(2^n-1)$, yet the correlations vanish.

To see how a large correlation can arise, let $\mathcal E_n$ be an orthonormal
eigenbasis. For $\psi\in\mathcal E_n$ and any two self-adjoint observables $A,B$, we
have
\begin{equation}\label{e:sum}
 \Cov_\psi(A,B)\defeq\ip{\psi}{AB\psi} -\ip{\psi}{A\psi}\ip{\psi}{B\psi}
 =\sum_{\substack{\phi\in\mathcal E_n\\\phi\ne\psi}}
 \overline{\ip{\phi}{A\psi}}\ip{\phi}{B\psi}.
\end{equation}
Suppose, for a moment, that $A\psi$ and $B\psi$ are, up to phases, elements of this
basis distinct from $\psi$. If the two elements coincide, the absolute connected
correlation is one. If they are distinct, it is zero.

To quantify this observation, suppose that $A$ and $B$ are contractions and $|\ip{\psi'}{A\psi}|\ge1-\e$
for some $\psi'\ne\psi$ in this basis and $0<\e<1/2$. Then,
\begin{equation}\label{e:remainder}
 \sum_{\phi\ne\psi,\psi'}|\ip{\phi}{A\psi}|^2
       \le 1-(1-\e)^2\le 2\e.
\end{equation}
If $|\ip{\psi'}{B\psi}|\ge1-\e$ for the \emph{same} $\psi'$, then the sum of the
moduli of the terms in \eqref{e:sum} with $\phi\ne\psi'$ is at most $2\e$ by
Cauchy--Schwarz and \eqref{e:remainder} applied to both observables. Thus,
\begin{equation}
 |\Cov_\psi(A,B)|\ge (1-\e)^2-2\e\ge1-4\e.
\end{equation}
If, instead, $|\ip{\psi''}{B\psi}|\ge1-\e$ for a third eigenstate $\psi''\in\mathcal E_n$,
then \eqref{e:remainder} applied to $B$ gives $|\ip{\psi'}{B\psi}|\le\sqrt{2\e}$.
Separating the term indexed by $\psi'$ in \eqref{e:sum} and using Cauchy--Schwarz
again, we obtain
\begin{equation}
 |\Cov_\psi(A,B)|
 \le |\ip{\psi'}{B\psi}|
    +\left(\sum_{\phi\ne\psi,\psi'}|\ip{\phi}{A\psi}|^2\right)^{1/2}
 \le 2\sqrt{2\e}.
\end{equation}

We construct a translation-covariant interaction of fixed finite range for which the
two bond observables can have nearly maximal matrix elements between the \emph{same}
two eigenstates, exponentially close in energy. However weak the interaction, our
lower bound on the probability of this event decays more slowly than any stretched
exponential in the distance between the bonds. Thus, no stretched exponential upper
bound holds for the disorder average of the maximum. With a second,
position-dependent interaction, we obtain the same conclusion for the uniform average
over eigenstates. In both examples, we choose the interaction before sampling the
disorder.

\subsection{The model and limited level attraction}

We consider a chain of $n$ spins with free boundary conditions. Following De Roeck,
Hannani, and Huveneers \cite[(1.2)]{DHH}, we take the Hamiltonian on $\cH_n\defeq(\C^2)^{\otimes n}$
to be
\begin{equation}\label{e:H}
 H_n=\sum_{x=1}^n h_x Z_x+
        \sum_{I\subseteq[1,n]}\gamma^{|I|}\xi_I W_I.
\end{equation}
Here, $[1,n]\defeq\{1,\ldots,n\}$, the second sum is over nonempty intervals of $[1,n]$,
and $0<\gamma\le1$. We denote by $X_x,Y_x,Z_x$ the Pauli matrices acting on the $x$-th
factor, where $Z=\diag(1,-1)$, $X$ interchanges the two basis vectors, and $Y=\ii XZ$.
We call the joint eigenbasis of the $Z_x$ the \emph{spin basis}. For even $n$, we
call the kernel of $\sum_{x=1}^n Z_x$ the \emph{neutral sector}.

For each nonempty interval $I$, we fix a deterministic self-adjoint contraction $W_I$
supported in $I$. The fields $h_x$ and the amplitudes $\xi_I$ are mutually
independent and uniformly distributed on $[0,1]$. In particular, $h_x$ and $\xi_{\{x\}}$
are independent. All the entries of $W_I$ are multiplied by the \emph{same} random
variable $\xi_I$.

The interaction has \emph{range at most $R$} if $W_I=0$ for $|I|>R$. It is
\emph{translation-covariant} if $W_{I+x}$ is the translate of $W_I$ by $x$ sites
whenever $I,I+x\subseteq[1,n]$. Thus, translation covariance is a property of the
deterministic matrices $W_I$.

Throughout, $c,C$ denote positive numerical constants which may vary from line to
line. Subscripts indicate dependence on parameters. We write $a\asymp b$ if $cb\le a\le Cb$.
All logarithms are natural.

For each nonempty interval $J\subseteq[1,n]$, we define $H_J$ on $(\C^2)^{\otimes |J|}$
by restricting the sums in \eqref{e:H} to $x\in J$ and $I\subseteq J$, respectively.
Denote by $\gap H_J$ the minimum spacing between successive eigenvalues of $H_J$,
counted with multiplicity. Imbrie's assumption of \emph{limited level attraction}
\cite[(1.3)]{I}, in the form of \cite[Assumption~1]{DHH}, is that there exist $0<C_0<\infty$
and $\nu>0$, independent of $n$ and $J$, such that
\begin{equation}\label{e:lla}
 \PP(\gap H_J<\e)\le C_0^{|J|}\e^\nu
       \qquad(J\subseteq[1,n]\text{ a nonempty interval},\ \e>0).
\end{equation}
For a single translation-covariant interaction in all volumes, the law of the
spectrum of $H_J$ depends only on $|J|$. Thus, it suffices to verify \eqref{e:lla} on
the full chain for every $n$.

The small spacings observed above for noninteracting spins are consistent with
\eqref{e:lla}. Indeed, suppose more generally that the $W_I$ are diagonal in the spin
basis (cf.~\cite[Section~1]{R}). Given two distinct spin configurations on $J$, fix a
site $x$ at which they differ. Conditionally on all the disorder except $h_x$, the
difference of their energies is an affine function of $h_x$ of slope $\pm2$. Hence,
the probability that its absolute value is less than $\e$ is at most $\e$. Summing
over pairs, we obtain
\begin{equation}
 \PP(\gap H_J<\e)\le\binom{2^{|J|}}{2}\e\le 4^{|J|}\e.
\end{equation}

Suppose that \eqref{e:lla} holds. For $\gamma$ sufficiently small, depending on $C_0,\nu$,
De Roeck, Hannani, and Huveneers \cite[Theorem~1]{DHH} construct a quasi-local
unitary diagonalizing $H_n$. In particular, for two observables $A,B$ whose supports
are separated by an interval of $d$ sites, \cite[Corollary~2, (1.12)]{DHH} gives
\begin{equation}\label{e:upper}
 \EE\max_{\psi\in\mathcal E_n}|\Cov_\psi(A,B)|
        \le C\norm A\norm B\gamma^{c d^\alpha},
\end{equation}
where $c,C>0$ and $\alpha\in(0,1)$ depend only on $C_0,\nu$. In the almost sure bound
\cite[(1.11)]{DHH}, the decay is exponential in the number of sites of the separating
interval outside a random set. By \cite[(1.10)]{DHH}, at least $d/2$ sites contribute
to this decay except on an event of probability at most $\gamma^{c'd^\alpha}$ for
some $c'>0$.

In \cite[Theorem~1.1]{R}, we give two examples of translation-covariant
interactions of unbounded range preserving the total magnetization for
which \eqref{e:lla} fails. In the first, the left-hand side of
\eqref{e:upper} decays exponentially in $d$. In the second,
\eqref{e:upper} fails even if we replace the maximum by the uniform
average over the eigenstates. The same conclusions hold in the neutral
sector for even $n$. Thus, the failure of \eqref{e:lla} alone does not
imply the failure of \eqref{e:upper}.

In both examples, a single term of the interaction can couple two spin
configurations differing at arbitrarily distant sites. Here, we show that
\eqref{e:lla} can fail even at fixed finite range. As announced in \cite[p.~2]{R}, we also construct a single
translation-covariant interaction of fixed finite range for which
\eqref{e:lla} and \eqref{e:upper} fail simultaneously.

\newpage
\subsection{Statement of the main results}

We first give a quantitative example for the spacings alone.
Almost sure simplicity holds in all our examples. We include the elementary argument
below to clarify the distinction between simplicity at fixed length and a spacing
estimate uniform in the length.

\begin{theorem}\label{t:main}
There is one real symmetric contraction $W$ on $28$ spins, commuting with total
$Z$-magnetization, for which the following holds. Take $W_I$ to be its
translate when $|I|=28$ and zero otherwise. For every $0<\gamma\le1$, every
even $m\ge2$, every $n\ge14(m+1)$, and every $0<q\le1/2$, put $r=\gamma^{28}/4$. Then,
\begin{equation}\label{e:bound}
 \PP\left(\gap H_n<r q^{2^m}\right)
 \ \ge\ (2m)^{-m}\left(\frac{q r}{1000m\,14(m+1)}\right)^{14(m+1)} .
\end{equation}
For even $n$, \eqref{e:bound} also holds for the restriction
to the neutral sector. For each finite length, the spectrum is
almost surely simple.
\end{theorem}

In particular, taking $n=14(m+1)$ and $q=(\e/r)^{1/2^m}$ gives,
for $\e>0$ sufficiently small,
\begin{equation}\label{e:power}
 \PP(\gap H_n<\e)\ge c_{m,\gamma}\e^{14(m+1)/2^m}.
\end{equation}
Thus, there is no $\nu>0$ for which one has
\begin{equation}\label{e:weak}
 \PP(\gap H_J<\e)\le C_{|J|}\e^\nu
\end{equation}
uniformly in the volumes and their subintervals, even allowing
\emph{arbitrary} finite prefactors depending on the length.
Indeed, given $\nu>0$, fix an even $m$ so large that $14(m+1)/2^m<\nu$. At the
\emph{fixed} length $n=14(m+1)$, \eqref{e:power} gives
\begin{equation}
 \frac{\PP(\gap H_n<\e)}{\e^\nu}
 \ge c_{m,\gamma}\e^{14(m+1)/2^m-\nu}\xrightarrow[\e\downarrow0]{}\infty.
\end{equation}
In Section~\ref{s:range28}, we also show how to
replace $14(m+1)$ in the exponent in \eqref{e:power} by $9(m+1)$.
The failure of \eqref{e:weak} persists if we fix all
amplitudes at arbitrary strictly positive values, in particular, if $\xi_I=1$ for
every $I$ (Remark~\ref{r:cond}).

We return to the random amplitudes. There is a second consequence
of \eqref{e:bound} which does not follow from \eqref{e:power}
alone. For $u\ge2$, take $q=1/2$
and the smallest positive even $m$ with $2^m\log2\ge u$.
Then $r2^{-2^m}\le e^{-u}$ and $m\le C\log(2+u)$. For $n\ge14(m+1)$,
taking logarithms in \eqref{e:bound} gives
\begin{equation}
 \begin{aligned}
 -\log\PP(\gap H_n<e^{-u})
 &\le m\log(2m)+14(m+1)\log\frac{28000m(m+1)}{r}\\
 &\le Cm(1+\log m+|\log\gamma|).
 \end{aligned}
\end{equation}
Consequently,
\begin{equation}\label{e:exp}
 \PP(\gap H_n<e^{-u})
 \ge \exp\big[-C\log(2+u)(1+|\log\gamma|+\log\log(3+u))\big]
\end{equation}
whenever $n\ge C\log(2+u)$. Thus, for every fixed $a>0$ and
all sufficiently large $n$,
\begin{equation}\label{e:all}
 \PP(\gap H_n<e^{-an})\ge \exp(-C_{a,\gamma}\log n\log\log n).
\end{equation}
Under \eqref{e:lla}, the probability in \eqref{e:all} would be
exponentially small in $n$ for $a\nu>\log C_0$. See
\cite[Section~5, (5.1)--(5.2)]{I} and \cite[(11.6)--(11.7)]{DHH}
for the role of this scale.

Imbrie \cite[(5.8)]{I} also considers the weaker bound
\begin{equation}
 \PP(\gap H_n<\widetilde\e^{\,n})
 \le\widetilde\e^{\,\nu(1+c_4(\log n)^2)}
\end{equation}
for $\widetilde\e>0$ sufficiently small and some $\nu,c_4>0$.
Here, even if we fix $\widetilde\e=e^{-a}$ and allow $\nu,c_4$ to
depend on $a$ and $\gamma$, this bound fails. Indeed, by \eqref{e:all},
\begin{equation}
 \log\frac{\PP(\gap H_n<e^{-an})}{e^{-a\nu(1+c_4(\log n)^2)}}
 \ge a\nu(1+c_4(\log n)^2)-C_{a,\gamma}\log n\log\log n
 \xrightarrow[n\to\infty]{}+\infty.
\end{equation}
In \cite[Section~2.4, (2.24)--(2.25)]{R}, we took
$\widetilde\e=e^{-n}$ to rule out a bound uniform in $\widetilde\e$.
For fixed $a$, the lower bound in \cite[(1.4)]{R} is of the form
$e^{-C_{a,\gamma}(\log n)^2}$ and does not give the preceding conclusion.

Borgnia et al.\ \cite[Definition~I.23, (I.44)]{BFG} consider an
upper bound of the form $C_k n^{-k}$ at a single scale $e^{-an}$,
uniformly in the location of the interval. The lower bound in
\eqref{e:all} alone does not preclude such an estimate for some
$a>0$ and every $k>0$. Indeed, for fixed $a,\gamma$ and $k>0$,
\begin{equation}
 n^k e^{-C_{a,\gamma}\log n\log\log n}
 =n^{k-C_{a,\gamma}\log\log n}\xrightarrow[n\to\infty]{}0 .
\end{equation}

Why consider an inverse power at a single scale? Suppose that the
disorder is stationary, the boundary conditions are fixed, and the
chain admits local integrals of motion in the sense of
\cite[Definition~I.6, $k=\infty$]{BFG}. Fix $a>0$. By
\cite[Definition~I.24 and Theorem~I.20, (I.53)]{BFG}, this property
persists under every measurable family of Hermitian perturbations of
norm at most $e^{-an}$ if and only if, for some $0<s<a$, the preceding
upper bound holds at scale $e^{-sn}$ for every $k>0$. Thus, \eqref{e:all} alone
does not decide the question of stability. For a mixed-field Ising
chain with a particular distribution of weak bonds, Borgnia et al.\
\cite[Theorem~II.1]{BFG} construct local integrals of motion without
assuming limited level attraction.

For the correlations, put
\begin{equation}\label{e:bonds}
              A_b\defeq Z_b Z_{b+1},\qquad 1\le b<n.
\end{equation}
\begin{theorem}\label{t:cov}
There exists a single real symmetric contraction $W$ on $72$
spins preserving the total $Z$-magnetization with the following
properties. Take $W_I$ to be its translate for $|I|=72$ and zero
otherwise. There are deterministic bond indices $i,j$ depending
only on $n$, with $j-i\ge n/2$, such that for every fixed
$0<\gamma\le 1$ and all sufficiently large $n$, with probability
at least
\begin{equation}\label{e:prob}
                    \exp(-C_\gamma\log n\log\log n),
\end{equation}
there are two normalized eigenstates $\psi,\psi'$ of energies
$E_\psi>E_{\psi'}$ satisfying
\begin{align}
 e^{-C_\gamma n}&\le E_\psi-E_{\psi'}\le e^{-c_\gamma n},\label{e:split}\\
 \frac{c_\gamma}{\log n}&\le 1-|\ip{\psi'}{A_b\psi}|\le\frac{C_\gamma}{\log n}
                       \qquad (b=i,j),\label{e:matrix}\\
 \frac{c_\gamma}{\log n}
       &\le 1-|\Cov_\phi(A_i,A_j)|\le\frac{C_\gamma}{\log n}
          \qquad(\phi=\psi,\psi').\label{e:cov}
\end{align}
For this same $W$, \eqref{e:all} holds for every fixed $a>0$.
Moreover, there is no $\nu>0$ for which
$\PP(\gap H_n<\e)\le C_n\e^\nu$ for all $n$ and $\e>0$ with
finite $C_n$. All these assertions hold also upon restriction
to the neutral sector for even $n$.
\end{theorem}

We do not assert that the two levels are consecutive. We prove
\eqref{e:all} for the same interaction using a different invariant
subspace. The two events need not coincide. For a numerical study
of resonances and the minimum spacing in a Floquet circuit, see
Morningstar et al.\ \cite[Fig.~14 and (35)]{MCKLH}.

The lower bounds for the
deficits in \eqref{e:matrix}--\eqref{e:cov} are specific to the
states we exhibit. In particular, we claim no such lower bound
for the deficit at a maximizer. For the particular pairs we construct, the deficit in
\eqref{e:cov} is, to leading order, the sum of the two deficits in \eqref{e:matrix}
(see \eqref{e:deficitidentity} below). The upper bound in \eqref{e:cov} gives
\begin{equation}\label{e:maximum}
 \PP\left(\max_{\phi\in\mathcal E_n}|\Cov_\phi(A_i,A_j)|
       \ge1-\frac{C_\gamma}{\log n}\right)
 \ge \exp(-C_\gamma\log n\log\log n).
\end{equation}
Since $j-i-2\ge n/2-2$, this precludes \eqref{e:upper} without
\eqref{e:lla} for every fixed $0<\gamma<1$.

In numerical work on the random-field XXZ chain, Colbois, Alet, and
Laflorencie \cite[Sections~III.B and IV.B of the preprint]{CAL}
found that, at intermediate disorder, rare large longitudinal
correlations substantially affect the average. In the random-field
Heisenberg chain, Laflorencie, Colbois, and Alet \cite{LCA} identified
nearly degenerate pairs of eigenstates with large correlations
between distant sites.

To compare with \eqref{e:matrix}--\eqref{e:cov}, consider two spin
configurations $u,v$ differing at sites $i,j$ and put
\begin{equation}
 \phi_+=\cos(\theta/2)u+\sin(\theta/2)v,\qquad
 \phi_-=-\sin(\theta/2)u+\cos(\theta/2)v,\qquad 0\le\theta\le\pi .
\end{equation}
In our normalization, the calculation in
\cite[Table~I, (9) and (17)--(18) of the preprint]{LCA}
gives
\begin{equation}
 |\ip{\phi_-}{Z_i\phi_+}|=|\ip{\phi_-}{Z_j\phi_+}|=\sin\theta,\qquad
 |\Cov_{\phi_\pm}(Z_i,Z_j)|=\sin^2\theta .
\end{equation}
Thus, the analogue of \eqref{e:deficitidentity} is the identity
$1-\sin^2\theta=2(1-\sin\theta)-(1-\sin\theta)^2$.
If $u,v$ differ at both sites of either bond, then the corresponding
bond observable is scalar on $\operatorname{span}\{u,v\}$, whence
$\Cov_{\phi_\pm}(A_i,A_j)=0$.
In \cite[(19) of the preprint]{LCA}, the sites are selected by the size
of the correlation. Here, we prescribe the bonds before sampling the disorder.

What if we choose the eigenstate at random? In the proof of Theorem~\ref{t:cov}, we
allow a single excitation to move between the two ends of the chain. The invariant
subspace so obtained has dimension polynomial in $n$. Even if every eigenstate in
this subspace satisfied \eqref{e:cov}, a uniformly sampled eigenstate would belong to
it with exponentially small probability. In our next construction, we retain all $2^L$
states of the $L=n-O(\log n)$ intervening spins.

The average over eigenstates in \cite[Theorem~1.1]{I} allows
any normalized weights depending on the energy, as Imbrie specifies
just before the statement of the theorem. In particular, for
$0\le\beta<\infty$, we can take the Gibbs weights
\begin{equation}\label{e:gibbs}
  \pi_\beta(\psi)\defeq\frac{e^{-\beta E_\psi}}{\tr e^{-\beta H_n}},
    \qquad \psi\in\mathcal E_n.
\end{equation}

\begin{theorem}\label{t:gibbs}
One can choose, for each sufficiently large $n$, real symmetric
contractions $W_I$, zero for $|I|>49$, and deterministic bond
indices $i,j$ with $j-i\ge n/2$, independently of $\gamma$ and
$\beta$, with the following property. For every fixed
$0<\gamma\le1$ and $0\le\beta<\infty$, for all sufficiently
large $n$, with probability at least \eqref{e:prob} there is
a set $\mathcal S\subseteq\mathcal E_n$
such that
\begin{equation}\label{e:main}
              \sum_{\psi\in\mathcal S}\pi_\beta(\psi)
                             \ge n^{-C(1+\beta)}.
\end{equation}
Each $\psi\in\mathcal S$ has a partner $\psi'$ satisfying
\eqref{e:split}--\eqref{e:cov}. The pairs may be chosen disjoint.

One can also take a single family $(W_I)_I$ on the positive
half-line and obtain these conclusions along a sequence of initial
intervals. In both cases, \eqref{e:all} holds in the indicated
volumes for every fixed $a>0$. Moreover, for every $\nu>0$,
\eqref{e:weak} fails already for the full volumes, even allowing
arbitrary finite prefactors depending on the length.
\end{theorem}

In particular, at $\beta=0$, the set $\mathcal S$ contains at least
$2^n n^{-C}$ eigenstates. More generally, multiplying the probability
in \eqref{e:prob} by the lower bound in \eqref{e:main}, we see that
with probability at least $\exp(-C_{\gamma,\beta}\log n\log\log n)$
over both choices, the absolute connected correlation in the sampled
eigenstate is at least $1-C_\gamma/\log n$. It follows that
\begin{equation}\label{e:average}
 \EE\sum_{\psi\in\mathcal E_n}\pi_\beta(\psi)
       |\Cov_\psi(A_i,A_j)|\ge\exp(-C_{\gamma,\beta}\log n\log\log n).
\end{equation}
Here, we form the connected correlation in each eigenstate before
averaging its absolute value. The connected correlation in the
mixed Gibbs state is a different quantity. Both the probability in
\eqref{e:prob} and the weight in \eqref{e:main} are allowed to tend
to zero. The interaction in Theorem~\ref{t:gibbs} depends on position.

For his chain, under limited level attraction and for $\gamma>0$
sufficiently small, Imbrie \cite[Theorem~1.1, (1.5)--(1.6)]{I}
bounds both the probability that the maximum in \eqref{e:maximum}
exceeds $\gamma^{(j-i)/3}$ and the left-hand side of
\eqref{e:average} by
\begin{equation}
 (\gamma^\kappa)^{1+c_3(\log(\max\{(j-i)/8,1\}))^2}
 \le e^{-c_\gamma(\log n)^2}
\end{equation}
for some $\kappa,c_3>0$, where we used $j-i\ge n/2$ and $n$ large
in the inequality. Since $\gamma^{(j-i)/3}<1-C_\gamma/\log n$ for
$n$ large and $\log n\log\log n=o((\log n)^2)$, even these rates
fail in our examples by \eqref{e:maximum} and \eqref{e:average},
respectively. As with \eqref{e:all}, these lower bounds leave open the
possibility of decay faster than any inverse power of $j-i$ for
the exceptional probability and the uniform average
(cf.~\cite[Definition~I.8, (I.14)--(I.15)]{BFG}).

\subsection{Time evolution}

The occurrence of the same $\psi'$ in the two estimates
\eqref{e:matrix} also has a dynamical consequence. Write
\begin{equation}
 A_i(t)\defeq e^{\ii tH_n}A_i e^{-\ii tH_n},\qquad
 D(t)\defeq[A_i(t),A_j],\qquad
 \rho_\beta\defeq \frac{e^{-\beta H_n}}{\tr e^{-\beta H_n}}.
\end{equation}

\begin{corollary}\label{t:dyn}
On the events in Theorems~\ref{t:cov} and~\ref{t:gibbs}, for each
of the indicated pairs, with $\omega_\psi\defeq E_\psi-E_{\psi'}$,
\begin{equation}\label{e:sineabs}
 \sup_{t\in\R}
 \left|\,|\ip{\psi}{D(t)\psi}|-2|\sin(\omega_\psi t)|\,\right|
                 \le C_\gamma/\log n.
\end{equation}
\par
Moreover, for some $K_\gamma<\infty$ and every prescribed
$t\ge e^{K_\gamma n}$, the conclusions concerning the pairs in
both theorems hold with the additional requirement
\begin{equation}\label{e:dynamic}
           |\ip{\psi}{D(t)\psi}|\ge 2-C_\gamma/\log n
\end{equation}
on the upper member of each pair. The constants may change,
and the event and the pairs may depend on $t$. For
Theorem~\ref{t:cov}, the assertion about the neutral sector
is preserved.
\end{corollary}

Consequently, for the interaction of Theorem~\ref{t:cov},
\begin{equation}\label{e:normdyn}
 \inf_{t\ge e^{K_\gamma n}}\EE\norm{D(t)}
 \ge \left(2-\frac{C_\gamma}{\log n}\right)
           e^{-C_\gamma\log n\log\log n}.
\end{equation}
For the interactions of Theorem~\ref{t:gibbs}, on the event for
the prescribed time,
\begin{equation}\label{e:squared}
 \tr(\rho_\beta D(t)^*D(t))\ge n^{-C(1+\beta)}
             \left(2-\frac{C_\gamma}{\log n}\right)^2.
\end{equation}
In particular,
\begin{equation}\label{e:avdyn}
 \inf_{t\ge e^{K_\gamma n}}\EE\tr(\rho_\beta D(t)^*D(t))
 \ge n^{-C(1+\beta)}\left(2-\frac{C_\gamma}{\log n}\right)^2
         e^{-C_\gamma\log n\log\log n}.
\end{equation}
The normalized trace of the commutator itself vanishes identically.
For the thermal squared commutator in \eqref{e:squared}, since
$A_i(t)$ and $A_j$ are self-adjoint involutions, we have
\begin{equation}
 \begin{aligned}
 \tr(\rho_\beta D(t)^*D(t))
 &=\tr\big(\rho_\beta(2\Id-A_i(t)A_jA_i(t)A_j-A_jA_i(t)A_jA_i(t))\big)\\
 &=2-2\operatorname{Re}\tr\big(\rho_\beta A_i(t)A_jA_i(t)A_j\big).
 \end{aligned}
\end{equation}
The last trace is the out-of-time-ordered correlator
(cf.~\cite[(5) of the preprint]{HZC} for $\beta=0$).

The order of the infimum and expectation in \eqref{e:normdyn} and
\eqref{e:avdyn} matters, as we explain in Section~\ref{s:dyn}.
For the interaction of Theorem~\ref{t:cov}, put $d=j-i-2$. By
\eqref{e:normdyn}, for every $\mu,\alpha>0$, we have
\begin{equation}
 \begin{aligned}
 e^{\mu d^\alpha}\EE\sup_{t\in\R}\norm{D(t)}
 &\ge e^{\mu d^\alpha}\inf_{t\ge e^{K_\gamma n}}\EE\norm{D(t)}\\
 &\ge \left(2-\frac{C_\gamma}{\log n}\right)
 e^{\mu(n/2-2)^\alpha-C_\gamma\log n\log\log n}
 \xrightarrow[n\to\infty]{}+\infty .
 \end{aligned}
\end{equation}
The same conclusion holds with $\mu(\log d)^2$ in place of
$\mu d^\alpha$, since $\log n\log\log n=o((\log d)^2)$. Thus, a
zero-velocity Lieb--Robinson bound with either rate of decay fails.

For the disordered XY chain, under a dynamical localization hypothesis
on the associated one-particle Hamiltonian, Hamza, Sims, and Stolz
\cite[Theorem~3.2, (3.18) of the preprint]{HSS} prove a zero-velocity
Lieb--Robinson bound with exponential decay. To pass from their
estimate for a single spin to one for a bond, we use
\begin{equation}
 \begin{aligned}
 [Z_i(t)Z_{i+1}(t),A_j]
 &=Z_i(t)[Z_{i+1}(t),A_j]+[Z_i(t),A_j]Z_{i+1}(t),\\
 \norm{D(t)}&\le\norm{[Z_i(t),A_j]}+\norm{[Z_{i+1}(t),A_j]} .
 \end{aligned}
\end{equation}
The time scale in \eqref{e:normdyn} is compatible with a logarithmic
light cone, since the bound in \cite[Theorem~1, (17)]{KCA} grows
linearly in time. We make no assertion about transport.

\subsection{Idea of the proof}

Fix $0<q\le1/2$ and $0<\gamma\le1$. For even $m\ge2$, applying Theorem~\ref{t:main}
to a chain of $14(m+1)$ spins, we obtain
\begin{equation}
 \PP\left(\gap H_{14(m+1)}<r q^{2^m}\right)
 \ge \exp(-C_{\gamma,q}m\log m).
\end{equation}
Thus, to obtain a spacing below $e^{-an}$, it suffices to use $m$ of order $\log n$
and leave the remaining spins fixed. How can one obtain a spacing doubly exponential
in the number of spins involved?

Let $D=2^m$, and let $U_*$ denote the upper shift on $D$ coordinates, numbered from
zero. If $w_j=(-q)^j$, then
\begin{equation}
 (U_*+q\Id)w=q(-q)^{D-1}e_{D-1}.
\end{equation}
Since $\norm w\ge1$, the least singular value of $U_*+q\Id$ is at most $q^D$. The
eigenvalues of the symmetric matrix
\begin{equation}
 \begin{pmatrix}0&U_*+q\Id\\ (U_*+q\Id)\T&0\end{pmatrix}
\end{equation}
are the singular values of $U_*+q\Id$ and their negatives. Hence, at least two lie in $[-q^D,q^D]$.
This is the elementary edge-state calculation for
the Su--Schrieffer--Heeger chain (cf.~\cite[(1.44)--(1.47) of the
preprint]{AOP}). In \cite[Section~2.1, (2.2)]{R}, we used the even and odd combinations
of a spin configuration and its negative as the two copies of a
coordinate. A longitudinal field then contributes just to the
diagonal of the off-diagonal block. The difficulty here is that a
step of the shift written in the spin basis can change spins
throughout the interval.

In Section~\ref{s:counter}, we replace each step by paths of local
transitions. The $D$ coordinates correspond to the successive
values of a binary counter. From each configuration representing
an integer $0\le j<D-1$, we can add one, either preserving or
reversing the orientation of the configuration. For the use of a binary counter
in a translation-invariant nearest-neighbor Hamiltonian, in a
different context, see Gottesman and Irani \cite[Section~5.1]{GI}.
Bausch, Cubitt, Lucia, and Perez-Garcia \cite[Theorem~11 and Remark~12
of the preprint]{BCLP} use a counter to obtain a contribution to the
ground-state energy doubly exponentially small in the length of a
segment. Here, we need two levels in the same invariant subspace to
remain close in the presence of the random fields.

To this end, the signs along the two paths and the fact that they use
the same random amplitudes are essential. Eliminating the intermediate
configurations at zero energy produces the desired shift. A field
perturbation of order $q$ can also produce an entry in the reverse
direction. Its first variation vanishes, and an entry of order
$q^2$ is harmless in the recursion. Applying this construction to cells of $14$ spins,
we prove Theorem~\ref{t:main} in Section~\ref{s:range28}.

For the correlations, we place two counters, each of length $O(\log n)$, at opposite
ends of the chain. On each counter, we construct two almost null vectors of opposite
parity concentrated near the two extreme values of the counter. A diagonal observable
on the last two cells distinguishes
the two extremes. To first approximation,
the energy of the intervening spins depends on the two readings
only through their product. Denote the corresponding term by
$J Z_l Z_r$, where $Z_l,Z_r$ now act on the two sign indices and
$\delta=|J|$ is exponentially small in $n$. The matrix we obtain
on the four vectors is, up to addition of a scalar,
\begin{equation}\label{e:eff}
          F=J Z_l Z_r+\tau_l X_l+\tau_r X_r.
\end{equation}
Here, $\tau_l,\tau_r$ are the two matrix elements between the
almost null vectors on the respective counters.

There are two competing requirements. We want $\tau_l,\tau_r$
small compared to $\delta$, so that the product of the two signs
is nearly constant in a positive-energy eigenstate of $F$. But if
either $\tau_l$ or $\tau_r$ vanishes, the positive eigenvalue is
double. We need to resolve the two eigenvectors in order to show
that each sign has mean zero and that the two bonds couple the
same two levels. In Section~\ref{s:match}, we arrange
$\tau_l,\tau_r\asymp\delta/m$ by varying two field differences on
each counter. The two positive eigenvalues of $F$ are then separated by a distance of
order $\delta/m^2$. In either of the corresponding eigenvectors, the absolute
connected correlation of the two signs differs from one by at most $C/m^2$. Why,
then, is the deficit in Theorem~\ref{t:cov} of order $1/m$? The physical bond in
\eqref{e:bonds} can give the wrong sign on some of the intermediate configurations
visited in adding one. On each counter, we show that the sum of the probabilities of
reading the wrong sign in the two almost null vectors is comparable to $1/m$. This
accounts for the leading term in \eqref{e:deficitidentity}.

It remains to verify the hypotheses of Lemma~\ref{l:four} for
each of the two interactions. In Section~\ref{s:translated}, a
single excitation can travel between the two ends along either
of two paths. The two signs enter in the transitions between these
paths at their ends. We use the largest eigenvalue, separated from
the remaining ones by a constant. In Section~\ref{s:sample}, we
retain the entire space of the intervening spins. We obtain the
requisite dependence on the signs simultaneously for all the
levels of a transverse-field Ising chain. These levels can be
exponentially close to one another. A bound for the norm of the
complementary resolvent loses too much. We use two additional
diagonal interactions to average matrix elements of the resolvent
on precisely the configurations at which the sign changes.

Abanin et al.\ \cite[Section~II.B of the preprint]{ABDG} raise the
possibility that level attraction requires additional symmetries.
Here, local constraints on the allowed transitions give invariant
subspaces common to all realizations of the disorder
(cf.~\cite[Section~II.C of the preprint]{MM}). For instance, let $n$ be
even and form a word by concatenating $n/2$ pairs, each either $01$
or $10$. No three consecutive bits agree, so by \eqref{e:word},
every $W_I$ in Section~\ref{s:triple} annihilates the corresponding
spin configuration. These $2^{n/2}$ product states belong to the
neutral sector and have zero connected correlation between disjoint
bonds.

In Sections~\ref{s:translated} and~\ref{s:sample}, we complete
the proofs of Theorems~\ref{t:cov} and~\ref{t:gibbs}, respectively,
by exhibiting a second invariant subspace on which the spacing
estimate of Section~\ref{s:gap} applies. In Section~\ref{s:dyn},
we deduce Corollary~\ref{t:dyn} from the estimates on the common
partner. In
Appendix~\ref{s:single}, we give two variants of Theorem~\ref{t:main}
in which the only allowed transitions are single-spin flips subject
to local constraints. The question of limited level attraction for
the original chain of Imbrie \cite[(1.1)]{I} remains open.

\subsection*{Statement on AI use}
The author used OpenAI's Astra-6.3 in ChatGPT and Codex to develop
and check the mathematical arguments, search the literature, and
draft and revise this paper. Claude Opus~5.6 and Gemini~4 Carbon were
used for independent review of earlier versions of the three
constructions. The two-sided estimates for the deficits, the
assertion concerning a common partner, the dynamical corollary,
and the assertions concerning zero magnetization were added
subsequently. Gemini~4 Neon was used for an independent review of
the literature.

\section{A binary counter and proof of Theorem~\ref*{t:main}}\label{s:counter}

We first realize the shift of the preceding section by transitions involving only
two adjacent cells. Each cell consists of $14$ spins for
Theorem~\ref{t:main} and $24$ spins for Theorems~\ref{t:cov} and~\ref{t:gibbs}. Until
the end of Section~\ref{s:stable}, we only need to specify the letters in a cell and
the transitions between them.

\subsection{The local transitions and the invariant subspace}\label{s:graph}

Each of $m$ successive cells contains one digit of an integer
between $0$ and $2^m-1$, starting with the least significant digit.
There is one additional cell to record whether the final carry
vanishes. Each step of the addition processes one digit and passes the carry to the
next cell. We keep enough information in the processed cells
to reverse each transition. At the end of an addition with no
overflow, we can then return by reversing the subtraction from the
next integer. We call the succession of steps from the first to
the last cell a sweep.

Use the bits $0,1$, the signs $+1,-1$, and $\oplus$ for addition modulo two.
There are $33$ symbols
\begin{equation}\label{e:alphabet}
 E,\quad T(z),\quad U(z),\quad H(d,b,c,z),\quad F(d,c),\quad P(f,x,c),
\end{equation}
where $d$ is a sign and all other arguments are bits. A cell is a symbol with
orientation $o\in\{1,-1\}$, written $A_o$. We call $T,H,F$ heads. They occur at the
beginning of a sweep, during the sweep, and at its end, respectively. The
unprocessed digits other than the first
are denoted by $U$, the processed digits by $P$, and the extra
cell initially by $E$. The direction $d$ distinguishes addition
from subtraction. The bit $b$ specifies whether to change
orientation upon going from one integer to the next.

We specify the nonzero entries of an auxiliary matrix $K$ by symmetric
transitions between two-cell words. The coefficient displayed over a transition
is used in both directions. Orientations not explicitly related are arbitrary.
The following conventions make the role of each argument in \eqref{e:alphabet}
explicit.

For $d=+1$, put $x=z$. For $d=-1$, put $x=z\oplus c$. In either case, put
\begin{equation}\label{e:bit}
 y=x\oplus c,\qquad c'=cx,\qquad t=(-1)^b,\qquad
 \alpha=\begin{cases}to&d=+1,\\ o&d=-1,\end{cases}
 \qquad
 \omega=\begin{cases}o&d=+1,\\ to&d=-1.\end{cases}
\end{equation}
Thus, $z$ is the old digit when $d=+1$ and the new digit when $d=-1$. The bit
$c$ is the incoming carry, and $c'$ the outgoing one. Choose the input symbol
$A$ and the first-site flag $f$ by either of the rules
\begin{equation}
   f=1,\quad c=1,\quad A=T(z),
   \qquad\text{or}\qquad
   f=0,\quad A=H(d,b,c,z).
\end{equation}
For each such choice and every orientation $o$ and bit $u$, we include the entries
\begin{align}
 A_o\, U(u)_o &\ \xleftrightarrow{\ o\ }\
       P(f,x,c)_\alpha\, H(d,b,c',u)_o ,\label{e:step}\\
 A_o\, E_o &\ \xleftrightarrow{\ o\ }\
       P(f,x,c)_\alpha\, F(d,c')_\omega .\label{e:last}
\end{align}
The second line is included once, independently of $u$. Finally, for all signs $a,o$
and bits $x,c$, we include the entries
\begin{equation}\label{e:turn}
 P(0,x,c)_a\, F(+1,0)_o\ \xleftrightarrow{\ o\ }\
 P(0,x,c)_a\, F(-1,0)_o .
\end{equation}
The left letter is unchanged in \eqref{e:turn}, but the rule acts on a
specified pair of cells.

To reverse \eqref{e:step} or \eqref{e:last}, read $f,x,c,\alpha$ from
$P$ and $d$ from the head. In \eqref{e:step}, the head also gives
$b,o$. In \eqref{e:last}, we recover these from
\begin{equation}
 (-1)^b=\alpha\omega,\qquad
 o=\begin{cases}\omega& d=+1,\\ \alpha& d=-1.\end{cases}
\end{equation}
In either case, $z=x$ for $d=+1$ and $z=x\oplus c$ for $d=-1$, and
$f$ determines whether to restore $T$ or $H$. Hence, the inverse is
unique. An input $T$ admits the four choices of $(d,b)$, while every
other row has at most two entries, including the possible turn at
$F$. By symmetry, $\norm K\le\max_\sigma\sum_{\sigma'}|K_{\sigma\sigma'}|\le4$.
Complementing the
orientations of both cells negates every entry. In the spin
representations below, we give all unlisted entries the value zero.

\smallskip
\noindent\emph{The invariant subspace.}
Let $m\ge2$ be even, put $D=2^m$, and take $m+1$ cells in the order
of the sweep. For $0\le j<D$, write $j=\sum_{i=1}^m x_i2^{i-1}$
and for $o=\pm1$ define the \emph{terminal}
\begin{equation}\label{e:terminal}
          (j,o)=T(x_1)_o\, U(x_2)_o\cdots U(x_m)_o\, E_o .
\end{equation}
For $1\le i\le m$, we let $r_i K$ act on cells $i,i+1$, where $r_i>0$.
Add a diagonal operator which changes sign under simultaneous
reversal of all orientations. This will be the field energy. We
denote by $G$ the restriction of the sum to the span of the words
connected to the terminals, including the terminals themselves.

\begin{lemma}\label{l:graph}
The span of the terminals and all words reached from them is invariant under
the counter rules. Its graph of interaction entries has the following
description, with all path interiors disjoint.
\begin{enumerate}
 \item For every $0\le j<D-1$ and signs $o,p$, there is one path from $(j,o)$ to $(j+1,p)$ of length $2m+1$. Its edge coefficients in order are
 \begin{equation}\label{e:weights}
       o r_1,\ldots,o r_m,\quad o r_m,\quad p r_m,\ldots,p r_1 .
 \end{equation}
 \item At each of the four terminals with $j=0,D-1$, there are also two paths of length $m$ to distinct ends of degree one. Starting at $(j,o)$, their coefficients are $o r_1,\ldots,o r_m$.
 \item There are no other edges.
\end{enumerate}
\end{lemma}
\begin{proof}
In a sweep, denote by $x_i,y_i$ the old and new digits and by $c_i$ the
carry entering cell $i$. For either direction, \eqref{e:bit} gives
\begin{equation}
 c_1=1,\qquad y_i=x_i\oplus c_i,\qquad
 x_i+c_i=y_i+2c_{i+1},\qquad c_{i+1}=x_ic_i .
\end{equation}
Multiplying by $2^{i-1}$ and summing over the first $a$ cells, we find
\begin{equation}
 \sum_{i=1}^a 2^{i-1}y_i
 =1+\sum_{i=1}^a 2^{i-1}x_i-2^a c_{a+1},
 \qquad c_{a+1}=\prod_{i=1}^a x_i .
\end{equation}
Thus, with $d=+1$, we add one to the supplied digits $x_i$. With $d=-1$,
the supplied digits are $y_i$. We recover $x_i=y_i\oplus c_i$ and
$c_{i+1}=(1-y_i)c_i$, the borrow in subtracting one.

At any step, the processed prefix
consists of $P$ letters with the same orientation $\alpha$, followed by the
unique head and then the unprocessed suffix of orientation $o$. The first
processed letter has flag one and the others flag zero. At a head $H$, the only
possibilities are to process the next digit or to reverse the preceding step,
with the unique inverse described after \eqref{e:turn}. No rule acts away from
the head.

After $m$ steps, the last cell is $F(d,c_{m+1})_\omega$. Since
\begin{equation}
 c_{m+1}=\prod_{i=1}^m x_i=\prod_{i=1}^m(1-y_i),
\end{equation}
the turn \eqref{e:turn} is forbidden precisely for addition at $D-1$ and
subtraction at zero. In each case, the two choices of $b$ give distinct
ends of degree one.

Otherwise, start with addition at $(j,o)$ and put $p=to$. The words immediately
before and after the turn are, respectively,
\begin{equation}
 \begin{aligned}
 &P(1,x_1,1)_p P(0,x_2,c_2)_p\cdots P(0,x_m,c_m)_p\,F(+1,0)_o,\\
 &P(1,x_1,1)_p P(0,x_2,c_2)_p\cdots P(0,x_m,c_m)_p\,F(-1,0)_o.
 \end{aligned}
\end{equation}
The second word is exactly the result of subtraction starting at $(j+1,p)$
with the same $b$. Indeed, the incoming carries are the same and $tp=o$.
Reversing this sweep gives $(j+1,p)$. The weights of the three portions
of the path are
\begin{equation}
 \underbrace{o r_1,\ldots,o r_m}_{\text{addition}},\qquad
 \underbrace{o r_m}_{\text{turn}},\qquad
 \underbrace{p r_m,\ldots,p r_1}_{\text{reversed subtraction}} .
\end{equation}
This proves \eqref{e:weights}. In particular, changing $b$ changes the final
orientation without changing any of the intervals used for the amplitudes.

Starting from an interior word, the head position gives the
number of processed digits, and $H$ or $F$ gives the direction.
Successive inverse steps therefore determine the starting terminal
and the choice of $b$ on that sweep. At $F$, the only other possible
move is \eqref{e:turn}. Thus, two sweeps can be joined only by the
turn just described, and distinct paths have disjoint interiors.
This exhausts the possible transitions. Since the field term is
diagonal, the subspace is invariant.
\end{proof}

For example, take $m=2$. We follow the addition of one to $1$ starting with
orientation $+$ and choosing $b=1$, so that the final orientation is $-$. The least
significant digit is on the left. In the last column, we give the matrix element
between each word and its predecessor.
\begin{equation}
\begin{array}{c|ccc|c}
 \text{Step}&\text{First cell}&\text{Second cell}&\text{Last cell}&\text{Matrix element}\\ \hline
 0&T(1)_+&U(0)_+&E_+&\\
 1&P(1,1,1)_-&H(+,1,1,0)_+&E_+&r_1\\
 2&P(1,1,1)_-&P(0,0,1)_-&F(+,0)_+&r_2\\
 3&P(1,1,1)_-&P(0,0,1)_-&F(-,0)_+&r_2\\
 4&P(1,1,1)_-&H(-,1,1,1)_-&E_-&-r_2\\
 5&T(0)_-&U(1)_-&E_-&-r_1
\end{array}
\end{equation}
At step $1$, the carry reaches the second cell. At step $2$, the carry vanishes. Only
the direction changes at step $3$. The last two steps undo the subtraction of one
from $2$.

In general, there are $2D$ terminals, $4(D-1)$ paths between terminals, and eight
paths to ends of degree one. Thus, the dimension of the invariant subspace is
\begin{equation}\label{e:dim}
                  2D+4(D-1)2m+8m=2D(1+4m).
\end{equation}
Simultaneous reversal of all orientations defines an involution
$\rev$ on the subspace, with
\begin{equation}\label{e:anti}
        \rev\ket{j,o}=\ket{j,-o},\qquad \rev G\rev=-G .
\end{equation}
We call the two eigenspaces of $\rev$ the even and odd spaces.

\subsection{Elimination at zero and stability under a field}\label{s:stable}

Ordering the basis so that the terminals precede the interior vertices, we write
\begin{equation}
      G=\begin{pmatrix}V_0&R\\R\T&C_0+V_1\end{pmatrix},
      \qquad S=V_0-R(C_0+V_1)^{-1}R\T ,
\end{equation}
where $V_0,V_1$ are the field diagonals and $C_0$ is the direct sum of the
zero-diagonal tridiagonal matrices on the path interiors. For a path ending at
a vertex of degree one, include that vertex among the interior variables. Thus, the
number of interior vertices is $2m$ on a path joining two terminals and $m$ on a
path ending at a vertex of degree one. Both numbers are even. We show below that
$C_0+V_1$ is invertible under the stated bounds on the amplitudes and fields. Write
$\rev_0,\rev_1$ for reversal on
terminals and interiors, respectively. By \eqref{e:anti},
\begin{equation}
 \rev_0 V_0\rev_0=-V_0,\quad \rev_0 R\rev_1=-R,\quad
 \rev_1(C_0+V_1)^{-1}\rev_1=-(C_0+V_1)^{-1}.
\end{equation}
Consequently,
\begin{equation}
 \rev_0 S\rev_0=-V_0+R(C_0+V_1)^{-1}R\T=-S.
\end{equation}

For a vector $w$ on the terminals, solving the interior equations at
energy zero gives
\begin{equation}\label{e:lift}
 \mathcal L w\defeq
   \binom{w}{-(C_0+V_1)^{-1}R\T w},\qquad
            G\mathcal L w=\binom{Sw}{0}.
\end{equation}
In particular, the lift preserves the residual in norm, and
\begin{equation}
 \rev\mathcal L w
 =\binom{\rev_0w}{-(C_0+V_1)^{-1}R\T\rev_0w}
 =\mathcal L\rev_0w,\qquad
 \norm{\mathcal L w}^2=\norm w^2+\norm{(C_0+V_1)^{-1}R\T w}^2.
\end{equation}
Thus, an approximate null vector of $S$ gives one of $G$ with at
most the same relative error.

We first take $V_0=V_1=0$. On a path of $2m+1$ edges with successive
weights $e_1,\ldots,e_{2m+1}$, its contribution between the two terminals is
\begin{equation}\label{e:ratio}
 (-1)^m\frac{e_1 e_3\cdots e_{2m+1}}{e_2 e_4\cdots e_{2m}} .
\end{equation}
Indeed, let $C$ be the matrix on the $2m$ interior vertices in path order.
Expanding first along the first row and then along the first column of the
remaining minor gives a factor $-e_2^2$. Iterating and using the triangular minor
for the corner entry, we obtain
\begin{equation}
 \det C=\prod_{i=1}^m(-e_{2i}^2),\qquad
 (C^{-1})_{1,2m}=-\frac{\prod_{i=2}^{2m}e_i}{\det C}.
\end{equation}
Multiplication by $-e_1e_{2m+1}$ gives \eqref{e:ratio}. On any of the
interiors, including those of paths to ends, multiplication by $(-1)^j$ at
vertex $j$ anticommutes with $C$ and hence with $C^{-1}$. Thus, the diagonal
of $C^{-1}$ vanishes.

Substituting \eqref{e:weights} into \eqref{e:ratio} and using that
$m$ is even, we obtain
\begin{equation}\label{e:t}
 \left(\prod_{i=1}^{m/2}\frac{o r_{2i-1}}{o r_{2i}}\right)
 (o r_m)\left(\prod_{i=1}^{m/2}\frac{p r_{2i-1}}{p r_{2i}}\right)
 =o\,T_*,\qquad
 T_*\defeq r_m\left(\frac{r_1r_3\cdots r_{m-1}}{r_2r_4\cdots r_m}\right)^2 .
\end{equation}
In particular, the sign $p$ cancels. For example, when $m=2$, the choices $b=0$ and $b=1$
for the path starting at $(1,+)$ give, respectively,
\begin{equation}
 \frac{r_1r_2r_1}{r_2r_2}
 =\frac{r_1r_2(-r_1)}{r_2(-r_2)}
 =\frac{r_1^2}{r_2}.
\end{equation}
It is essential here that the same two intervals occur in both paths. In general, the
block with rows $(j,+),(j,-)$ and columns $(j+1,+),(j+1,-)$ is
\begin{equation}
               T_*\begin{pmatrix}1&1\\-1&-1\end{pmatrix}.
\end{equation}
In terms of the two orthonormal combinations
\begin{equation}
       p_j=\frac{\ket{j,+}+\ket{j,-}}{\sqrt2},
       \qquad q_j=\frac{\ket{j,+}-\ket{j,-}}{\sqrt2}
\end{equation}
this gives $2T_*\ket{q_j}\bra{p_{j+1}}$ and its transpose. This is the directed
shift in the block from the even to the odd space. The full operator is
symmetric.

\smallskip
\noindent\emph{Perturbation by the field.}
We claim that if $0<q\le1/2$, $r>0$ and
\begin{equation}\label{e:v}
 \left(1-\frac1{2m}\right)r\le r_i\le r,\qquad
 \max(\norm{V_0},\norm{V_1})\le v\defeq\frac{qr}{1000m},
\end{equation}
then $G$ has two eigenvalues in $[-rq^D/4,rq^D/4]$.

By \eqref{e:t} and Bernoulli's inequality,
\begin{equation}
 T_*\ge r(1-1/(2m))^{m+1}\ge r(1-1/(2m))/2\ge 3r/8 .
\end{equation}
On one interior, let $C$ denote the summand of $C_0$ and $V$ its field
diagonal. Ordering the odd vertices before the even ones, we have
\begin{equation}
 C=\begin{pmatrix}0&B\\B\T&0\end{pmatrix},\qquad
 C^{-1}=\begin{pmatrix}0&(B^{-1})\T\\B^{-1}&0\end{pmatrix},
\end{equation}
where $B$ is lower bidiagonal of size at most $m$. Solving successively
down column $j$ of $B^{-1}$, we find, for $i\ge j$,
\begin{equation}
 |(B^{-1})_{ij}|
 =\frac{\prod_{a=j+1}^{i}|B_{a,a-1}|}{\prod_{a=j}^i |B_{aa}|}
 \le\frac{r^{i-j}}{(r(1-1/(2m)))^{i-j+1}}\le\frac2r.
\end{equation}
Consequently,
\begin{equation}\label{e:pathinv}
       \norm{C^{-1}}\le4m/r,\qquad \norm{C^{-1}e}\le2\sqrt{2m}/r
\end{equation}
for any coordinate vector $e$. Since $4mv/r<1$,
\begin{equation}
 (C+V)^{-1}-C^{-1}
 =-C^{-1}V\sum_{j\ge0}(-C^{-1}V)^j C^{-1}.
\end{equation}
For coordinate vectors $e,f$, we obtain
\begin{equation}
 \left|\ip{e}{((C+V)^{-1}-C^{-1})f}\right| \le \norm{C^{-1}e}\norm{C^{-1}f}\,v
 \sum_{j\ge0}\left(4mv/r\right)^j \le \frac{8mv}{r^2(1-4mv/r)}.
\end{equation}
For the two endpoints $e,f$ of the same interior, $C^{-1}e$ and $C^{-1}f$
have disjoint supports, one on the odd and the other on the even vertices.
Since $V$ is diagonal,
\begin{equation}
 \ip{C^{-1}e}{VC^{-1}f}=0,\qquad
 \left|\ip{e}{((C+V)^{-1}-C^{-1})f}\right|
 \le\frac{8mv}{r^2}\frac{4mv/r}{1-4mv/r}.
\end{equation}
The product of the two exterior edge coefficients has modulus at most $r^2$ on each path.
Thus, the absolute value of each diagonal entry of $S$ is at most
\begin{equation}
       v+\frac{32m v}{1-4m v/r}<\frac{qr}{8}
\end{equation}
since four edges meet a terminal. Each entry between consecutive terminals
changes from \eqref{e:t} by at most
\begin{equation}
        \frac{32m^2 v^2}{r(1-4m v/r)}<\frac{q^2 r}{16}.
\end{equation}
Since we eliminate only the interiors and these are disjoint, all other entries
between distinct terminals remain zero.

By anticommutation, the matrix of $S$ in the bases $(p_j)$ and
$(q_j)$ has zero diagonal blocks. Write $N_{jk}=\ip{q_j}{S p_k}$.
At integer $j$, the two orientations have opposite diagonal entries
and are not connected. Thus, $N_{jj}=\bra{j,+}S\ket{j,+}$.
For $o,p=\pm1$, write the entry from $(j+1,p)$ to $(j,o)$ as
$oT_*+\Delta_{op}$. Changing bases, we obtain
\begin{equation}
 \begin{aligned}
 N_{j,j+1}&=\tfrac12\sum_{o,p}o(oT_*+\Delta_{op})
            =2T_*+\tfrac12\sum_{o,p}o\Delta_{op},\\
 N_{j+1,j}&=\tfrac12\sum_{o,p}p(oT_*+\Delta_{op})
            =\tfrac12\sum_{o,p}p\Delta_{op}.
 \end{aligned}
\end{equation}
Since $2\max_{o,p}|\Delta_{op}|\le q^2r/8$ and $T_*\ge3r/8$,
the tridiagonal matrix $N$ satisfies
\begin{equation}\label{e:tri}
 |N_{jj}|\le qr/8,\qquad |N_{j,j+1}|\ge 3r/4-q^2r/8\ge r/2,\qquad
 |N_{j+1,j}|\le q^2r/8 .
\end{equation}

Choose $w_0=1$ and recursively solve the first $D-1$ rows of $Nw=0$, setting
$w_{-1}=0$. More explicitly, omitting the last term in the numerator for $j=0$, we have
\begin{equation}
 w_{j+1}=-\frac{N_{jj}w_j+N_{j,j-1}w_{j-1}}{N_{j,j+1}},
 \qquad 0\le j\le D-2.
\end{equation}
By \eqref{e:tri}, the induction step is
\begin{equation}
 |w_{j+1}|\le\tfrac14q|w_j|+\tfrac14q^2|w_{j-1}|
 \le\tfrac14q^{j+1}+\tfrac14q^{j+1}\le q^{j+1}.
\end{equation}
Identifying $w$ with $\sum_j w_jp_j$ and using $\norm w\ge|w_0|=1$,
we conclude from \eqref{e:lift} that
\begin{equation}
 \begin{aligned}
 \dist(0,\spec G)
 &\le\frac{\norm{G\mathcal L w}}{\norm{\mathcal L w}}
 \le\frac{\norm{Nw}}{\norm w}
 \le |N_{D-1,D-1}w_{D-1}+N_{D-1,D-2}w_{D-2}|\\
 &\le(qr/8)q^{D-1}+(q^2r/8)q^{D-2}=rq^D/4 .
 \end{aligned}
\end{equation}
By \eqref{e:anti}, all nonzero eigenvalues occur in opposite pairs.
Since the dimension is even, zero also has even multiplicity.
This proves the claim.

\smallskip
\noindent\phantomsection\label{s:nine}\emph{A bound in terms of the field energy of one cell.}
Put $w=v/(m+1)$, with $v$ as in \eqref{e:v}. To ensure the field
bound there, it suffices that the absolute field energy of every
coded letter be at most $w$ in each cell. Suppose that this event has probability at
least $(cw)^9$ in each cell and that the $r_i/r$ are mutually independent, uniformly
distributed on $[0,1]$, and independent of the fields.
By the preceding calculation and independence across cells,
\begin{equation}\label{e:nine}
 \begin{aligned}
 \PP(\gap G<rq^{2^m}) &\ge\PP\big(\text{\eqref{e:v} holds}\big)
 \ge(cw)^{9(m+1)}\prod_{i=1}^m\PP\left(\frac{r_i}{r}\ge1-\frac1{2m}\right)\\
 &=(2m)^{-m}\left(\frac{cqr}{1000m(m+1)}\right)^{9(m+1)}.
 \end{aligned}
\end{equation}
We verify the probability bound for a single cell separately for the two encodings.

\subsection{Proof of Theorem~\ref{t:main}}\label{s:range28}

Interpret a bit $1$ as spin $+1$ and a bit $0$ as spin $-1$.
A cell in this construction has $14$ spins.
We choose $33$ distinct words of length $14$ with seven ones, beginning with
$11110$, such that from the fifth position on there is no run of four equal
bits. To count the possibilities, let $z_0,\ldots,z_3$ count the zeros
before, between, and after the three remaining ones in positions $6$ to $14$.
The fifth bit is zero, so
\begin{equation}
 z_0+\cdots+z_3=6,\qquad 0\le z_0\le2,\qquad 0\le z_1,z_2,z_3\le3 .
\end{equation}
No two upper bounds can fail simultaneously. Thus, the number of choices is
\begin{equation}
 \binom93-\binom63-3\binom53=34.
\end{equation}
Assign the chosen words bijectively to the positive orientations and their bitwise
complements to the negative orientations. Any such assignment works.

Concatenate the cells, allowing an initial string of positive spins
and a final string of negative spins. Every occurrence of one of
our words starts at a cell boundary. Indeed, its first four bits
must be the last four of a run of length at least four followed by
a change. Such a run ends at the fourth bit of a cell, with one
possible exception. If the initial string is followed by a negative
orientation, four ones at the end of that string would be followed
by four zeros. This is forbidden from the fifth position on.

Let $W=K/4$ on the two-cell words in this representation.
The row sum bound gives $\norm W\le1$, and since each cell is
balanced, $W$ preserves the total magnetization $\sum_i Z_i$.
Use all translates on $28$ spins. Place the $14(m+1)$ spins of
Lemma~\ref{l:graph} between two strings as above. Of the remaining
$n-14(m+1)$ spins, put half, rounded down, on the left and the
rest on the right. By the alignment of the cells, we obtain an invariant subspace
for the full Hamiltonian. It lies in the neutral sector when
$n$ is even. Subtracting the common field energy of the fixed
spins gives $G$ with $r_i=r\xi_{I_i}$, where $I_i$ consists of
cells $i,i+1$ and $r=\gamma^{28}/4$.

Numbering the fields of the counter from one, impose
\begin{equation}\label{e:event}
  1-\frac1{2m}\le\xi_{I_i}\le1\quad(1\le i\le m),\qquad
  \left|h_i-\frac12\right|\le \frac{q r}{1000m\,14(m+1)}
                         \quad(1\le i\le14(m+1)).
\end{equation}

For any spin configuration $\sigma$ in this subspace, the spins in the
counter sum to zero. Thus, on \eqref{e:event},
\begin{equation}
 \left|\sum_{i=1}^{14(m+1)}h_i\sigma_i\right|
 =\left|\sum_{i=1}^{14(m+1)}(h_i-1/2)\sigma_i\right|
 \le 14(m+1)\frac{qr}{1000m\,14(m+1)}=v .
\end{equation}
By \eqref{e:v} and the preceding argument, two levels of $H_n$ differ by at
most $rq^D/2<rq^D$. Including the remaining levels can only decrease the
minimum spacing. By independence, the probability of \eqref{e:event} is
\begin{equation}\label{e:fieldprob}
    (2m)^{-m}\left(\frac{2qr}{1000m\,14(m+1)}\right)^{14(m+1)},
\end{equation}
which proves \eqref{e:bound}.

\smallskip
\noindent\emph{Nine field restrictions per cell.}
We can improve the exponent in \eqref{e:power}. For the $14$-spin
cells, restrict the first five fields to $[0.49,0.51]$. In the coordinates of one cell, let
$b=h_1+h_2+h_3+h_4-h_5$. Then,
\begin{equation}
  \tfrac12-\tfrac1{60}\le b/3\le\tfrac12+\tfrac1{60},\qquad
  [b/3-w/9,b/3+w/9]\subset[0,1].
\end{equation}
Choose the remaining nine fields in this interval. On a positive
letter, the last nine spins $\sigma_i$ sum to $-3$. Thus,
\begin{equation}
 \left|b+\sum_{i=6}^{14}\sigma_i h_i\right|
 =\left|\sum_{i=6}^{14}\sigma_i(h_i-b/3)\right|
 \le 9\frac w9=w.
\end{equation}
Complementation negates the energy. The probability of the indicated field
restrictions in one cell is $(0.02)^5(2w/9)^9\ge(cw)^9$.
By \eqref{e:nine}, we may therefore replace $14(m+1)$ in the
exponent in \eqref{e:power} by $9(m+1)$. We do not claim optimality.

\smallskip
\noindent\emph{Simplicity at fixed length.}
Fix the interaction amplitudes. The discriminant of the characteristic polynomial of $H_n$
is a polynomial in the fields. To see that it does not vanish identically, take $h_x=M2^x$.
The $2^n$ signed sums of the fields are distinct multiples of $2M$ with pairwise
distances at least $4M$. The norm of the interaction is independent of $M$. Thus, for $M$
sufficiently large, eigenvalue comparison gives
\begin{equation}
 \gap H_n\ge 4M-2\left\|\sum_{I\subseteq[1,n]}\gamma^{|I|}\xi_I W_I\right\|>0 .
\end{equation}
The zero set of the discriminant has Lebesgue measure zero. This proves almost sure
simplicity and completes the proof of Theorem~\ref{t:main}. \qed

At fixed length, we can also obtain a positive power of $\e$ by the
discriminant argument of Borgnia et al.\ \cite[Lemma~II.5,
(II.36)--(II.50)]{BFG}. On a line $h_x=h_x^0+t2^x$,
write the discriminant as $P(t)$. By eigenvalue comparison, the eigenvalues divided
by $t$ converge, as $t\to+\infty$, to the signed sums of the $2^x$. The product
formula for the discriminant therefore gives
\begin{equation}
 P(t)=a\prod_{j=1}^{d}(t-z_j),\qquad d=2^n(2^n-1),
\end{equation}
where $a>0$ is the product of the squared differences of those sums, independent of
the line and of the amplitudes. On the disorder cube, if $\gap H_n<\e$,
we may bound one factor by $\e^2$ and all other differences by $2\norm{H_n}$.
Thus,
\begin{equation}
 |P(t)|=\prod_{i<j}|E_i(t)-E_j(t)|^2
 \le \e^2(2\norm{H_n})^{d-2}\le C_n\e^2 ,
\end{equation}
where $E_i(t)$ are the eigenvalues on the line. Consequently,
\begin{equation}
 \{t\in\R:|P(t)|\le C_n\e^2\}
 \subseteq\bigcup_{j=1}^d
 \left\{t\in\R:|t-\Re z_j|\le(C_n\e^2/a)^{1/d}\right\}.
\end{equation}
Write $v=(2^x)_{x=1}^n$ and let $\Pi$ denote the orthogonal projection
onto $v^\perp$. Integrating first along $v$, conditionally on the amplitudes,
we obtain
\begin{equation}
 \begin{aligned}
 \int_{[0,1]^n}\Id_{\{\gap H_n<\e\}}\,\dd h
 &=\norm v\int_{\Pi[0,1]^n}\int_{\{t:h^0+tv\in[0,1]^n\}}
       \Id_{\{\gap H_n(h^0+tv)<\e\}}\,\dd t\,\dd h^0\\
 &\le 2d\norm v\,|\Pi[0,1]^n|(C_n\e^2/a)^{1/d}
 \le C_n'\e^{2/d}.
 \end{aligned}
\end{equation}
The same estimate holds after averaging over the amplitudes. The exponent
tends to zero with $n$. Additional independent bounded diagonal Ising
couplings do not affect the leading coefficient or the argument.

\begin{remark}[Fixed amplitudes]\label{r:cond}
Fix strictly positive amplitudes on the indicated intervals. At zero field, the
matrix on the interior of each path is invertible, and $T_*>0$. Write $v$ for an
upper
bound on both field diagonals in norm. For $v\norm{C_0^{-1}}\le1/2$,
\begin{equation}
 S=-RC_0^{-1}R\T+V_0+RC_0^{-1}V_1C_0^{-1}R\T+\mathcal R,\qquad \norm{\mathcal R}\le
 2\norm R^2\norm{C_0^{-1}}^3v^2 .
\end{equation}
As above, the linear term is diagonal in the oriented terminal basis. Thus,
for a constant $C$ depending on $m$ and the fixed coefficients,
\begin{equation}
 |N_{jj}|\le Cv,\qquad
 |N_{j,j+1}-2T_*|+|N_{j+1,j}|\le Cv^2 .
\end{equation}
Taking $v=cq$ with $Cc\le T_*/8$, $Cc^2\le T_*/8$ and
$c\norm{C_0^{-1}}\le1/2$ gives \eqref{e:tri} with $r$ replaced by $T_*$.
Taking $q=(\e/T_*)^{1/2^m}$ and imposing
$|h_i-1/2|\le cq/(14(m+1))$ at every counter spin, we conclude that,
for sufficiently small $\e$,
\begin{equation}
 \PP(\gap H_n<\e\mid(\xi_I)_I)
 \ge\left(\frac{2c}{14(m+1)}\right)^{14(m+1)}
       \left(\frac{\e}{T_*}\right)^{14(m+1)/2^m}.
\end{equation}
In particular, the example also works with a deterministic translation-invariant
interaction and randomness only in the longitudinal fields.
\end{remark}

\section{Two counters and the four-dimensional reduction}\label{s:match}

We use the same encoding and the same bond observable in both
correlation examples. We first prove the spacing estimate for a
single counter. We then tune two counters to the energy scale
$\delta$ of the intervening spins and give the reduction to the
matrix \eqref{e:eff} in Lemma~\ref{l:four}.

\subsection{The twenty-four-spin cells and the bond observable}\label{s:cells}

A cell has $24$ spins. Interpret $1$ as a positive spin, $0$ as a negative
spin. For bits $a_1,\ldots,a_8$, use the word
\begin{equation}\label{e:word}
  1110\, b(a_1)\cdots b(a_8)\,0100,\qquad b(0)=10,\quad b(1)=01,
\end{equation}
or its complement. All words are balanced. Every occurrence of one of these
words in a concatenation with positive spins to the left and negative spins to the right begins
at a cell boundary. Indeed, a run of at least three identical bits followed by a
change can end only at the third bit of a cell, or at the end of the initial
padding if the first cell starts with a zero. In the latter case, the candidate
word would begin three places before the first cell, and its first pair would
be $00$, which is impossible.

We use disjoint left and right copies of the alphabet
\eqref{e:alphabet}. Fix a distinct word \eqref{e:word} for each symbol in each
copy. For $T$, take $(a_1,a_2)=(1,0)$ and $a_3=a_4=0$. For $U(0),U(1)$, take
$a_1=a_2=0$ and $(a_3,a_4)=(1,0),(0,1)$, respectively. For all other symbols,
take $a_1=a_2$ and $a_3=a_4$. This last choice has $64$ possibilities for $58$
symbols. Write $A_o$ for the word so assigned when $o=+1$ and its complement
when $o=-1$. We call $o$ its orientation.

\smallskip
\noindent\phantomsection\label{s:gap}\emph{Small spacings for a single counter.}
The bound \eqref{e:split} does not give a spacing below $e^{-an}$
for every $a>0$, nor an estimate as $\e\downarrow0$ at fixed $n$.
In Theorems~\ref{t:cov} and~\ref{t:gibbs}, we use a different
invariant subspace for these assertions. The spacing and
correlation events need not occur together.

Let $k\ge2$ be even and $r=\gamma^{72}/4$ or $\gamma^{48}/4$.
Suppose that, for every realization, the restriction of $H_n$ to
an invariant subspace is, up to a scalar, a $k$-digit counter
$G_k$ plus an operator on a separate tensor factor, possibly
one-dimensional. The counter uses the words \eqref{e:word} and the
longitudinal fields of \eqref{e:H} on $k+1$ fixed cells.
The $r_i/r$ are independent, uniformly distributed on $[0,1]$, and independent of the fields.

For $0<q\le1/2$, put $w=qr/(1000k(k+1))$. The fixed prefix and
suffix in \eqref{e:word} together are balanced. Keep seven of
their fields within $1/100$ of $1/2$, and the eighth within
$w/9$ of the value which cancels the signed sum. This center is
within $7/100$ of $1/2$. In each of the eight pairs, choose the
first field in $[1/4,3/4]$, the second within $w/9$ of the
first. Denote the signed sum on the prefix and suffix of the positive
word by $b$. For orientation $o$, the field energy in this cell is
\begin{equation}
 o\left(b+\sum_{i=1}^8(-1)^{a_i}(h_{2i+3}-h_{2i+4})\right),
 \qquad |b|+\sum_{i=1}^8|h_{2i+3}-h_{2i+4}|\le w .
\end{equation}
In particular, one choice of the fields works for all the letters. Its
probability in each cell is
\begin{equation}
 (0.02)^7\,\frac{2w}{9}\left(\frac12\cdot\frac{2w}{9}\right)^8
 \ge (cw)^9 .
\end{equation}
Let $\lambda,\lambda'$ realize the minimum spacing of $G_k$.
Tensoring two corresponding orthogonal eigenvectors with a fixed
eigenvector of eigenvalue $\mu$ on the other factor gives
\begin{equation}
 \gap H_n\le |(\lambda+\mu)-(\lambda'+\mu)|=\gap G_k .
\end{equation}
Thus, by \eqref{e:nine},
\begin{equation}\label{e:bothgap}
 \PP(\gap H_n<r q^{2^k})\ge\PP(\gap G_k<r q^{2^k})
 \ge (2k)^{-k}\left(\frac{cqr}{1000k(k+1)}\right)^{9(k+1)}.
\end{equation}
The same argument applies to $H_J$ whenever the restriction to
$J$ admits such a subspace. In either case, for fixed $k$ and
sufficiently small $\e$, take $q=(\e/r)^{1/2^k}$ to obtain
\begin{equation}\label{e:ninepower}
 \PP(\gap H_J<\e)\ge c_{k,\gamma}\e^{9(k+1)/2^k}
\end{equation}
with $J=[1,n]$ in the full volume.

Given $\nu>0$, choose an even $k$ with $9(k+1)/2^k<\nu$ and then fix any volume
admitting such a subspace. Letting $\e\downarrow0$
in that volume contradicts \eqref{e:weak} for any finite prefactor.
For fixed $q$ and $k=O_a(\log n)$, taking logarithms in \eqref{e:bothgap} gives
\begin{equation}
 \begin{aligned}
 -\log\PP(\gap H_n<rq^{2^k})
 &\le k\log(2k)+9(k+1)\log\frac{1000k(k+1)}{cqr}\\
 &\le C_{\gamma,q}k\log k\le C_{a,\gamma,q}\log n\log\log n
 \end{aligned}
\end{equation}
for all sufficiently large $n$.

\smallskip
\noindent\emph{Reading the last digit.}
We return to a counter with $m$ digits and $D=2^m$.
In the left copy, the counter is read from left to right. In the right copy, it
is read from right to left, without reversing any bits within a cell. In either
reading order, define a diagonal function $B$ on two successive counter cells.
Ignore both orientations. If the digit read in the last column below is $z_*$,
set $B=(-1)^{z_*}$.
\begin{equation}\label{e:reading}
 \begin{array}{c|c|c}
 \text{first cell}&\text{second cell}&\text{digit read}\\ \hline
 U(z)\ \text{or}\ H(d,b,c,z)& E&z\\
 P(0,x,c)&F(+1,c')&x\\
 P(0,x,c)&F(-1,c')&x\oplus c
 \end{array}
\end{equation}
Take $B=0$ otherwise.

Complementation $\rev$ of the counter interchanges $(j,o)$ and $(j,-o)$, and
$\rev G\rev=-G$. The function $B$ evaluated on the last two cells commutes with
$\rev$. Write $k=D/2$ and $\sigma_j=+1$ for $j<k$, $\sigma_j=-1$ otherwise. On
the terminals, $B=\sigma_j$. At every step of a sweep from $(j,o)$, its value
stays $\sigma_j$, including at $F$ by the choice of the digit read there. Thus,
$B^2=1$ and the only changes are at the middle edges between the integers $k-1$
and $k$.

Let $K_c$ be the diagonal projection on the last two cells reading
\begin{equation}\label{e:pattern}
                  P(0,0,1)_a\,F(d,0)_o
\end{equation}
with arbitrary orientations and direction. On the invariant space, this selects
the two ends of each of the four middle edges just mentioned. Indeed,
\begin{equation}
 (x_m,c_m)=(0,1)
 \ \Longleftrightarrow\ 
 x_m=0,\quad \prod_{i=1}^{m-1}x_i=1
 \ \Longleftrightarrow\
 \sum_{i=1}^m2^{i-1}x_i=2^{m-1}-1=k-1 .
\end{equation}
At the turn, the two values read in \eqref{e:reading} are therefore
$0$ and $1$. For instance, when $m=2$, the two
middle integers are $1$ and $2$. In the example of Section~\ref{s:graph}, precisely
the words at steps $2$ and $3$ satisfy \eqref{e:pattern}. The last column of
\eqref{e:reading} gives $0$ at step $2$ and $1$ at step $3$.

The physical observable $A$ on one counter is the product of
the $Z$'s at positions $8,9$ of cell $m$, i.e., the second spin
of pair two and the first of pair three. On $U(z)_o$, we have
\begin{equation}
 Z_8 Z_9=(-o(-1)^{a_2})(o(-1)^{a_3})
 =-(-1)^{1-z}=(-1)^z,
\end{equation}
where the positions are local to the cell. Thus, $A$ agrees with $B$ on
every terminal. On the interiors of the paths, the two observables
can differ. We will see that this difference determines the order
of the deficit in \eqref{e:cov}.

\subsection{Two almost null vectors on one counter}\label{s:tuning}

In both constructions, the coefficient of $K$ on the $i$-th pair
is $r_i=t_0\xi_{I_i}$, with distinct intervals $I_i$ and
$t_0=\gamma^{72}/4$ or $\gamma^{48}/4$. Write
\begin{equation}\label{e:scales}
 s_l\defeq t_0/2,\qquad s_r\defeq t_0/(2m^6).
\end{equation}
We take $s=s_l$ on the left and $s=s_r$ on the right.
The disparity between the two scales keeps the other energies
of the counters from canceling. In what follows, we condition on all the disorder
except the fields and amplitudes of the two counters. In particular, $\delta>0$ is
fixed. The only condition
on $\delta$ that we need here is
\begin{equation}\label{e:q}
         q=(\delta/(2s))^{1/D},\qquad c_\gamma\le q\le1/4,
\end{equation}
for either choice of $s$, where the lower bound may depend on the
fixed numerical constants in the construction. Thus, $\delta=2s q^D$ is smaller than
every inverse power
of $m$. The values of $q$ at the two ends may differ.

In the first application, $L$ denotes the number of intervening cells and, in the
second, the number of intervening spins. Suppose $D\le L<4D+96$ and
$e^{-C_\gamma L}\le\delta\le e^{-4L}$. Since
$2s=t_0$ or $t_0/m^6$, we have
\begin{equation}\label{e:scalecheck}
 -C_\gamma\le \frac{\log\delta-\log(2s)}{D}
   \le -4+\frac{O_\gamma(1+\log m)}{D}
\end{equation}
for both choices of $s$. Exponentiating gives \eqref{e:q}
for large $m$. We will also use
\begin{equation}\label{e:worst}
 \max_{s=s_l,s_r}\sqrt{\delta/s}
       =\sqrt{2/t_0}\,m^3\sqrt{\delta}.
\end{equation}

\begin{lemma}\label{l:doublet}
Suppose \eqref{e:q} holds. For all sufficiently large even $m$
and either choice of $s$ in \eqref{e:scales}, there is an event
of conditional probability at least $\exp(-C_\gamma m\log m)$
on which the following hold. We have $\norm G\le5s$ and the third
smallest singular value of $G$ is at least $cs/m^3$. There are
orthonormal real vectors $u_+,u_-$ of respective $\rev$-parities
$+,-$ satisfying
\begin{align}
 \norm{Gu_\alpha}&\le C\delta,\qquad
      c\delta/m\le\tau:=\ip{u_+}{Gu_-}\le C\delta/m,\label{e:tau}\\
 \norm{(B-\alpha)u_\alpha}+\norm{K_c u_\alpha}
       &\le C_\gamma \sqrt{\delta/s},\qquad
 \norm{(A-\alpha)u_\alpha}\le C_\gamma m^{-1/2}.\label{e:read}
\end{align}
Moreover, if $d_\alpha$ denotes the probability of reading $-\alpha$ upon
measuring $A$ in $u_\alpha$, then
\begin{equation}\label{e:wrong}
 d_\alpha=\left\|\frac{1-\alpha A}{2}u_\alpha\right\|^2,
             \qquad \frac{c}{m}\le d_++d_-\le\frac{C_\gamma}{m}.
\end{equation}
\end{lemma}

\noindent\emph{Proof of Lemma~\ref{l:doublet}.}
Recall that $k=D/2$. We solve one recursion starting at $0$ and another starting at $D-1$.
The product of the two amplitudes at the cut between $k-1$ and $k$ determines the
coupling in \eqref{e:tau}. To prove \eqref{e:read}, we need an upper bound on
\emph{each} amplitude. This is why we vary two field differences.

\smallskip
\noindent\emph{Two field differences.}
Write $U_*$ for the upper shift with entries $(U_*)_{j,j+1}=1$,
all others zero. For $M=U_*+q\Id$, the two amplitudes after $k$ steps have modulus $q^k$,
and $2s q^{2k}=\delta$. Even a small perturbation of each of the $k$ ratios of
successive amplitudes may change their product by a large factor. We therefore
adjust the geometric mean of the ratios on each half of the counter.

We claim that the normalized tridiagonal matrix
\begin{equation}\label{e:normalized}
             M_{ij}=(2s)^{-1}\ip{q_i}{S p_j}
\end{equation}
can be arranged to have the form
\begin{equation}\label{e:M}
 \begin{aligned}
 M&=U_*+\diag\left(q+x\ \ (j<k),\quad q+y\ \ (j\ge k)\right)
                   +\mathcal E ,\\
 \norm{\mathcal E}&\le C m^{-14},\qquad
      \norm{\partial_{x,y}\mathcal E}\le C m^{-5},
 \end{aligned}
\end{equation}
uniformly for $|x|,|y|\le m^{-8}$. The derivative bound holds for each of the two
first partial derivatives. The matrix is tridiagonal since the interiors of the
paths are disjoint. The error in \eqref{e:M} need not be of order $D^{-1}$.

We begin with $r_i=s$ for every $i$ and all fields equal to $1/2$. Put
\begin{equation}\label{e:control}
      a=q+(x+y)/2,\qquad b_*=(x-y)/(2(2m-3)).
\end{equation}
At the first cell, change the fields on the first spins of pairs $1,2$ by
$(-sa,sa)$, respectively. At the $m$th cell, change the fields on the first spins
of pairs $3,4$ by $(-s b_*,s b_*)$. On a letter of orientation $o$,
the first spin in pair $i$ has value $o(-1)^{a_i}$. Thus, the respective
changes in field energy are
\begin{equation}
 \begin{aligned}
 sao\big((-1)^{a_2}-(-1)^{a_1}\big)
 &=2sao\,\Id_{\{\text{first letter is }T\}},\\
 sb_*o\big((-1)^{a_4}-(-1)^{a_3}\big)
 &=2sb_*o\sum_{z=0}^1(-1)^z\Id_{\{\text{letter in cell }m\text{ is }U(z)\}} .
 \end{aligned}
\end{equation}
Here, each line uses the bits of the corresponding cell. In particular,
the first change affects the field energy only at the terminals.

We allow every $r_i$ to vary within $s m^{-30}$ of $s$, and all
fields except the four specified to vary within $s m^{-30}$ of $1/2$. On each
of the two specified pairs of fields, we also allow an independent common shift
of this size.

Along any differentiable variation for which the interior block
remains invertible, \eqref{e:lift} gives
\begin{equation}
 \mathcal L^*G\mathcal L=\mathcal L^*\binom{S}{0}=S,\qquad
 \dot{\mathcal L}^*G\mathcal L=\dot{\mathcal L}^*\binom{S}{0}=0,
\end{equation}
since the terminal block of $\mathcal L$ is the identity.
Differentiating the first equality, we obtain
\begin{equation}\label{e:diff}
 \dot S=\dot{\mathcal L}^*G\mathcal L+\mathcal L^*\dot G\mathcal L
        +(\dot{\mathcal L}^*G\mathcal L)^*=\mathcal L^*\dot G\mathcal L .
\end{equation}

Let $\mathcal L_0$ denote the lift for $r_i=s$ and $V_1=0$.
It is independent of the terminal diagonal, in particular of $a$.
Assign the value one to a single terminal and zero to all the others. Along
a path leaving that terminal, denote the values of the lift by $u_j$,
starting at $u_0=1$. The equations $e_j u_{j-1}+e_{j+1}u_{j+1}=0$ give
\begin{equation}
 u_{2a}=(-1)^a\prod_{i=1}^a\frac{e_{2i-1}}{e_{2i}},
 \qquad |u_{2a}|=1 .
\end{equation}
On a path between terminals, $u_{2m+1}=0$. On a path to an end,
$e_m u_{m-1}=0$. In either case, solving backward gives $u_{2a+1}=0$
at all odd distances. Since the two terminals of a connecting path are at
odd distance, the columns of $\mathcal L_0$ in the oriented basis have
disjoint supports. Counting
the positive even distances in each column of $\mathcal L_0$
by Lemma~\ref{l:graph} gives
\begin{equation}\label{e:norms}
 \norm{\mathcal L_0\ket{j,o}}^2=
 \begin{cases}
 1+2m+2(m/2)=1+3m,& j=0,D-1,\\
 1+4m,&0<j<D-1 .
 \end{cases}
\end{equation}
In particular, $\norm{\mathcal L_0}\le C\sqrt m$.

We compute the derivative in $b_*$ at $r_i=s$ and $b_*=0$, with all
other field variations except $a$ set to zero. By \eqref{e:diff},
\begin{equation}
 \bra{j,o}\partial_{b_*}S\ket{j',o'}
 =\sum_{\nu}(\mathcal L_0)_{\nu,(j,o)}
       (\partial_{b_*}G)_{\nu\nu}(\mathcal L_0)_{\nu,(j',o')},
\end{equation}
where $\nu$ ranges over the words in the invariant subspace. By disjointness of the
supports, this sum vanishes unless $(j,o)=(j',o')$. On the diagonal, only the
vertices
at even distance from $(j,o)$ contribute.

On each sweep leaving $(j,o)$, cell $m$ is $U$ at distances
$2,4,\ldots,m-2$. At distance $m$, it contains $P$. To count the other half of a
connecting path, measure distance from the neighboring terminal $(j',p)$.
Since the path length is $2m+1$, we now count \emph{odd} distances. Cell
$m$ is $U$ at distances $1,3,\ldots,m-3$ and $H$ at distance $m-1$.
For fixed $j'$ adjacent to $j$, the two orientations therefore contribute
\begin{equation}
 \sum_{p=\pm1}\sum_{a=1}^{m/2-1}2sp\sigma_{j'}
 =2s\sigma_{j'}(m/2-1)(1-1)=0 .
\end{equation}
There is no second sweep on a path to an end. Counting the terminal
and the four sweeps leaving it, we obtain
\begin{equation}\label{e:sweepcount}
 \begin{aligned}
 \bra{j,o}\partial_{b_*}S\ket{j,o}
 &=2so\sigma_j\big(1+4(m/2-1)\big)=2so\sigma_j(2m-3),\\
 \ip{q_j}{(\partial_{b_*}S)p_j}
 &=\tfrac12\sum_{o=\pm1}o\,2so\sigma_j(2m-3)=2s\sigma_j(2m-3).
 \end{aligned}
\end{equation}
Similarly, $\ip{q_i}{(\partial_aS)p_j}=2s\Id_{\{i=j\}}$ since $a$ acts
only on terminals. After division by $2s$, the contribution to the diagonal
of $M$ to first order in $b_*$ is
\begin{equation}\label{e:linear}
 a+(2m-3)b_*\sigma_j=
 \begin{cases}
       q+x,& j<k,\\
       q+y,& j\ge k .
 \end{cases}
\end{equation}

We estimate the error. Relative to equal amplitudes and zero
interior diagonal, the changes to the interior block and to $R$
have norms at most $Cs(|b_*|+m^{-29})$ and $Cs m^{-30}$,
respectively. Indeed, at most $24(m+1)$ field changes of size
$s m^{-30}$ enter a diagonal entry, and the graph has degree
at most four. The term in $a$ acts only at terminals.
Write $C^{(0)},R^{(0)}$ for the original interior and coupling blocks
and $C_0+V_1$ for the perturbed interior block. By the bidiagonal
calculation in Section~\ref{s:stable} and $|b_*|\le Cm^{-9}$,
\begin{equation}
 \begin{aligned}
 \norm{(C^{(0)})^{-1}}\norm{C_0+V_1-C^{(0)}}
 &\le(2m/s)Cs(|b_*|+m^{-29})\le Cm^{-8},\\
 \norm{(C_0+V_1)^{-1}}&\le(2m/s)(1-Cm^{-8})^{-1}\le4m/s.
 \end{aligned}
\end{equation}
The terminal block of $\mathcal L-\mathcal L_0$ vanishes. Its interior
block is
\begin{equation}
 -(C_0+V_1)^{-1}(R-R^{(0)})\T
 +(C_0+V_1)^{-1}(C_0+V_1-C^{(0)})(C^{(0)})^{-1}(R^{(0)})\T .
\end{equation}
Since $\norm{R^{(0)}}\le Cs$, we obtain
\begin{equation}\label{e:liftchange}
 \norm{\mathcal L-\mathcal L_0} \le C\left(\frac{m}{s}s m^{-30}
 +\frac{m^2}{s^2}s(|b_*|+m^{-29})s\right) \le C m^{-7},\qquad \norm{\mathcal L}\le
 C\sqrt m .
\end{equation}
The estimates hold on the entire segment from the original
matrix to the perturbed one. Also,
$\norm G\le4s(1+m^{-30})+2s(|a|+|b_*|)+Cs m^{-29}\le5s$.

At $x=y=0$, with the other variations first set to zero, $M$
is exactly $U_*+q\Id$ by \eqref{e:t}. Turning on these variations
along $0\le t\le1$ gives $\norm{\dot G(t)}\le Cs m^{-29}$. By
\eqref{e:diff} and \eqref{e:liftchange},
\begin{equation}
 \norm{\mathcal E(0,0)}
 \le \frac{1}{2s}\int_0^1\norm{\mathcal L(t)}^2\norm{\dot G(t)}\,\dd t
 \le Cm^{-28}.
\end{equation}
For $\partial=\partial_x$ or $\partial_y$, the terminal block of
$\partial G$ gives the same contribution with either lift. On the interiors,
$\norm{\partial V_1}\le 2s|\partial b_*|\le Cs/m$. Thus, extending $\partial V_1$ by zero at the
terminals, we obtain
\begin{equation}
 \mathcal L^*(\partial G)\mathcal L-\mathcal L_0^*(\partial G)\mathcal L_0
 =(\mathcal L-\mathcal L_0)^*(\partial V_1)\mathcal L
 +\mathcal L_0^*(\partial V_1)(\mathcal L-\mathcal L_0).
\end{equation}
Taking the block from the even to the odd space and using \eqref{e:linear}
therefore gives
\begin{equation}\label{e:derivativeerror}
\begin{aligned}
 \norm{\partial\mathcal E}
 &\le \frac{C}{m}\left(\norm{\mathcal L}+\norm{\mathcal L_0}\right)
              \norm{\mathcal L-\mathcal L_0}
 \le C m^{-15/2},\\
 \norm{\mathcal E(x,y)}
 &\le \norm{\mathcal E(0,0)}
   +(|x|+|y|)\max_{\partial=\partial_x,\partial_y}
                    \sup_{0\le t\le1}\norm{\partial\mathcal E(tx,ty)}\\
 &\le C m^{-28}+2Cm^{-8}m^{-15/2}\le Cm^{-14}.
\end{aligned}
\end{equation}
This proves \eqref{e:M}.

\smallskip
\noindent\emph{Choosing the two parameters.}
Let $w_0'=1$ and solve $(Mw')_j=0$ for $0\le j<D-1$ recursively. Starting at the
other end, let $v_{D-1}=1$ and solve $(M\T v)_j=0$ for $D-1\ge j>0$. All ratios
\begin{equation}\label{e:ratios}
               \rho_j=-w'_{j+1}/w'_j,\qquad
               \theta_j=-v_{j-1}/v_j
\end{equation}
in these recursions are in $[c_\gamma/2,1/2]$ for large $m$. In fact,
\begin{equation}\label{e:rec}
       \rho_j=\frac{M_{jj}-M_{j,j-1}/\rho_{j-1}}{M_{j,j+1}}
\end{equation}
where we omit the second term in the numerator when $j=0$. Similarly,
\begin{equation}\label{e:backwards}
       \theta_j=\frac{M_{jj}-M_{j+1,j}/\theta_{j+1}}{M_{j-1,j}},
\end{equation}
where we omit the second term in the numerator when $j=D-1$. To verify the bounds on the
ratios, suppose that $\rho_{j-1}\ge c_\gamma/2$. For $j<k$, \eqref{e:M} gives
\begin{equation}
 |\rho_j-(q+x)|
 \le \frac{|M_{jj}-(q+x)|+2|M_{j,j-1}|/c_\gamma
             +|q+x|\,|1-M_{j,j+1}|}{|M_{j,j+1}|}
 \le C_\gamma m^{-14}.
\end{equation}
The same estimate with $y$ holds for $j\ge k$. Starting at $j=0$
and using \eqref{e:q}, we obtain at each step
\begin{equation}
 c_\gamma/2\le q-m^{-8}-C_\gamma m^{-14}
 \le \rho_j\le q+m^{-8}+C_\gamma m^{-14}\le1/2 .
\end{equation}
Starting at $D-1$ and using \eqref{e:backwards} instead, we obtain
these bounds for $\theta_j$, with $|\theta_j-(q+y)|\le C_\gamma m^{-14}$
for $j\ge k$.

For $\partial=\partial_x$ or $\partial_y$, differentiating
\eqref{e:rec} before estimating gives, for $1\le j\le D-2$,
\begin{equation}
 \begin{aligned}
 M_{j,j+1}\partial\rho_j
 &=\partial M_{jj}-\rho_j\partial M_{j,j+1}
   -\frac{\partial M_{j,j-1}}{\rho_{j-1}}
   +\frac{M_{j,j-1}}{\rho_{j-1}^2}\partial\rho_{j-1}.
 \end{aligned}
\end{equation}
At $j=0$, the last two terms are absent. By \eqref{e:M},
\begin{equation}
 |\partial\rho_j| \le C_\gamma+ \frac{|M_{j,j-1}|}{|M_{j,j+1}|\rho_{j-1}^2}
 |\partial\rho_{j-1}| \le C_\gamma+C_\gamma m^{-14}|\partial\rho_{j-1}|.
\end{equation}
For $\theta_j$, the coefficient of $|\partial\theta_{j+1}|$ is
$|M_{j+1,j}|/(|M_{j-1,j}|\theta_{j+1}^2)\le C_\gamma m^{-14}$
by \eqref{e:backwards}. The two initial derivatives are bounded by
$C_\gamma$. Thus, for $C_\gamma m^{-14}\le1/2$,
\begin{equation}
 \max_j|\partial\rho_j|+\max_j|\partial\theta_j|
 \le 2C_\gamma\sum_{a=0}^{D-2}(C_\gamma m^{-14})^a\le4C_\gamma.
\end{equation}

Consider the geometric means
\begin{equation}\label{e:mean}
 f=|w'_k|^{1/k}
       =\left(\prod_{j=0}^{k-1}\rho_j\right)^{1/k},\qquad
 g=|v_{k-1}|^{1/k}
       =\left(\prod_{j=k}^{D-1}\theta_j\right)^{1/k}.
\end{equation}
Bounding each geometric mean by the smallest and largest ratios in the corresponding
product, we obtain
\begin{equation}
 \begin{aligned}
 |f-(q+x)|&\le\max_{0\le j<k}|\rho_j-(q+x)|\le C_\gamma m^{-14},\\
 |g-(q+y)|&\le\max_{k\le j<D}|\theta_j-(q+y)|\le C_\gamma m^{-14}.
 \end{aligned}
\end{equation}
Consequently, the continuous map
\begin{equation}\label{e:fixedpoint}
         (x,y)\longmapsto (x+q-f,y+q-g)
\end{equation}
sends $[-m^{-8},m^{-8}]^2$ into $[-C_\gamma m^{-14},C_\gamma m^{-14}]^2$.
By Brouwer's fixed point theorem, for large $m$, it has a fixed
point $(x_0,y_0)$, at which $f=g=q$. The derivatives
of $\log f,\log g$ are bounded independently of $D$. Indeed,
\begin{equation}
 |\partial\log f|+|\partial\log g|
 \le \frac1k\sum_{j=0}^{k-1}\frac{|\partial\rho_j|}{\rho_j}
    +\frac1k\sum_{j=k}^{D-1}\frac{|\partial\theta_j|}{\theta_j}
 \le C_\gamma .
\end{equation}
Since $\max\{|x_0|,|y_0|\}\le C_\gamma m^{-14}$, the square
$\max\{|x-x_0|,|y-y_0|\}\le c'_\gamma/D$ lies in $[-m^{-8},m^{-8}]^2$
for large $m$. Throughout this smaller square, by $2k=D$,
\begin{equation}
 \left|\log\frac{|w'_k|}{q^k}\right| +\left|\log\frac{|v_{k-1}|}{q^k}\right|
 =k\left(\left|\log\frac{f(x,y)}{f(x_0,y_0)}\right|
 +\left|\log\frac{g(x,y)}{g(x_0,y_0)}\right|\right) \le C_\gamma
 k\,\frac{2c'_\gamma}{D}\le\frac1{10}
\end{equation}
if $c'_\gamma$ is sufficiently small. Thus, the set of parameters
in the original square satisfying
\begin{equation}\label{e:match}
        e^{-1/10}q^k\le |w'_k|,\ |v_{k-1}|\le e^{1/10}q^k
\end{equation}
has area at least $(2c'_\gamma/D)^2$. We use this measurable set
in the integration below, so no measurable choice of a fixed point is needed.

For either pair of fields, write $u$ for the common shift and $z$ for
$a$ or $b_*$. By \eqref{e:control}, the two Jacobians we need are
\begin{equation}
 \begin{aligned}
 \left|\det\frac{\partial(a,b_*)}{\partial(x,y)}\right|
 &=\left|\det\begin{pmatrix}
 1/2&1/2\\1/(4m-6)&-1/(4m-6)
 \end{pmatrix}\right|=\frac1{2(2m-3)},\\
 \left|\det\frac{\partial(1/2+u-sz,1/2+u+sz)}{\partial(u,z)}\right|
 &=\left|\det\begin{pmatrix}1&-s\\1&s\end{pmatrix}\right|=2s.
 \end{aligned}
\end{equation}
Integrating in the two common shifts and in $x,y$, we obtain a volume
in the four fields of at least
\begin{equation}\label{e:fieldvolume}
 \frac{(2s)^2}{2(2m-3)}(2s m^{-30})^2
          \left(\frac{2c'_\gamma}{D}\right)^2
                 \ge c_\gamma s^4 m^{-61}D^{-2}.
\end{equation}
The four fields stay in $[0,1]$ since $s\le1/8$ and $q\le1/4$.
The remaining $24(m+1)-4$ fields each have a window of length $2sm^{-30}$.
For each amplitude, the window has length $2sm^{-30}/t_0$. Since
$s\ge t_0/(2m^6)$, the conditional probability is at least
\begin{equation}
 \begin{aligned}
 &c_\gamma s^4m^{-61}D^{-2}
   (2sm^{-30})^{24(m+1)-4}(2sm^{-30}/t_0)^m\\
 &\qquad\ge c_\gamma m^{-85}4^{-m}
     (c_\gamma m^{-36})^{25m+20}
 \ge \exp(-C_\gamma m\log m).
 \end{aligned}
\end{equation}
The bound is uniform in $\delta$ subject to \eqref{e:q}.

\smallskip
\noindent\emph{The residuals.}
Summing over the second half of the counter and using $v_{D-1}=1$,
$(Mw')_j=0$ for $j<D-1$ and $(M\T v)_j=0$ for $j>0$, we obtain
\begin{equation}\label{e:current}
 \begin{aligned}
 (Mw')_{D-1} &=\sum_{j=k}^{D-1}\big(v_j(Mw')_j-w'_j(M\T v)_j\big)
 =\sum_{\substack{j\ge k\\ i<k}} (v_jM_{ji}w'_i-v_iM_{ij}w'_j)\\
 &=M_{k,k-1}v_k w'_{k-1}-M_{k-1,k}v_{k-1} w'_k .
 \end{aligned}
\end{equation}
By \eqref{e:M} and the bounds on the ratios,
\begin{equation}
 \left|\frac{M_{k,k-1}v_k w'_{k-1}}{M_{k-1,k}v_{k-1} w'_k}\right|
 =\frac{|M_{k,k-1}|}{|M_{k-1,k}|\,\theta_k\rho_{k-1}}
 \le C_\gamma m^{-14}.
\end{equation}
On the other hand, by \eqref{e:match},
\begin{equation}
 e^{-1/5}\delta\le 2s|v_{k-1}w'_k|\le e^{1/5}\delta.
\end{equation}
Since $M_{k-1,k}=1+O(m^{-14})$, we conclude that
\begin{equation}
 \frac{\delta}{2}\le 2s|(Mw')_{D-1}|\le 2\delta,
 \qquad (M\T v)_0=v\T M w'=(Mw')_{D-1}.
\end{equation}

Identify $w'$ with $\sum_j w'_j p_j$ and $v$ with $\sum_j v_j q_j$
on the terminals. In these coordinates, \eqref{e:normalized} and the
recursions give
\begin{equation}
 Sw'=2s(Mw')_{D-1}q_{D-1},\qquad
 Sv=2s(M\T v)_0p_0 .
\end{equation}
Thus, by \eqref{e:lift} and $v_{D-1}=1$,
\begin{equation}
 \norm{G\mathcal L w'}=\norm{G\mathcal L v}=2s|(Mw')_{D-1}|,\qquad \ip{\mathcal L
 v}{G\mathcal L w'} =\ip{v}{Sw'}=2s(Mw')_{D-1}.
\end{equation}
We next estimate the norms of the two lifts.
By the ratio bounds,
\begin{equation}\label{e:terminalnorms}
  1\le\norm{w'}^2,\ \norm v^2\le\sum_{j=0}^{\infty}4^{-j}=4/3.
\end{equation}
For $w=w'$ or $v$, disjointness of the supports in \eqref{e:norms} gives
\begin{equation}
 (1+3m)\norm w^2\le\norm{\mathcal L_0w}^2\le(1+4m)\norm w^2.
\end{equation}
Combining this with \eqref{e:liftchange} and \eqref{e:terminalnorms}, we find
\begin{equation}
 \sqrt{1+3m}-Cm^{-7}\le\norm{\mathcal L w}
 \le\sqrt{4(1+4m)/3}+Cm^{-7}.
\end{equation}
Take $u_+=\mathcal L w'/\norm{\mathcal L w'}$ and
$u_-=\pm\mathcal L v/\norm{\mathcal L v}$, choosing the sign to make the
coupling positive. The lifts have opposite $\rev$-parities and hence are
orthogonal. We conclude that
\begin{equation}
 \max_{\alpha=\pm1}\norm{Gu_\alpha} =\frac{2s|(Mw')_{D-1}|}{\min\{\norm{\mathcal L
 w'},\norm{\mathcal L v}\}} \le C\frac{\delta}{\sqrt m},\qquad \tau=\ip{u_+}{Gu_-}
 =\frac{2s|(Mw')_{D-1}|}{\norm{\mathcal L w'}\norm{\mathcal L v}}
 \asymp\frac{\delta}{m}.
\end{equation}
This proves \eqref{e:tau}.

\smallskip
\noindent\emph{The two readings.}
On the paths with both indices below $k$ and the paths to ends
from zero, $B=1$ and $K_c=0$. On the paths with both indices at
least $k$ and those to ends from $D-1$, $B=-1$ and $K_c=0$.
Since each interior equation involves only the terminals of its path,
for $O=B-\Id$ or $K_c$, we have
\begin{equation}
 O\mathcal L w'=O\mathcal L\sum_{j\ge k-1}w'_jp_j .
\end{equation}
Likewise, for $O=B+\Id$ or $K_c$, we have
$O\mathcal L v=O\mathcal L\sum_{j\le k}v_jq_j$.
By \eqref{e:ratios} and \eqref{e:match},
\begin{equation}\label{e:cutmass}
 \begin{aligned}
 \sum_{j\ge k-1}|w'_j|^2+\sum_{j\le k}|v_j|^2
 &\le |w'_k|^2\left(\rho_{k-1}^{-2}+\sum_{a\ge0}4^{-a}\right)
   +|v_{k-1}|^2\left(\theta_k^{-2}+\sum_{a\ge0}4^{-a}\right)\\
 &\le C_\gamma q^{2k}=C_\gamma\delta/(2s).
 \end{aligned}
\end{equation}
Dividing by the norms of the lifts and using \eqref{e:liftchange}, we obtain
\begin{equation}\label{e:signreading}
 \norm{(B-\alpha)u_\alpha}+\norm{K_c u_\alpha}
 \le C_\gamma\frac{\norm{\mathcal L}}{\sqrt m}\sqrt{\delta/s}
 \le C_\gamma\sqrt{\delta/s}.
\end{equation}
Here, an additive error of order $m^{-7}$ from replacing the lift by $\mathcal L_0$
would be much larger than $\sqrt{\delta/s}$.

For the physical bond $A$, we can afford this error. Let $P_{\rm exc}$ project onto
the words in which the $m$th letter is $H$ or $P$. There are at most four such
positions on each path, two on each sweep. On all other words, $A=B$. Write $w$ for
either of the terminal vectors $\sum_j w'_j p_j$ and $\sum_j v_j q_j$. Each terminal
meets four paths, and the columns of $\mathcal L_0$ in the oriented basis have
disjoint supports with nonzero entries of modulus one. Thus, by
\eqref{e:terminalnorms} and \eqref{e:liftchange},
\begin{equation}
 \norm{P_{\rm exc}\mathcal L_0 w}^2\le 4\cdot4\norm w^2,\qquad
 \norm{P_{\rm exc}\mathcal L w}\le 4\norm w+C m^{-7}\norm w\le C.
\end{equation}
For the corresponding sign $\alpha$, it follows that
\begin{equation}
 2\sqrt{d_\alpha}=\norm{(A-\alpha)u_\alpha}
 \le \norm{(B-\alpha)u_\alpha}
       +2\frac{\norm{P_{\rm exc}\mathcal L w}}{\norm{\mathcal L w}}
 \le C_\gamma\sqrt{\delta/s}+\frac{C}{\sqrt m}.
\end{equation}
This proves the remaining estimate in \eqref{e:read} and the upper bound in \eqref{e:wrong}.

For the matching lower bound, consider the paths of length $m$ from the extreme
terminals. Subtraction at zero supplies $z=0$ with carry one at the last digit,
so $x=z\oplus1=1$. Addition at $D-1$ supplies $z=x=1$ with carry one. In both
cases, the $m$th cell at the final vertex is $P(0,1,1)$ up to orientation. The
bond is unchanged by complementation. Consequently, its value at all these last
vertices is the same and must disagree with one of the two desired signs. Fix this
sign $\alpha$ and take the corresponding terminal vector $w$. At the extreme in
question, each orientation has coefficient of modulus $1/\sqrt2$ and gives two final
vertices at even distance $m$. Let $P_{\rm end}$ project onto these four vertices. No
other terminal contributes there in $\mathcal L_0$. Hence,
\begin{equation}\label{e:endmass}
 \norm{P_{\rm end}\mathcal L_0 w}^2=2\cdot 2\cdot(1/\sqrt2)^2=2.
\end{equation}
Since $A=-\alpha$ on these vertices, \eqref{e:liftchange} gives
\begin{equation}
 \begin{aligned}
 \norm{P_{\rm end}\mathcal L w}
 &\ge \sqrt2-\norm{\mathcal L-\mathcal L_0}\norm w
 \ge \sqrt2-Cm^{-7},\\
 d_\alpha&\ge\frac{\norm{P_{\rm end}\mathcal L w}^2}{\norm{\mathcal L w}^2}
 \ge\frac{(\sqrt2-Cm^{-7})^2}{Cm}\ge\frac{c}{m}.
 \end{aligned}
\end{equation}
This proves the lower bound for the sum in \eqref{e:wrong}. Only one sign was needed.

\smallskip
\noindent\emph{The third singular value.}
The singular values of $U_*$ are $0,1,\ldots,1$, since
$U_*^*U_*=\Id-\pr{0}$ in the coordinate basis. By \eqref{e:M} and
\eqref{e:q},
\begin{equation}
 \norm{M-U_*}\le q+m^{-8}+Cm^{-14}<1/2,\qquad
 S^2=4s^2\begin{pmatrix}M\T M&0\\0&MM\T\end{pmatrix}
\end{equation}
in the even and odd bases, in that order. Thus, at most one singular
value of $M$ is below $1/2$. Block elimination gives
\begin{equation}\label{e:congruence}
        G=\begin{pmatrix}1&R C^{-1}\\0&1\end{pmatrix}
             \begin{pmatrix}S&0\\0&C\end{pmatrix}
             \begin{pmatrix}1&0\\C^{-1}R\T&1\end{pmatrix},
            \qquad C=C_0+V_1 .
\end{equation}
Write $s_3$ for the third singular value in increasing order. Each singular value of $2sM$
occurs twice for $S$, so $s_3(S)\ge s$. Since $\norm{C^{-1}}\le Cm/s$ and $\norm R\le Cs$,
the two triangular factors in \eqref{e:congruence} have inverses of norm at most $1+\norm{RC^{-1}}\le Cm$.
The variational characterization of singular values gives
\begin{equation}
 s_3(G)\ge
 \frac{s_3(S\oplus C)}{(1+\norm{RC^{-1}})^2}
 \ge\frac{\min\{s,cs/m\}}{C m^2}
 \ge\frac{cs}{m^3}.
\end{equation}
This completes the proof of Lemma~\ref{l:doublet}. \qed

\begin{remark}\label{r:exact}
For both Theorems~\ref{t:cov} and~\ref{t:gibbs}, we can choose the
vectors in Lemma~\ref{l:doublet} so that their span is invariant
under $G$. Write $\Pi$ for the spectral
projection of $G$ corresponding to its two smallest absolute
eigenvalues. Since $u_+$ and $u_-$ are orthonormal, \eqref{e:tau} gives
\begin{equation}
 \max_{|a|^2+|b|^2=1}\norm{G(au_++bu_-)}
 \le(\norm{Gu_+}^2+\norm{Gu_-}^2)^{1/2}\le C\delta .
\end{equation}
Thus, the second singular value in increasing order is at most $C\delta$.
On $\ran(1-\Pi)$, Lemma~\ref{l:doublet} gives
$\norm{Gv}\ge cs m^{-3}\norm v$, whence
\begin{equation}\label{e:projectionerror}
 \norm{(1-\Pi)u_\alpha}
 \le \frac{Cm^3}{s}\norm{Gu_\alpha}\le C_\gamma m^9\delta.
\end{equation}
By anticommutation, $\Pi$ commutes with $\rev$. The two normalized
projections $u'_\alpha=\Pi u_\alpha/\norm{\Pi u_\alpha}$ therefore have
opposite parities. Moreover,
\begin{equation}
 \norm{u'_\alpha-u_\alpha}^2
 =2(1-\norm{\Pi u_\alpha})
 =\frac{2\norm{(1-\Pi)u_\alpha}^2}{1+\norm{\Pi u_\alpha}}
 \le C_\gamma m^{18}\delta^2.
\end{equation}
Since $\rev G\rev=-G$, we have
$\ip{u'_\alpha}{Gu'_\alpha}=-\ip{u'_\alpha}{Gu'_\alpha}=0$.
Thus, the matrix of $G$ on $\ran\Pi$ in this basis is $\tau'X$.
Using $G\Pi=\Pi G$, we obtain
\begin{equation}
 \tau-\norm{\Pi u_+}\norm{\Pi u_-}\tau' =\ip{u_+}{Gu_-}-\ip{\Pi u_+}{G\Pi u_-}
 =\ip{(1-\Pi)u_+}{(1-\Pi)Gu_-}.
\end{equation}
By \eqref{e:projectionerror}, $1-\norm{\Pi u_\alpha}^2
\le C_\gamma m^{18}\delta^2$. Consequently, by \eqref{e:tau} and \eqref{e:q},
\begin{equation}\label{e:projectedcoupling}
 \begin{aligned}
 |\tau'-\tau|
 &\le\frac{\norm{(1-\Pi)u_+}\norm{Gu_-}
         +|\tau|(1-\norm{\Pi u_+}\norm{\Pi u_-})}
              {\norm{\Pi u_+}\norm{\Pi u_-}}\\
 &\le C_\gamma(m^9\delta^2+m^{18}\delta^3)
 \le C_\gamma m^9\delta^2=o(\delta/m).
 \end{aligned}
\end{equation}
In particular, $\tau'>0$ for large $m$. The change in each norm
in \eqref{e:read} is at most $C_\gamma m^9\delta=o(\sqrt{\delta/s})$.
For the projection $P_\alpha=(1-\alpha A)/2$,
\begin{equation}
 \left|\norm{P_\alpha u'_\alpha}^2-d_\alpha\right|
 \le 2\norm{u'_\alpha-u_\alpha}\le C_\gamma m^9\delta=o(m^{-1}).
\end{equation}
Thus, \eqref{e:wrong} holds for the projected vectors as well.
Henceforth, we drop the primes. In particular,
\begin{equation}
 \Pi=\pr{u_+}+\pr{u_-},\qquad Gu_\alpha=\tau u_{-\alpha}
 \quad(\alpha=\pm1).
\end{equation}
\end{remark}

On the two counter events, let $\lambda_l,\lambda_r$ be
eigenvalues of $G_l,G_r$, respectively. If $\lambda_l$ lies
outside the selected pair, we use $\norm{G_r}\le5s_r$. Otherwise,
$|\lambda_l|\le C\delta$ by Remark~\ref{r:exact}. Thus, if at least
one level lies outside its pair, Lemma~\ref{l:doublet} and
$s_r=s_l/m^6$ give
\begin{equation}\label{e:countersep}
 |\lambda_l+\lambda_r| \ge\big||\lambda_l|-|\lambda_r|\big| \ge\begin{cases} s_l
 m^{-3}(c-5m^{-3}),&\lambda_l\text{ outside its pair},\\ s_l
 m^{-9}(c-Cm^9\delta/s_l),&\lambda_l\text{ in its pair} \end{cases} \ \ge c_\gamma
 m^{-9}
\end{equation}
for large $m$, by \eqref{e:q}.

\subsection{The four-dimensional matrix}\label{s:four}

We now give the argument common to the two choices of the Hamiltonian between the
counters. In the space of the two
counters and the intervening spins, consider an isometry $Q$ with
four columns
\begin{equation}\label{e:Q}
 Q_{\alpha\beta}=u_\alpha^l\otimes u_\beta^r\otimes w_{\alpha\beta},
                \qquad \alpha,\beta=\pm1,
\end{equation}
where $u_\alpha^l,u_\beta^r$ satisfy Lemma~\ref{l:doublet} on the
respective counters. In both applications, we take the projected
vectors of Remark~\ref{r:exact}. The $w_{\alpha\beta}$ are arbitrary
unit vectors. Put $P=QQ^*$ and $P^\perp=\Id-P$.
Given a self-adjoint matrix $H$ on this space, set
\begin{equation}\label{e:off}
 R_*=P^\perp H Q,\qquad
 D_\perp(z)=P^\perp(H-z)P^\perp\big|_{\ran P^\perp}.
\end{equation}
In \eqref{e:eff}, take $|J|=\delta$ and the couplings
$\tau_l,\tau_r$ given by \eqref{e:tau}. Subscripts $l,r$ on $X,Z$ refer to the two sign
indices of \eqref{e:Q}. Let $A_i,A_j$ be the physical bonds of
Section~\ref{s:cells} on the left and right counters, respectively.

We use two different estimates for the coupling to $\ran P^\perp$. The first
inequality below controls the error in the four-dimensional matrix on the scale of
the separation $\delta/m^2$ of the two positive eigenvalues of $F$. The second controls the
norm of the part of an eigenvector in $\ran P^\perp$.
\begin{lemma}\label{l:four}
Suppose $m\asymp\log n$. Let $E$ be real and suppose that for
$|z-E|\le2\delta$ the inverse of $D_\perp(z)$ exists, with
\begin{align}
 \norm{Q^*H Q-E-F}+\norm{R_*^*D_\perp(z)^{-1}R_*}
      &\le C_\gamma m^{-12}\delta,\label{e:small}\\
 \norm{D_\perp(z)^{-1}R_*}&\le C_\gamma m^{-10}.\label{e:tail}
\end{align}
For all sufficiently large $m$, there are two eigenstates
$\psi,\psi'$ of $H$ with energies within $2\delta$ of $E$ and
$E_\psi-E_{\psi'}\asymp\delta/m^2$, satisfying
\eqref{e:matrix}--\eqref{e:cov}.
\end{lemma}

\begin{proof}
The eigenspaces of $X_l X_r$ with eigenvalues $h=\pm1$ reduce $F$. In the respective bases
\begin{equation}\label{e:symmetrybasis}
      \frac{\ket{++}+h\ket{--}}{\sqrt2},\qquad
      \frac{\ket{+-}+h\ket{-+}}{\sqrt2},
\end{equation}
the matrices and their positive eigenvalues are
\begin{equation}\label{e:two}
  \begin{pmatrix}
      J&\tau_r+h\tau_l\\
      \tau_r+h\tau_l&-J
  \end{pmatrix},\qquad
   \mu_h=\sqrt{\delta^2+(\tau_r+h\tau_l)^2}.
\end{equation}
The other eigenvalue in each space is $-\mu_h$. By \eqref{e:tau},
\begin{equation}\label{e:omega}
       \omega_0\coloneqq\mu_+-\mu_-=
          \frac{4\tau_l\tau_r}{\mu_++\mu_-}
                         \asymp\frac{\delta}{m^2}.
\end{equation}
Each positive eigenvalue is therefore simple and its distance to the other
three is at least $c\delta/m^2$. Let $a_h$ be its unit eigenvector.
Since $Z_b$ anticommutes with $X_l X_r$ for $b=l,r$, the vectors
$Z_ba_h$ and $a_h$ have opposite symmetries. In the basis
\eqref{e:symmetrybasis}, the positive spectral projection of
$F|_h$ is $(\Id+F|_h/\mu_h)/2$. Thus,
\begin{equation}\label{e:sign}
 \begin{aligned}
 \ip{a_h}{Z_ba_h}
 &=\ip{X_lX_ra_h}{X_lX_rZ_ba_h}=-\ip{a_h}{Z_ba_h}=0,\\
 \ip{a_h}{Z_lZ_ra_h}
 &=\tr\left[\begin{pmatrix}1&0\\0&-1\end{pmatrix}
          \frac{\Id+F|_h/\mu_h}{2}\right]
 =\tfrac12\left(1+\frac J{\mu_h}-1+\frac J{\mu_h}\right)=\frac J{\mu_h}.
 \end{aligned}
\end{equation}
In particular,
\begin{equation}\label{e:signerror}
    1-\frac{\delta}{\mu_h}
      =\frac{(\tau_r+h\tau_l)^2}{\mu_h(\mu_h+\delta)}
             \le C m^{-2}.
\end{equation}
For $h=+1$, the last expression is also bounded below by $c m^{-2}$.

For $h=\pm1$, put $z_h^0=E+\mu_h$. Since $\mu_h=\delta(1+O(m^{-2}))$, both
points are in the indicated window with distance at least $\delta/2$ from its
boundary. The vector
\begin{equation}\label{e:trialvector}
          Q a_h-D_\perp(z_h^0)^{-1}R_* a_h
\end{equation}
has norm at least one. In the coordinates of $Q$ and $\ran P^\perp$,
using $Fa_h=\mu_ha_h$, we have
\begin{equation}\label{e:trialresidual}
 \begin{pmatrix}Q^*HQ-z_h^0&R_*^*\\ R_*&D_\perp(z_h^0)\end{pmatrix}
 \binom{a_h}{-D_\perp(z_h^0)^{-1}R_*a_h}
 =\binom{(Q^*HQ-E-F-R_*^*D_\perp(z_h^0)^{-1}R_*)a_h} {R_*a_h-R_*a_h}.
\end{equation}
Choosing $z_h\in\spec H$ closest to $z_h^0$, we obtain from the
spectral theorem and \eqref{e:small} that
\begin{equation}\label{e:window}
 |z_h-z_h^0| \le\frac{\norm{(Q^*HQ-E-F-R_*^*D_\perp(z_h^0)^{-1}R_*)a_h}}
 {(1+\norm{D_\perp(z_h^0)^{-1}R_*a_h}^2)^{1/2}} \le C_\gamma m^{-12}\delta .
\end{equation}
The two error intervals are disjoint by \eqref{e:omega} and
are contained in $[E-2\delta,E+2\delta]$. For a normalized eigenvector
$\psi_h=Qa+b$, $Pb=0$, of $H$ at $z_h$, we have
\begin{equation}\label{e:eigenequations}
 b=-D_\perp(z_h)^{-1}R_* a,\qquad
 (Q^* H Q-z_h-R_*^*D_\perp(z_h)^{-1}R_*)a=0 .
\end{equation}

In particular,
\begin{equation}
 \begin{aligned}
 (F-\mu_h)a
 &=(E+F-Q^*HQ)a+(z_h-z_h^0)a
   +R_*^*D_\perp(z_h)^{-1}R_*a .
 \end{aligned}
\end{equation}
By $\norm a\le1$, \eqref{e:small}, \eqref{e:tail}, and \eqref{e:window}, we obtain
\begin{equation}\label{e:compressedresidual}
 \norm b\le C_\gamma m^{-10},\qquad
 \norm{(F-\mu_h)a}\le C_\gamma m^{-12}\delta.
\end{equation}
The distance from $\mu_h$ to the remaining spectrum of $F$ is
$\omega_0$ for large $m$. Projecting onto $a_h^\perp$ and using
\eqref{e:omega}, we obtain
\begin{equation}\label{e:eigendirection}
 \norm{a-\ip{a_h}{a}a_h}
 \le\frac{\norm{(F-\mu_h)a}}{\omega_0}
 \le\frac{C_\gamma m^{-12}\delta}{c\delta/m^2}\le C_\gamma m^{-10}.
\end{equation}
Choosing the phase so that $\ip{a_h}{a}\ge0$, we conclude that
\begin{equation}\label{e:vector}
 \begin{aligned}
 \norm{\psi_h-Qa_h}
 &=\sqrt{2(1-\ip{a_h}{a})}\le\sqrt{2(1-|\ip{a_h}{a}|^2)}\\
 &=\sqrt{2\norm b^2+2\norm{a-\ip{a_h}{a}a_h}^2}
 \le C_\gamma m^{-10}.
 \end{aligned}
\end{equation}
With $\psi=\psi_+$ and $\psi'=\psi_-$, \eqref{e:window} gives
\begin{equation}\label{e:actual}
 E_\psi-E_{\psi'}=\omega_0+O_\gamma(m^{-12}\delta)\asymp\delta/m^2 .
\end{equation}

\smallskip
\noindent\emph{The physical bonds.}
A direct application of the norm bound on $(A-\alpha)u_\alpha$ in
\eqref{e:read} loses a square root. We compute the compression of the bond
to the span of the two vectors. Since $\rev A\rev=A$ and $A^2=\Id$,
\begin{equation}
 \ip{u_+}{Au_-}=\ip{\rev u_+}{A\rev u_-}=-\ip{u_+}{Au_-}=0,\quad
 d_\alpha=\ip{u_\alpha}{\frac{\Id-\alpha A}{2}u_\alpha}
 =\frac{1-\alpha\ip{u_\alpha}{Au_\alpha}}2 .
\end{equation}
Although the middle vector in \eqref{e:Q} may depend on both signs,
the two counter factors force the matrix elements of the product to
vanish off the diagonal. Indeed, distinguishing the two ends by
superscripts $l,r$, we have
\begin{equation}
 \begin{aligned}
 \ip{Q_{\alpha'\beta'}}{A_i A_j Q_{\alpha\beta}}
 &=\ip{u_{\alpha'}^l}{A_i u_\alpha^l}
   \ip{u_{\beta'}^r}{A_j u_\beta^r}
   \ip{w_{\alpha'\beta'}}{w_{\alpha\beta}}\\
 &=\Id_{\{\alpha'=\alpha,\ \beta'=\beta\}}\,
   \alpha(1-2d_\alpha^l)\,\beta(1-2d_\beta^r).
 \end{aligned}
\end{equation}
Here, the last inner product is one whenever the first two factors
are nonzero. Replacing either bond by the identity and using
$\alpha(1-2d_\alpha)=d_--d_++\alpha(1-d_+-d_-)$, we obtain,
with $A_l^{\rm phys}=A_i$ and $A_r^{\rm phys}=A_j$,
\begin{align}
 Q^* A_b^{\rm phys}Q
     &=(d_-^b-d_+^b)\Id+(1-d_+^b-d_-^b)Z_b,\quad b=l,r,\label{e:affine}\\
 Q^*A_i A_j Q&=(Q^*A_iQ)(Q^*A_jQ).\label{e:product}
\end{align}

By \eqref{e:sign}, the terms linear in $Z_l$ or $Z_r$ have zero expectation.
Consequently,
\begin{equation}
 \begin{aligned}
 \ip{Qa_h}{A_b^{\rm phys}Qa_h}&=d_-^b-d_+^b,\qquad b=l,r,\\
 \ip{Qa_h}{A_i A_j Qa_h} &=(d_-^l-d_+^l)(d_-^r-d_+^r)
 +(1-d_+^l-d_-^l)(1-d_+^r-d_-^r)\frac J{\mu_h}.
 \end{aligned}
\end{equation}
Subtracting the product of the two expectations cancels the first term
in the expansion of $\ip{Qa_h}{A_i A_j Qa_h}$. Since $|J|=\delta$, we obtain, for large $m$,
\begin{equation}\label{e:deficit}
    |\Cov_{Qa_h}(A_i,A_j)|=
       (1-d_+^l-d_-^l)(1-d_+^r-d_-^r)\frac{\delta}{\mu_h}.
\end{equation}
By \eqref{e:vector}, replacing $Qa_h$ by $\psi_h$ changes the expectation
of any contraction $O$ by at most
\begin{equation}
 \left|\ip{\psi_h-Qa_h}{O\psi_h}\right|
   +\left|\ip{Qa_h}{O(\psi_h-Qa_h)}\right|
 \le 2\norm{\psi_h-Qa_h}\le C_\gamma m^{-10}.
\end{equation}
Applying this to $A_i,A_j,A_iA_j$ and expanding \eqref{e:deficit},
we find
\begin{equation}
 \begin{aligned}
 &\left|1-|\Cov_{\psi_h}(A_i,A_j)|-\sum_{b=l,r}(d_+^b+d_-^b)\right| \le
 6\norm{\psi_h-Qa_h} +(d_+^l+d_-^l)(d_+^r+d_-^r)+1-\frac{\delta}{\mu_h}\\
 &\qquad \le C_\gamma m^{-10}+C_\gamma m^{-2}+Cm^{-2} \le C_\gamma m^{-2}
 \end{aligned}
\end{equation}
by \eqref{e:wrong} and \eqref{e:signerror}. Since each $d_+^b+d_-^b$
is between $c/m$ and $C_\gamma/m$, this proves \eqref{e:cov}.

It remains to see that both bonds couple the same two states. For $b=l,r$, the
unit vector $Z_ba_+$ lies in the negative symmetry space of $X_lX_r$. In that
space, the eigendirections of $F$ have eigenvalues $\mu_-$ and $-\mu_-$.
Therefore,
\begin{equation}\label{e:commutator}
 (\mu_++\mu_-)\sqrt{1-|\ip{a_-}{Z_b a_+}|^2} \le \norm{(F-\mu_+)Z_b a_+}
 =\norm{[F,Z_b]a_+}\le 2\tau_b .
\end{equation}
Since $0\le|\ip{a_-}{Z_ba_+}|\le1$, it follows that
\begin{equation}
 1-|\ip{a_-}{Z_ba_+}|
 \le 1-|\ip{a_-}{Z_ba_+}|^2
 \le\frac{4\tau_b^2}{(\mu_++\mu_-)^2}\le Cm^{-2}.
\end{equation}
By \eqref{e:vector}, \eqref{e:affine} and $\ip{a_-}{a_+}=0$,
\begin{equation}
 \begin{aligned}
 &\left|\ip{\psi_-}{A_b^{\rm phys}\psi_+} -(1-d_+^b-d_-^b)\ip{a_-}{Z_ba_+}\right|
 =\left|\ip{\psi_-}{A_b^{\rm phys}\psi_+} -\ip{Qa_-}{A_b^{\rm phys}Qa_+}\right|\\
 &\qquad \le\norm{\psi_--Qa_-}+\norm{\psi_+-Qa_+}\le C_\gamma m^{-10}.
 \end{aligned}
\end{equation}
Consequently,
\begin{equation}\label{e:bondentry}
 \begin{aligned}
 1-|\ip{\psi_-}{A_b^{\rm phys}\psi_+}|
 &=d_+^b+d_-^b+(1-d_+^b-d_-^b)(1-|\ip{a_-}{Z_ba_+}|)+O_\gamma(m^{-10})\\
 &=d_+^b+d_-^b+O_\gamma(m^{-2}).
 \end{aligned}
\end{equation}
This proves \eqref{e:matrix} by \eqref{e:wrong}. Summing
\eqref{e:bondentry} over the two bonds and comparing with the
covariance estimate above, we obtain, for either $\phi=\psi,\psi'$,
\begin{equation}\label{e:deficitidentity}
 1-|\Cov_\phi(A_i,A_j)|=
    \sum_{b\in\{i,j\}}\big(1-|\ip{\psi'}{A_b\psi}|\big)
                +O_\gamma(m^{-2}).\qedhere
\end{equation}
\end{proof}

For comparison, if one uses the signs $B_l,B_r$ in place of the
two bonds, the probabilities of a wrong reading in the compression
are at most $C_\gamma\delta/s$ at the respective scale $s$ by
\eqref{e:read}. Indeed, on the counter space, $B^2=\Id$, so
\begin{equation}
 \ip{u_\alpha}{\frac{\Id-\alpha B}{2}u_\alpha}
 =\tfrac14\norm{(B-\alpha)u_\alpha}^2\le C_\gamma\delta/s .
\end{equation}
Repeating the calculation of \eqref{e:deficit} and using \eqref{e:vector}, we find
\begin{equation}
 1-|\Cov_{\psi_h}(B_l,B_r)|
 =\frac{(\tau_r+h\tau_l)^2}{\mu_h(\mu_h+\delta)}
    +O_\gamma(m^6\delta+m^{-10}).
\end{equation}
For $h=+1$, this is of order $m^{-2}$ by \eqref{e:tau}. For $h=-1$,
the difference $\tau_r-\tau_l$ can be small, so the argument gives
only the upper bound.

\section{A translation-covariant interaction and proof of Theorem~\ref*{t:cov}}\label{s:translated}

We use a single excitation in the
interval between the two counters. There are two possible states
of the excitation at a given site of this interval, and we allow
transitions between them only at the two ends. To see both signs,
a term in the characteristic polynomial has to traverse the whole
interval twice.

\subsection{The interaction and the invariant subspace}\label{s:triple}

Use the words \eqref{e:word} and the left and right copies chosen
in Section~\ref{s:cells}. A third collection, used between the counters, takes
$(a_1,a_2)=(0,1)$ with no complementation. There are two types, given by
$a_8=0,1$. Each has an empty state $O$ given by $a_3=\cdots=a_7=0$, and two
excited states $V,N$. For $V$, change bit $a_3$ in type zero and all four bits
$a_3,\ldots,a_6$ in type one. For $N$, change just $a_7$ from the empty state in
either type.

The nonzero entries of $W$ on
three cells in physical order are as follows. All transitions are
symmetric, and the cells of the right copy are read from right to
left as before.
\begin{enumerate}
 \item On cells two and three, apply $K/4$ of the left copy, leaving the first cell arbitrary and unchanged. On cells one and two, apply $K/4$ of the right copy, in its reading order, leaving the last cell arbitrary and unchanged.
 \item On cells one and two of the middle collection, interchange $VO$ and $OV$, or $NO$ and $ON$, with coefficient $1/4$. Keep the types at their original positions. The third cell is arbitrary and unchanged.
 \item On a pair of left cells followed by a middle cell, interchange $V$ and $N$ on the latter with coefficient $B$ of the pair. Use the reflected prescription for a middle cell followed by two right cells.
\end{enumerate}
To see that the three rules are mutually exclusive, consider the second cell of the triple.
If it is a middle cell, only the motion of the excitation is possible.
If it is a left cell, a counter step requires a left cell in the third
position, whereas the interchange of $V$ and $N$ requires a middle
cell there. For a right cell, the same alternatives concern the
first position. Consequently,
\begin{equation}
 \norm W\le\max_{\sigma}\sum_{\sigma'}|W_{\sigma\sigma'}|
 \le \max\{4\cdot\tfrac14,\ \tfrac14,\ 1\}=1 .
\end{equation}
All cells changed by a transition are balanced, so $W$ preserves
magnetization. We use its translates on all
intervals of length $72$, setting $W_I=0$ otherwise. In this
section, $t_0=\gamma^{72}/4$.

\smallskip
\noindent\emph{One excitation between the counters.}
Choose the largest even $m$ with $2(m+1)+2+2^m\le\lfloor n/24\rfloor$
and put $D=2^m$. By the maximality of $m$,
\begin{equation}
 D\le L\defeq\lfloor n/24\rfloor-2(m+1)-2<2^{m+2}+4=4D+4 .
\end{equation}
In physical order, we have the left counter, $L$ middle cells, and the right
counter. Of the remaining $n-24(2(m+1)+L)$ spins, put half,
rounded down, on the left, all positive, and the rest on the
right, all negative. There are at least $24$ on each side.
The first middle cell is of type one and all others of type zero.
Take the product of the two configuration spaces in
Lemma~\ref{l:graph} with the space having just one excitation
in the middle, either $V$ or $N$ at one of the $L$ positions.
All cells are balanced. Thus, the entire space lies in the neutral
sector for even $n$.

This space is invariant. Indeed, alignment applies also to rules
with one arbitrary cell since the other two words determine
the offset. Number the cells in physical order, with the first
cell of the left counter numbered one and the $24$ spins
immediately preceding it numbered as cell zero. The intervals
which act on this space are given by
\begin{equation}
\begin{array}{c|c}
 \text{term} & \text{first cell of the triple}\\ \hline
 G_l\ \text{(transitions)} & 0,\ldots,m-1\\
 \text{left interface} & m\\
 \text{motion of the excitation} & m+2,\ldots,m+L\\
 \text{right interface} & m+L+1\\
 G_r\ \text{(transitions)}&m+L+2,\ldots,2m+L+1 .
\end{array}
\end{equation}
Distinct starting cells give distinct intervals. Thus, all the amplitudes in the
table are independent, with one amplitude for each indicated starting cell. In
particular, the $V$ and $N$ transitions across the \emph{same} middle edge have the
same coefficient. No rule acts at $m+1$. The first transition of each counter uses an
unchanged cell of padding. In the last step of the motion in the middle, the
unchanged cell belongs to the right counter.

Upon subtracting the energies of the fixed padding and the empty middle cells,
the restriction of \eqref{e:H} is
\begin{equation}\label{e:full}
  H=G_l+G_r+W_0+\eta_l B_l T_l+\eta_r B_r T_r ,
\end{equation}
with identity factors suppressed. Here, $W_0$ is the direct sum of two
tridiagonal matrices on $L$ sites. Their diagonals are the excitation costs in
the fields and their off-diagonal entries are the same $a_i=t_0\xi$ for the
$i$th middle edge. The operator $T_l$ interchanges the two excited states at
position one and vanishes elsewhere, and $T_r$ does the same at position $L$.
Each $\eta_A$ is $\gamma^{72}$ times the corresponding interface amplitude,
$A=l,r$.

\subsection{Dependence of the largest eigenvalue on the two signs}\label{s:top}

Let $\alpha,\beta\in\{+1,-1\}$ and set
\begin{equation}
                  W_{\alpha\beta}=W_0+\alpha\eta_l T_l+\beta\eta_r T_r .
\end{equation}
We impose the following conditions on the disorder in the middle cells and at the
two interfaces.
\begin{enumerate}
 \item At the first middle cell, the first and second fields in each of the four pairs numbered $3,\ldots,6$ lie in $[0,1/10]$ and $[9/10,1]$, respectively.
 \item The $L-1$ middle hopping variables satisfy $\sum_{i=1}^{L-1}-\log(a_i/t_0)\le2L$.
 \item Each interface variable $\eta_A$ belongs to $\gamma^{72}[m^{-20}/2,m^{-20}]$.
\end{enumerate}
For $1\le i<L$, we have $\EE[-\log(a_i/t_0)]=\int_0^1-\log t\,\dd t=1$.
By independence and Markov's inequality, the probability of the intersection is
\begin{equation}
 10^{-8}\PP\left(\sum_{i=1}^{L-1}-\log(a_i/t_0)\le2L\right)
          \left(\frac{m^{-20}}2\right)^2
 \ge 10^{-8}\left(1-\frac{L-1}{2L}\right)\frac{m^{-40}}4
 \ge c m^{-40}.
\end{equation}
Put $\eta=\max_A\eta_A$ and denote by $h_i$ the fields in the first middle cell.
Relative to $O$,
the field energy of $V$ there is
\begin{equation}
 2\sum_{i=3}^6(h_{2i+4}-h_{2i+3})\in[2\cdot4\cdot0.8,2\cdot4]=[6.4,8].
\end{equation}
Every other excitation changes just one pair, so its energy lies in
$[-2,2]$. At an interior vertex, the absolute off-diagonal row sum is at
most $2t_0$, and at either end it is at most $t_0+\eta$. Both are at most
$1/2$ for large $m$. By eigenvalue comparison, in decreasing order,
\begin{equation}
 5.9\le\lambda_{\alpha\beta}=\lambda_{\alpha\beta,1}\le8.5,\qquad
 -2.5\le\lambda_{\alpha\beta,j}\le2.5\quad (2\le j\le2L).
\end{equation}
In particular, the top level is simple and separated from all the other
levels, for any choice of the two signs, by at least $3$. The same argument
applies to $W_0$. Let $w_0,w_{\alpha\beta}$ be normalized real top
eigenvectors of $W_0,W_{\alpha\beta}$, respectively, with
$\ip{w_0}{w_{\alpha\beta}}\ge0$. Projecting
\begin{equation}
 (\lambda_{\alpha\beta}-W_0)w_{\alpha\beta}
 =(\alpha\eta_lT_l+\beta\eta_rT_r)w_{\alpha\beta}
\end{equation}
onto $w_0^\perp$ and using $\lambda_{\alpha\beta}-2.5\ge3$, we obtain
\begin{equation}\label{e:w}
 \norm{w_{\alpha\beta}-w_0} =\sqrt{2(1-\ip{w_0}{w_{\alpha\beta}})}
 \le\sqrt2\norm{(\Id-\pr{w_0})w_{\alpha\beta}}
 \le\frac{\sqrt2(\eta_l+\eta_r)}{\lambda_{\alpha\beta}-2.5} \le\frac{2\sqrt2}3\eta .
\end{equation}
Changing the sign on the entire $N$ path negates both interface
entries. Thus, $\lambda_{\alpha\beta}=\lambda_{-\alpha,-\beta}$.
Taking $\bar E=(\lambda_{++}+\lambda_{+-})/2$ and
$J=(\lambda_{++}-\lambda_{+-})/2$, we obtain
\begin{equation}\label{e:flux}
       \lambda_{\alpha\beta}=\bar E+J\alpha\beta .
\end{equation}
Denote by $\lambda_+,\lambda_-$ the largest eigenvalues corresponding to
$\alpha\beta=+1,-1$, respectively. In the determinant of $z-W_{\alpha\beta}$, the
only terms
depending on the signs are the two directed cycles traversing all $2L$
vertices. All shorter permutation cycles of length greater than one are
transpositions, in which each interface coefficient occurs to an even power. Each of
the two directed cycles has sign $(-1)^{2L-1}$ as a permutation.
Its contribution to the determinant is
\begin{equation}
 (-1)^{2L-1}(-\alpha\eta_l)(-\beta\eta_r)
      \prod_{i=1}^{L-1}(-a_i)^2
 =-\alpha\beta\,\eta_l\eta_r\prod_{i=1}^{L-1}a_i^2 .
\end{equation}
Let $p_\pm$ denote the characteristic polynomial of $W_{\alpha\beta}$ when
$\alpha\beta=\pm1$. Write $\lambda_{-,j}$ for the zeros of $p_-$ in decreasing
order. Since $p_+(\lambda_+)=0$ and $\lambda_+-\lambda_-=2J$,
\begin{equation}\label{e:det}
 4\eta_l\eta_r\prod_{i=1}^{L-1}a_i^2 =p_-(\lambda_+)-p_+(\lambda_+)=p_-(\lambda_+)
 =2J\prod_{j=2}^{2L}(\lambda_+-\lambda_{-,j}).
\end{equation}
Each factor in the last product is between $3$ and $12$. Put
$\delta=|J|$. By the restrictions on the hopping and interface variables,
\begin{equation}\label{e:J}
 \begin{aligned}
 \delta &\le \frac{2(1/4)^{2L-2}}{3^{2L-1}} =\tfrac23\,12^{-2L+2}\le e^{-4L},\\
 \delta &\ge\frac{2}{12^{2L-1}}\frac{\gamma^{144}m^{-40}}{4}\,
 t_0^{2L-2}\exp\left(2\sum_{i=1}^{L-1}\log(a_i/t_0)\right)
 \ge\frac{\gamma^{144}m^{-40} t_0^{2L-2}}{2\cdot12^{2L-1}}e^{-4L} \ge e^{-C_\gamma L}.
 \end{aligned}
\end{equation}
Here, we used $2\log12>4$ and $\log m=o(L)$ for the last inequalities
in the upper and lower bounds, respectively.

\smallskip
\noindent\emph{Separation from the remaining levels.}
By \eqref{e:J} and $D\le L<4D+4$, the estimate
\eqref{e:scalecheck} gives \eqref{e:q} at both ends.
Conditionally on the middle and interface variables, impose the two
events of Lemma~\ref{l:doublet}. In \eqref{e:Q} and \eqref{e:off}, take
$w_{\alpha\beta}$ as in \eqref{e:w} and $H$ as in \eqref{e:full}.

Omit the two interface terms in \eqref{e:full} and put
\begin{equation}
 H_0=G_l+G_r+W_0,\qquad P_0=\Pi_l\otimes\Pi_r\otimes\pr{w_0},
\end{equation}
where $\Pi_l,\Pi_r$ are the spectral projections of Remark~\ref{r:exact}.
Thus, $[H_0,P_0]=0$. Denoting the top eigenvalue of
$W_0$ by $\lambda_0$, we have
\begin{equation}
 |\bar E-\lambda_0|
 \le\tfrac12\big(|\lambda_{++}-\lambda_0|+|\lambda_{+-}-\lambda_0|\big)
 \le \eta_l+\eta_r\le2\eta .
\end{equation}
Each eigenvalue of $H_0$ on $\ran(1-P_0)$ is a sum
$\lambda_l+\lambda_r+\lambda$ of counter and middle eigenvalues.
If $\lambda\ne\lambda_0$, then
\begin{equation}
 |\bar E-\lambda_l-\lambda_r-\lambda|
 \ge\lambda_0-\lambda-2\eta-5(s_l+s_r)\ge 3-2\eta-5(s_l+s_r)>1 .
\end{equation}
If $\lambda=\lambda_0$, one of the counter levels is outside its pair. Thus,
by \eqref{e:countersep},
\begin{equation}
 |\bar E-\lambda_l-\lambda_r-\lambda_0|
 \ge|\lambda_l+\lambda_r|-2\eta\ge c_\gamma m^{-9}-2m^{-20}.
\end{equation}
Decreasing $c_\gamma$ if necessary, we conclude that
\begin{equation}\label{e:productgap}
 \dist(\bar E,\spec(H_0|_{\ran(1-P_0)}))\ge g_0\defeq c_\gamma m^{-9}.
\end{equation}

By Remark~\ref{r:exact} and \eqref{e:Q},
\begin{equation}
 P-P_0=\sum_{\alpha,\beta}\pr{u_\alpha^l}\otimes\pr{u_\beta^r}
     \otimes\big(\pr{w_{\alpha\beta}}-\pr{w_0}\big).
\end{equation}
The four projections on the counter space are mutually orthogonal.
Thus, by \eqref{e:w},
\begin{equation}\label{e:projections}
 \begin{aligned}
 \norm{P-P_0} &=\max_{\alpha,\beta}\norm{\pr{w_{\alpha\beta}}-\pr{w_0}}
 =\max_{\alpha,\beta}\left\| \ket{w_{\alpha\beta}-w_0}\bra{w_{\alpha\beta}}
 +\ket{w_0}\bra{w_{\alpha\beta}-w_0}\right\|\\
 &\le 2\max_{\alpha,\beta}\norm{w_{\alpha\beta}-w_0}\le C\eta .
 \end{aligned}
\end{equation}
Fix $|z-\bar E|\le g_0/4$ and a unit vector $v\in\ran P^\perp$.
Since $[P_0,H_0]=0$,
\begin{equation}
 \begin{aligned}
 D_\perp(z)v&=(H_0-z)(\Id-P_0)v+(P_0-P)(H_0-z)v+P^\perp(H-H_0)v,\\
 \norm{(\Id-P_0)v}&\ge 1-\norm{(P_0-P)v}\ge 1-\norm{P_0-P}.
 \end{aligned}
\end{equation}
By \eqref{e:productgap}, it follows that
\begin{equation}
 \begin{aligned}
 &\norm{D_\perp(z)v} \ge\norm{(H_0-z)(\Id-P_0)v}
 -\norm{P-P_0}\norm{H_0-z}-\norm{H-H_0}\\
 &\qquad \ge\tfrac34 g_0(1-\norm{P-P_0})-C\norm{P-P_0}-2\eta
 \ge\tfrac34g_0-C\eta\ge\tfrac34g_0-Cm^{-20}\ge\tfrac12g_0,
 \end{aligned}
\end{equation}
where we used $\norm{H_0-z}\le5(s_l+s_r)+\norm{W_0}+|z|\le C$
and \eqref{e:projections}. In particular,
\begin{equation}\label{e:compression}
 \sup_{|z-\bar E|\le g_0/4}\norm{D_\perp(z)^{-1}}\le 2/g_0 .
\end{equation}

\subsection{The bond correlations and the small spacings}\label{s:covfinish}

We verify \eqref{e:small}--\eqref{e:tail} with $E=\bar E$ and $J$ as in
\eqref{e:flux}. By Remark~\ref{r:exact},
\begin{equation}
 (G_l+G_r)Q_{\alpha\beta}
 =\big(\tau_l u_{-\alpha}^l\otimes u_\beta^r
      +\tau_r u_\alpha^l\otimes u_{-\beta}^r\big)\otimes w_{\alpha\beta}.
\end{equation}
Since $W_{\alpha\beta}w_{\alpha\beta}=(\bar E+J\alpha\beta)w_{\alpha\beta}$,
subtracting the corresponding column of $QF$ gives
\begin{equation}
 \begin{aligned}
 \big[(H-\bar E)Q-QF\big]_{\alpha\beta} &=\tau_l u_{-\alpha}^l\otimes
 u_\beta^r\otimes(w_{\alpha\beta}-w_{-\alpha,\beta}) +\tau_r u_\alpha^l\otimes
 u_{-\beta}^r\otimes(w_{\alpha\beta}-w_{\alpha,-\beta})\\
 &\quad+\eta_l(B_l-\alpha)T_l Q_{\alpha\beta} +\eta_r(B_r-\beta)T_r Q_{\alpha\beta}.
 \end{aligned}
\end{equation}
Since each $B_b$ commutes with the reversal on its counter, the last
two terms contribute only to the diagonal of the compression. For the
off-diagonal entries, using that the $w_{\alpha\beta}$ are real
unit vectors and recalling \eqref{e:w}, we find
\begin{equation}
 \begin{aligned}
 \ip{Q_{-\alpha,-\beta}}{H Q_{\alpha\beta}}&=0,\\
 \ip{Q_{-\alpha,\beta}}{H Q_{\alpha\beta}}-\tau_l
 &=\tau_l\big(\ip{w_{-\alpha,\beta}}{w_{\alpha\beta}}-1\big)
 =-\tfrac{\tau_l}2\norm{w_{\alpha\beta}-w_{-\alpha,\beta}}^2,\\
 \ip{Q_{\alpha,-\beta}}{H Q_{\alpha\beta}}-\tau_r
 &=\tau_r\big(\ip{w_{\alpha,-\beta}}{w_{\alpha\beta}}-1\big)
 =-\tfrac{\tau_r}2\norm{w_{\alpha\beta}-w_{\alpha,-\beta}}^2,\\
 \norm{w_{\alpha\beta}-w_{\alpha'\beta'}}
 &\le\norm{w_{\alpha\beta}-w_0}+\norm{w_{\alpha'\beta'}-w_0}\le C\eta .
 \end{aligned}
\end{equation}
Using $\norm{T_b}=1$ and $P^\perp Q=0$, we obtain
\begin{equation}\label{e:diag}
 \begin{aligned}
 \norm{Q\T H Q-\bar E-F} &\le C(\tau_l+\tau_r)\eta^2
 +\sum_{b=l,r}\eta_b\max_{a=\pm1}|\ip{u_a^b}{(B_b-a)u_a^b}|\\
 &\le C_\gamma\big(\eta^2\delta/m+\eta\delta(s_l^{-1}+s_r^{-1})\big) \le C_\gamma\eta
 m^6\delta,
 \end{aligned}
\end{equation}
\begin{equation}\label{e:cross}
 \begin{aligned}
 \norm{R_*} &=\norm{P^\perp\big((H-\bar E)Q-QF\big)} \le\left(\sum_{\alpha,\beta}
 \norm{\big[(H-\bar E)Q-QF\big]_{\alpha\beta}}^2\right)^{1/2}\\
 &\le C_\gamma\left(\eta(\tau_l+\tau_r)+\eta_l\sqrt{\delta/s_l}
 +\eta_r\sqrt{\delta/s_r}\right) \le C_\gamma\eta\left(\delta/m+m^3\sqrt\delta\right)
 \le C_\gamma\eta m^3\sqrt\delta .
 \end{aligned}
\end{equation}
Here, we used \eqref{e:worst}, \eqref{e:tau}, and \eqref{e:read}.
The extra factor of $\sqrt{\delta/s}$ in the interface contributions
to \eqref{e:diag} follows from $B^2=\Id$, since
\begin{equation}\label{e:signidentity}
 |\ip{u_\alpha}{(B-\alpha)u_\alpha}|
 =1-\alpha\ip{u_\alpha}{Bu_\alpha}
 =\tfrac12\norm{(B-\alpha)u_\alpha}^2
 \le C_\gamma\delta/s .
\end{equation}

For $|z-\bar E|\le2\delta\le g_0/4$, we can now use
\eqref{e:compression}, \eqref{e:diag}, and \eqref{e:cross}. Since $\eta\le m^{-20}$
and $g_0=c_\gamma m^{-9}$, we obtain
\begin{equation}\label{e:fesh}
 \begin{aligned}
 \frac{\norm{Q\T H Q-\bar E-F}+\norm{R_*^*D_\perp(z)^{-1}R_*}}{\delta} &\le
 C_\gamma\eta m^6+\frac{2\norm{R_*}^2}{g_0\delta} \le C_\gamma\big(\eta
 m^6+\eta^2m^{15}\big)\\
 &\le C_\gamma\big(m^{-14}+m^{-25}\big) \le C_\gamma m^{-12}.
 \end{aligned}
\end{equation}
The factor $\sqrt\delta$ in \eqref{e:cross} suffices here because
$R_*$ enters quadratically. For the eigenvectors, we have
\begin{equation}\label{e:translatedtail}
 \norm{D_\perp(z)^{-1}R_*}\le 2g_0^{-1}\norm{R_*}
 \le C_\gamma\eta m^{12}\sqrt\delta
 \le C_\gamma m^{-8}e^{-2L}\le C_\gamma m^{-10}.
\end{equation}
Lemma~\ref{l:four} gives the two states. By invariance, these are
eigenstates of $H_n$. Restoring the scalar does not affect the energy
difference. By \eqref{e:actual} and \eqref{e:J},
\begin{equation}
 e^{-C_\gamma' n}\le c\,m^{-2}e^{-C_\gamma L}
 \le E_\psi-E_{\psi'}\le C m^{-2} e^{-4L}\le e^{-c n},
\end{equation}
since $L\asymp n$ and $m\asymp\log n$. In physical order, the two cells
carrying the bonds have $L+2$ complete cells between them. The bonds have
the same offset within their cells, so
\begin{equation}
 j-i=24(L+3)\ge24L=n-O(\log n)\ge n/2 .
\end{equation}
The indices depend only on $n$. By conditional independence, the probability
of the event just
constructed is at least
\begin{equation}
 c m^{-40}\exp(-2C_\gamma m\log m)
 \ge \exp(-C_\gamma'\log n\log\log n),
\end{equation}
as claimed in \eqref{e:prob}. The assertion for the neutral sector follows from the
choice of padding and the balance of all the cells.

To see how few states we have used, recall \eqref{e:dim}. The fraction of the full
spin space accounted for by this invariant subspace is
\begin{equation}
 \frac{2L\big(2D(1+4m)\big)^2}{2^n}
 \le C n^3(\log n)^2 2^{-n}.
\end{equation}
This bounds the fraction of eigenstates accessible by this construction. It gives no
upper bound on the number of correlated eigenstates outside the subspace.

\smallskip
\noindent\emph{Small spacings with a single counter.}
For the same $W$, take an even $k\ge2$, $n\ge24(k+3)$ and
$r=\gamma^{72}/4$. Use only the left counter. Of the
$n-24(k+1)$ unused spins, put half, rounded down, on the left,
all positive, and the rest on the right, all negative. For even
$n$, this again gives zero magnetization. Alignment leaves precisely
the left counter transitions, since there are no middle or right
letters. The padding on the left supplies the $24$ spins of the unchanged cell
needed for the first transition.
The $k$ active triples have distinct starting cells, so their
amplitudes are independent. Subtracting the field energy of the
padding leaves precisely $G_k$.

Thus, \eqref{e:bothgap} and \eqref{e:ninepower} hold with
$J=[1,n]$, also in the neutral sector for even $n$.
Given $\nu>0$, fix an even $k$ with $9(k+1)/2^k<\nu$ and set $n=24(k+3)$.
At this fixed length, \eqref{e:ninepower} gives
\begin{equation}
 \liminf_{\e\downarrow0}\e^{-\nu}\PP(\gap H_n<\e)
 \ge c_{k,\gamma}\lim_{\e\downarrow0}\e^{9(k+1)/2^k-\nu}=\infty .
\end{equation}
By translation covariance, the same estimate holds on any subinterval
of this length.

For \eqref{e:all}, take
$q=1/2$ and the smallest positive even $k$ with $2^k\log2\ge an$.
Then $k=O_a(\log n)$, so $24(k+3)\le n$ for large $n$, and
$r q^{2^k}\le e^{-an}$. By \eqref{e:bothgap},
\begin{equation}
 \begin{aligned}
 -\log\PP(\gap H_n<e^{-an})
 &\le k\log(2k)+9(k+1)\log\frac{2000k(k+1)}{cr}\\
 &\le C_\gamma k\log(2k)\le C_{a,\gamma}\log n\log\log n.
 \end{aligned}
\end{equation}
This proves \eqref{e:all} and completes the proof of Theorem~\ref{t:cov}. \qed

\section{Gibbs sampling and proof of Theorem~\ref*{t:gibbs}}\label{s:sample}

A lower bound for the maximum over eigenstates requires only one pair. For uniform
sampling, we seek at least $2^n n^{-C}$ such eigenstates. We therefore retain all the
intervening spins. We must then separate the two eigenstates associated with each of
exponentially many levels.

We use a transverse-field Ising chain. With the labeling of Lemma~\ref{l:middle},
reversing one boundary sign changes every energy by the same amount in absolute
value. Two further diagonal terms allow us to control the Gibbs weight of the labels
for which the estimates of Lemma~\ref{l:four} fail.

\subsection{The interaction of range forty-nine}\label{s:range49}

Choose the largest even $m$ with $2^m+48(m+1)\le n$ and put $D=2^m$,
$L=n-48(m+1)$, so $D\le L<4D+96$. Place $m+1$ cells of $24$ spins each at
either end. We number each list of cells toward the middle. The intervening
$L$ spins are numbered from $1$ to $L$. Fix a small numerical
$\kappa_0>0$ to be chosen below.

In this section, $t_0=\gamma^{48}/4$. Choose $K/4$ on each pair
of successive cells of each counter, with reading order as in
Section~\ref{s:cells}. In the middle, use $\kappa_0 X_iX_{i+1}$ on each
neighboring pair. At each interface, take $B X$ on the last two cells and the
first intervening spin at that end, an interval of length $49$. Finally, use
$K_c$ on the same two cells extended by one spin toward the outside,
acting as the identity on that spin. The last spin of the
left counter is at site $24(m+1)$. The two intervals at that end are
\begin{equation}
 \begin{array}{c|c}
 B X_1 &[24(m-1)+1,24(m+1)+1]\\
 K_c     &[24(m-1),24(m+1)] .
 \end{array}
\end{equation}
Reflection gives the two intervals at the right end. Thus, the four
intervals of length $49$ are distinct. In Section~\ref{s:averaging},
we vary the coefficients of the projections while keeping the boundary fields of the
Ising chain fixed.

Write $K_l,K_r$ for the two projections and $B_l,B_r$ for the sign observables. The
coefficients $t_l,t_r$ of $K_l,K_r$ are independent and uniformly distributed on $[0,\gamma^{49}]$.
As before, we set the local diagonal operators equal to zero on the unlisted words.
All the operators so defined are real symmetric contractions.
Set all remaining $W_I$ equal to zero. The matrices $W_I$ and
the bond indices of Section~\ref{s:cells} depend only on $n$.

For fixed signs $a,b\in\{1,-1\}$, the Hamiltonian of the
intervening spins is
\begin{equation}\label{e:middle}
 W_{ab}=\sum_{i=1}^L h_i Z_i+\sum_{i=1}^{L-1} r_i X_iX_{i+1}
                       +a r_0 X_1 + b r_L X_L .
\end{equation}
Here, $\kappa=\kappa_0\gamma^2$, $r_i=\kappa\xi_i$ for $1\le i<L$,
$r_0=\gamma^{49}\xi_0$, and
$r_L=\gamma^{49}\xi_L$. The $h_i$ and $\xi_i$ appearing here are mutually
independent, uniformly distributed on $[0,1]$, and independent of the two counters
and of $t_l,t_r$.

By Lemma~\ref{l:graph} and the diagonality of $B$ and $K_c$, the product
of the two counter spaces with the full intervening space is invariant.
On this subspace, the Hamiltonian equals
\begin{equation}\label{e:inside}
      G_l+G_r+\sum_{a,b}\Id_{\{B_l=a,B_r=b\}}\otimes W_{ab}
                               +t_l K_l+t_r K_r .
\end{equation}

\subsection{The Ising chain with two boundary fields}\label{s:wire}

We restrict both $\xi_0,\xi_L$ to $[L^{-100},2L^{-100}]$,
an event of probability $L^{-200}$. In the following lemma, we condition on these two restrictions.

\begin{lemma}\label{l:middle}
Fix $B_0>\log3$. Given any $A_0>0$, choose
$0<\kappa_0\le\min(1/100,e^{-A_0-3})$. Then, for fixed $\gamma$ and all sufficiently
large $L$, with conditional probability at least $1/2$, there exist unitaries
$U_{ab}$, a real number $\delta>0$, and two commuting operators $W,P_*$ on the
intervening spins
satisfying
\begin{align}
  U_{ab}^* W_{ab} U_{ab}&=W+\delta ab P_*,
          &\max_{a,b}\norm{U_{ab}-\Id}&\le L^{-80},\label{e:unit}\\
       e^{-C_{\gamma,\kappa_0} L}\le\delta&\le e^{-A_0 L},
          &\min_{\sigma\ne\sigma'}|E_\sigma-E_{\sigma'}|&\ge e^{-B_0 L}.
          \label{e:sep}
\end{align}
Here, $W$ has $2^L$ eigenvalues $E_\sigma$ and $P_*$ has eigenvalues
$p_\sigma=\pm1$ in the same basis. The choice of $B_0$ is
independent of $\kappa_0$.
\end{lemma}

In particular, reversing one boundary sign changes the energy by $2\delta$ in
absolute value at \emph{every} level. We need more than the inequality $2\delta<\min_{\sigma\ne\sigma'}|E_\sigma-E_{\sigma'}|$.
The inverse on the complementary space in Lemma~\ref{l:four} may have norm as large
as $e^{B_3L}$, where $B_3$ will depend on $B_0$. One of the errors, after division by $\delta$,
will involve the factor
\begin{equation}
 e^{B_3 L}\sqrt\delta\le e^{-(A_0/2-B_3)L}
 \qquad\text{(see \eqref{e:mixedterms} below)}.
\end{equation}
Thus, we need to choose $A_0$ \emph{after} fixing $B_0$.

\smallskip
\noindent\emph{Proof of Lemma~\ref{l:middle}.}
We first identify the mode whose sign is determined by the two boundary
conditions once the other $L$ signs are fixed. We then estimate the
separation of the other singular values and, finally, of their signed sums.

\smallskip
\noindent\emph{The end modes.}
We use the Jordan--Wigner transformation (cf.~\cite[(2.5a)--(2.5b)]{LSM}) with
two auxiliary boundary spins as in \cite[Section~3.1]{CPV}.
Add spins $0,L+1$ and replace $a,b$ by $X_0,X_{L+1}$. With
\begin{equation}\label{e:generators}
      A_j'=\left(\prod_{i<j} Z_i\right) X_j,\qquad
      B_j'=\left(\prod_{i<j} Z_i\right) Y_j
\end{equation}
on these $L+2$ spins, the $2L+4$ operators are pairwise anticommuting
self-adjoint involutions. Indeed, for $i<j$, the string at $j$ contributes
one $Z_i$ which anticommutes with the $X_i$ or $Y_i$ at $i$. At the same
site, $X_jY_j=-Y_jX_j$. Using $X_jY_j=\ii Z_j$ and $Y_jZ_j=\ii X_j$, we obtain
\begin{equation}
 -\ii A_j'B_j'=-\ii X_jY_j=Z_j,\qquad
 -\ii B_j'A_{j+1}'=-\ii Y_j Z_j X_{j+1}=X_jX_{j+1}.
\end{equation}
Since $A_j'B_j'=-B_j'A_j'$, the extended Hamiltonian is
\begin{equation}\label{e:extended}
       -\ii\sum_{i,j=0}^L B_i' T_{ij} A_{j+1}',\qquad
       T_{ii}=r_i,\quad T_{i,i-1}=-h_i\quad(1\le i\le L)
\end{equation}
with $T_{00}=r_0$ and all unlisted entries zero.
Thus, $A_0',B_{L+1}'$ do not occur. Almost surely, $T$ is invertible and $TT\T$ is
an irreducible tridiagonal matrix, so that the singular
values $s_0<s_1<\cdots<s_L$ are positive and distinct. Write
$T=U\diag(s_j)V\T$ with $U,V$ real orthogonal and put
\begin{equation}\label{e:rotated}
 \widetilde B_j=\sum_{i=0}^L U_{ij}B'_i,\qquad
 \widetilde A_j=\sum_{i=0}^L V_{ij}A'_{i+1},\qquad
 D_j=-\ii\widetilde B_j\widetilde A_j .
\end{equation}
By orthogonality of $U,V$, the new generators satisfy the same
anticommutation relations. For example,
\begin{equation}
 \widetilde B_j\widetilde B_k+\widetilde B_k\widetilde B_j
 =2\sum_i U_{ij}U_{ik}\Id=2\Id_{\{j=k\}}\Id .
\end{equation}
Consequently,
\begin{equation}
 \begin{aligned}
 -\ii\sum_{i,j=0}^L B_i'T_{ij}A_{j+1}'
 &=-\ii\sum_{k=0}^L s_k
     \left(\sum_i U_{ik}B'_i\right)\left(\sum_j V_{jk}A'_{j+1}\right)
 =\sum_{k=0}^L s_k D_k,\\
 D_j^2&=\widetilde B_j^2\widetilde A_j^2=\Id,\qquad
 D_jD_k=(-1)^4D_kD_j=D_kD_j\quad(j\ne k).
 \end{aligned}
\end{equation}
Each $D_j$ is self-adjoint. Put $\mathcal Z=\prod_{i=0}^{L+1}Z_i$.
Since $D_j$ contains two generators, both distinct from the omitted ones,
it commutes with $\mathcal Z$ and with $A'_0,B'_{L+1}$. In particular,
it commutes with $X_0=A'_0$ and $X_{L+1}=\ii\mathcal Z B'_{L+1}$.
To determine the sign imposed by the two boundary spins, we compute
the product of the $D_j$. By anticommutation,
\begin{equation}
 \widetilde B_0\cdots\widetilde B_L =\frac1{(L+1)!}\sum_\pi\sgn(\pi) \widetilde
 B_{\pi(0)}\cdots\widetilde B_{\pi(L)} =\det(U)\,B'_0\cdots B'_L .
\end{equation}
Indeed, terms with repeated indices cancel by antisymmetry. The
same calculation applies to the $A$'s. Moving all the $B$'s to the
left takes $L(L+1)/2$ interchanges in either basis. Since
$\det U\det V=\det T/\prod_{j=0}^Ls_j=1$, we obtain
\begin{equation}\label{e:boundaryproduct}
 \begin{aligned}
 \prod_{j=0}^L D_j
 &=(-\ii)^{L+1}(-1)^{L(L+1)/2}
   (\widetilde B_0\cdots\widetilde B_L)
   (\widetilde A_0\cdots\widetilde A_L)\\
 &=\det U\det V\prod_{i=0}^L(-\ii B_i'A_{i+1}')
 =\prod_{i=0}^L X_iX_{i+1}=X_0X_{L+1}.
 \end{aligned}
\end{equation}

To check multiplicities, observe that
\begin{equation}
 \widetilde B_jD_i\widetilde B_j=(-1)^{\Id_{\{i=j\}}}D_i,
 \qquad
 \mathcal Z D_i\mathcal Z=D_i,\qquad
 \mathcal Z X_j\mathcal Z=-X_j .
\end{equation}
The first identity gives equal multiplicities for all assignments
$(d_0,\ldots,d_L)$ of signs to $(D_0,\ldots,D_L)$. Thus, each joint
eigenspace has dimension $2^{L+2}/2^{L+1}=2$. By \eqref{e:boundaryproduct},
the allowed pairs of boundary signs satisfy $ab=\prod_{j=0}^L d_j$.
The last two identities show that $\mathcal Z$ interchanges the two
possibilities within this eigenspace. Each therefore occurs once. In
particular, for prescribed $a,b$, the signs $d_1,\ldots,d_L$ are free and
\begin{equation}
 d_0=ab\prod_{j=1}^Ld_j .
\end{equation}

Put $\delta=s_0$. We have $s_0\le\norm{T\T e_0}=r_0\le2L^{-100}$.
Let $T'$ be the submatrix in rows $1,\ldots,L$ and columns
$0,\ldots,L-1$, upper bidiagonal with diagonal $-h_i$ and
superdiagonal $r_i$. Numbering the coordinates of $T'$ from one and using back
substitution, we obtain
\begin{equation}
 ((T')^{-1})_{jj}=-h_j^{-1},\qquad
 ((T')^{-1})_{ij}=\frac{r_i}{h_i}((T')^{-1})_{i+1,j}
 \quad(i<j).
\end{equation}
Iterating and using independence and $r_i\le\kappa$, we obtain,
for $i\le j$,
\begin{equation}\label{e:bidiagonal}
 |((T')^{-1})_{ij}|=\frac{\prod_{p=i}^{j-1}r_p}{\prod_{p=i}^j h_p},\qquad \EE
 |((T')^{-1})_{ij}|^{1/2} \le\kappa^{(j-i)/2}\prod_{p=i}^j\int_0^1 h^{-1/2}\,\dd h
 =2(2\sqrt\kappa)^{j-i}.
\end{equation}
Since $2\sqrt\kappa\le1/5$, Markov's inequality gives
\begin{equation}
 \PP\left(\norm{(T')^{-1}}>L^6\right)
 \le L^{-3}\sum_{1\le i\le j\le L}\EE |(T')^{-1}_{ij}|^{1/2}
 \le 2L^{-2}\sum_{p\ge0}(2\sqrt\kappa)^p\le CL^{-2}.
\end{equation}
On the complementary event, the variational characterization of the
singular values gives
\begin{equation}
 s_1=\max_{\dim V=L}\min_{\substack{u\in V\\\norm u=1}}\norm{Tu}
 \ge\min_{\norm w=1}\left\|T\binom w0\right\|
 \ge\min_{\norm w=1}\norm{T'w}=\norm{(T')^{-1}}^{-1}\ge L^{-6}.
\end{equation}
Indeed, the last $L$ coordinates of $T(w,0)\T$ are $T'w$. Since
\begin{equation}
 \norm{T\T e_0}^2=\sum_{j=0}^Ls_j^2|U_{0j}|^2=r_0^2,\qquad
 \norm{T e_L}^2=\sum_{j=0}^Ls_j^2|V_{Lj}|^2=r_L^2,
\end{equation}
we obtain
\begin{equation}\label{e:endvectors}
 \sum_{j=1}^L |U_{0j}|^2\le s_1^{-2}\norm{T\T e_0}^2
              \le 4L^{-188},\qquad
 \sum_{j=1}^L |V_{Lj}|^2\le s_1^{-2}\norm{T e_L}^2\le4L^{-188}.
\end{equation}
Let $\epsilon_l,\epsilon_r$ be the signs of $U_{00},V_{L0}$, respectively.
By \eqref{e:endvectors},
\begin{equation}
 \begin{aligned}
 \norm{Ue_0-\epsilon_le_0}^2
 &=2(1-|U_{00}|)\le 2\sum_{j=1}^L|U_{0j}|^2\le8L^{-188},\\
 \norm{Ve_0-\epsilon_re_L}^2
 &=2(1-|V_{L0}|)\le 2\sum_{j=1}^L|V_{Lj}|^2\le8L^{-188}.
 \end{aligned}
\end{equation}
For real $c_i$, anticommutation gives
\begin{equation}
 \left(\sum_i c_i B_i'\right)^2
 =\sum_i c_i^2\Id+\sum_{i<j}c_ic_j(B_i'B_j'+B_j'B_i')
 =\sum_i c_i^2\Id,
\end{equation}
and likewise for the $A_i'$. Hence, the self-adjoint involutions
\begin{equation}
 F_l=-\ii\epsilon_l A'_0\widetilde B_0,\qquad
 F_r=-\ii\epsilon_r\widetilde A_0 B'_{L+1}
\end{equation}
satisfy
\begin{equation}
 \begin{aligned}
 \norm{F_l-Z_0}&=\norm{\epsilon_l\widetilde B_0-B'_0}
 =\norm{Ue_0-\epsilon_l e_0}\le CL^{-94},\\
 \norm{F_r-Z_{L+1}}&=\norm{\epsilon_r\widetilde A_0-A'_{L+1}}
 =\norm{Ve_0-\epsilon_r e_L}\le CL^{-94}.
 \end{aligned}
\end{equation}
Each $F_i$ anticommutes with the two generators in its definition and
commutes with all remaining generators in the rotated basis. In particular,
$F_lF_r=F_rF_l$. Using $X_0=A'_0$, $X_{L+1}=\ii\mathcal Z B'_{L+1}$
and $[F_i,\mathcal Z]=0$, we obtain, for $1\le j\le L$,
\begin{equation}
 \begin{array}{c|cccc}
       & X_0& X_{L+1}& D_0& D_j\\ \hline
 F_l(\,\cdot\,)F_l&-X_0& X_{L+1}&-D_0&D_j\\
 F_r(\,\cdot\,)F_r& X_0&-X_{L+1}&-D_0&D_j .
 \end{array}
\end{equation}

Thus, each $F\in\{F_l,F_r\}$ reverses one boundary sign and
\begin{equation}
 \left[\sum_{j=0}^L s_jD_j,F\right]=2s_0D_0F,\qquad
 \left\lVert\left[\sum_{j=0}^L s_jD_j,F\right]\right\rVert
 =2s_0=2\delta>0 ,
\end{equation}
since $D_0F$ is unitary. On the event in \eqref{e:sep}, this norm
is at most $2e^{-A_0L}$ (cf.~Fendley's definition of a strong zero
mode in \cite[pp.~1--2 of the preprint]{Fen}).

Let $\iota_{ab}$ embed the intervening space into the sector with boundary
signs $a,b$ by tensoring with unit $X$-eigenvectors interchanged by $Z$.
For $u=(1-a)/2$ and $v=(1-b)/2$, put
\begin{equation}
 U_{ab}=\iota_{ab}^*F_l^uF_r^v\iota_{++},\qquad
 W=\iota_{++}^*\left(\sum_{j=1}^Ls_jD_j\right)\iota_{++},\qquad
 P_*=\iota_{++}^*D_0\iota_{++}.
\end{equation}
The table shows that $F_l^uF_r^v$ maps the $++$ sector unitarily onto
the $ab$ sector. Thus, $U_{ab}$ is unitary and
\begin{equation}
 U_{ab}^* W_{ab} U_{ab} =\iota_{++}^* F_r^v F_l^u \left(\sum_{j=0}^L s_j D_j\right)
 F_l^u F_r^v\iota_{++} =W+(-1)^{u+v}s_0P_*=W+\delta abP_* .
\end{equation}
In the $++$ sector, label the vectors by the signs
$\sigma\in\{\pm1\}^L$ of $D_1,\ldots,D_L$. Then,
\begin{equation}\label{e:labels}
      E_\sigma=\sum_{j=1}^L\sigma_j s_j,\qquad
      p_\sigma=\prod_{j=1}^L\sigma_j.
\end{equation}
Finally, $Z_0^uZ_{L+1}^v\iota_{++}=\iota_{ab}$, so
\begin{equation}
 \norm{U_{ab}-\Id} \le\norm{F_l^u F_r^v-Z_0^u Z_{L+1}^v} \le
 u\norm{F_l-Z_0}+v\norm{F_r-Z_{L+1}} \le CL^{-94}\le L^{-80}.
\end{equation}
This proves \eqref{e:unit}.

By singular value comparison with $T'$ and $\norm T\le2$,
\begin{equation}
 \prod_{i=1}^L h_i=|\det T'|\le\prod_{j=1}^L s_j\le2^L,\qquad
 \delta\prod_{j=1}^Ls_j=\det T=r_0r_L\kappa^{L-1}\prod_{i=1}^{L-1}\xi_i .
\end{equation}
If the $x_i$ are independent and uniformly distributed on $[0,1]$, then each $-\log x_i$
has mean and variance one. For $N=L,L-1$, Chebyshev's inequality gives
\begin{equation}
 \PP\left(\sum_{i=1}^N-\log x_i>2L\right)
 \le\frac{N}{(2L-N)^2}\le L^{-1}.
\end{equation}
Applying this to the $h_i$ and to the interior $\xi_i$, we obtain, with
conditional probability at least $1-2/L$,
\begin{equation}\label{e:determinantbounds}
  2^{-L}r_0r_L\kappa^{L-1} e^{-2L}
  \le\delta=\frac{\prod_{i=0}^L r_i}{\prod_{j=1}^L s_j}
  \le r_0r_L\kappa^{L-1}e^{2L}.
\end{equation}
Indeed, the denominator in the middle expression is at least $e^{-2L}$,
and the product of the interior $\xi_i$ is at least $e^{-2L}$. Since
$\gamma^{98}L^{-200}\le r_0r_L\le1$ for large $L$, it follows that
\begin{equation}
 \begin{aligned}
 \log\delta&\ge -L\log 2+98\log\gamma-200\log L
             +(L-1)\log\kappa-2L\ge-C_{\gamma,\kappa_0}L,\\
 \log\delta&\le -(A_0+3)(L-1)+2L\le-A_0L
 \end{aligned}
\end{equation}
for large $L$. Here, we used $\kappa\le\kappa_0\le e^{-A_0-3}$.

\smallskip
\noindent\emph{Separation of the singular values.}
We next show that, with conditional probability tending to one,
\begin{equation}\label{e:nodes}
 s_1\ge L^{-6},\qquad
 \min_{1\le i<j\le L}|s_i-s_j|\ge L^{-30}.
\end{equation}
The point is to obtain a bound uniform in $\kappa$. Estimating the density of an
entry of $T$ after rescaling could introduce an inverse power of $\kappa$. We
therefore average over the length of a row, retaining the contribution of that row
to $T^*T$ in the integrand.

We use the interlacing argument of Combes, Germinet, and Klein
\cite[Section~4, Lemma~4.1 and the proof of Theorem~2.1]{CGK} for Minami's estimate \cite{Min}.
For a Hermitian matrix $K$, a unit vector $v$, and a bounded
interval $I=(a,b]$, put $P_t=\Id_I(K+t vv^*)$. Then,
\begin{equation}\label{e:rankone}
   \tr P_t-1\le \tr P_0\quad(t\ge0),\qquad
   \int_0^\infty\ip{v}{P_t v}\,\dd t\le |I|.
\end{equation}
Indeed, denote by $\lambda_j(t)$ the eigenvalues of $K+t vv^*$ in
increasing order and by $E_{j+1}$ the span of the first $j+1$ eigenvectors
of $K$. Since $\dim(E_{j+1}\cap v^\perp)\ge j$, the min-max principle gives
\begin{equation}
 \lambda_j(0)\le\lambda_j(t)
 \le\max_{\substack{w\in E_{j+1}\cap v^\perp\\\norm w=1}}
       \ip w{(K+t vv^*)w}
 \le\lambda_{j+1}(0)
\end{equation}
for $j$ below the dimension. If $\lambda_j(t)$ and $\lambda_{j+1}(t)$
belong to $I$, then
$a<\lambda_j(t)\le\lambda_{j+1}(0)\le\lambda_{j+1}(t)\le b$.
This gives the first assertion, counting multiplicities.

For the second assertion, let $f$ be a nonnegative smooth function
of compact support majorizing $\Id_I$ and $F$ a primitive.
Set $K_t=K+t vv^*$. By cyclicity of the trace, for an integer $p\ge1$,
\begin{equation}
 \frac{\dd}{\dd t}\tr K_t^p
 =\sum_{j=0}^{p-1}\tr(K_t^j vv^* K_t^{p-1-j})
 =p\ip v{K_t^{p-1}v}.
\end{equation}
By integration and linearity, the first equality below holds for
polynomial $f$. For fixed $R>0$, uniform polynomial approximation on
an interval containing the spectra of $K_t$, $0\le t\le R$, gives the
same equality for our $f$, since the primitives with a common initial
value also converge uniformly. Using interlacing in the last step,
we obtain
\begin{equation}\label{e:traceaverage}
 \int_0^R\ip{v}{f(K_t)v}\,\dd t =\tr F(K_R)-\tr F(K)
 =\sum_j\int_{\lambda_j(0)}^{\lambda_j(R)}f(x)\,\dd x \le\int_\R f(x)\,\dd x .
\end{equation}
Letting $\int_\R f$ decrease to $|I|$ and then $R$ tend to infinity proves
\eqref{e:rankone}.

Write row $i$ of $T$ as $\sqrt{\rho_i}\,v_i^*$, with $\norm{v_i}=1$.
For $1\le i<L$, the pair $(h_i,\xi_i)$ is uniformly distributed on the unit square.
Writing $(h_i,\xi_i)=R(\cos\theta,\sin\theta)$, we have
\begin{equation}
 \rho_i=R^2(\cos^2\theta+\kappa^2\sin^2\theta),\qquad
 v_i=\frac{-\cos\theta\,e_{i-1}+\kappa\sin\theta\,e_i}
                 {\sqrt{\cos^2\theta+\kappa^2\sin^2\theta}} .
\end{equation}
In particular, $v_i$ is independent of $R$ at fixed $\theta$, and
\begin{equation}\label{e:radial}
 R\,\dd R\,\dd\theta
 =\frac{R^2}{2\rho_i}\,\dd\rho_i\,\dd\theta
 \le\frac{\dd\rho_i}{\rho_i}\,\dd\theta .
\end{equation}
For row $L$, use $(h_L,L^{100}\xi_L)$ in place of $(h_i,\xi_i)$
and $\gamma^{49}L^{-100}$ in place of $\kappa$. The rectangle
$[0,1]\times[1,2]$ gives $R^2/2\le5/2$. In row zero, $v_0=e_0$ and
$\rho_0=\gamma^{98}\xi_0^2$, so
\begin{equation}
 \dd(L^{100}\xi_0)=\frac{L^{100}\xi_0}{2\rho_0}\,\dd\rho_0
 \le\frac{\dd\rho_0}{\rho_0}.
\end{equation}
Let $\EE_i$ denote integration over row $i$, and fix a Hermitian
matrix $K$ independently of that row. For $i\ge1$, the factor $\rho_i$
in the integrand below cancels the denominator in \eqref{e:radial}.
Thus, by \eqref{e:rankone},
\begin{equation}\label{e:rowaverage}
 \EE_i\left[\rho_i\ip{v_i}{\Id_I(K+\rho_i v_iv_i^*)v_i}\right] \le
 \tfrac52\int_0^{\pi/2}\!\int_0^\infty \ip{v_i(\theta)}{\Id_I(K+t
 v_i(\theta)v_i(\theta)^*)v_i(\theta)} \,\dd t\,\dd\theta \le \tfrac{5\pi}4|I|.
\end{equation}
For row zero, there is no angular integral, and we obtain the
bound $|I|$. Both bounds are uniform in $\kappa$.

Let $I\subset[L^{-12}/2,5]$. For any subset of the rows, write
$H=\sum_i \rho_i v_iv_i^*$, summing over that subset,
$P=\Id_I(H)$, and $N=\tr P$. We have
\begin{equation}\label{e:firstmoment}
 N\le 2L^{12}\tr(HP)
    =2L^{12}\sum_i \rho_i\ip{v_i}{Pv_i},
 \qquad \EE N\le C L^{13}|I|
\end{equation}
by \eqref{e:rowaverage} and independence of the rows. Put
$H^{(i)}=H-\rho_i v_iv_i^*$ and $N^{(i)}=\tr\Id_I(H^{(i)})$.
Since $N-1\le N^{(i)}$ by \eqref{e:rankone} and $P=0$ if $N=0$,
we can condition on all rows except the one contributing to each
summand in \eqref{e:firstmoment}. This gives
\begin{equation}\label{e:twolevels}
 \begin{aligned}
 \EE[N(N-1)]
 &\le 2L^{12}\sum_i\EE\left[N^{(i)}\rho_i\ip{v_i}{Pv_i}\right]\\
 &=2L^{12}\sum_i\EE\left[N^{(i)}
    \EE_i\left[\rho_i\ip{v_i}{\Id_I(H^{(i)}+\rho_i v_iv_i^*)v_i}\right]\right]\\
 &\le C L^{12}|I|\sum_i \EE N^{(i)}
 \le C L^{26}|I|^2 ,
 \end{aligned}
\end{equation}
where we used \eqref{e:rowaverage} and then \eqref{e:firstmoment}
with one row omitted.

Take all rows, so $H=T^*T$. On $\{s_1\ge L^{-6}\}$, if
$1\le i<j\le L$ and $s_j-s_i<g=L^{-30}$, then
\begin{equation}
 L^{-12}\le s_i^2<s_j^2\le4,\qquad
 s_j^2-s_i^2=(s_j+s_i)(s_j-s_i)<4g.
\end{equation}
Use intervals of length $10g$ with left endpoints spaced by $5g$,
starting at $L^{-12}-5g$ and ending at or before $4$. At least one
such interval contains both squares. Denoting this collection by
$\mathcal I$, we obtain from
\eqref{e:twolevels}
\begin{equation}
 \PP\left(s_1\ge L^{-6},\ \min_{1\le i<j\le L}|s_i-s_j|<g\right)
 \le \frac12\sum_{I\in\mathcal I}\EE[N_I(N_I-1)]
 \le Cg^{-1}L^{26}g^2=CL^{-4},
\end{equation}
where $N_I=\tr\Id_I(T^*T)$. Together with the bound on $\norm{(T')^{-1}}$, this
proves \eqref{e:nodes}.

\smallskip
\noindent\emph{Separation of the signed sums.}
To exclude cancellation in \eqref{e:labels}, we first vary one
$s_j$, $j\ge1$, at unit speed with the other singular values fixed.
Bounding the derivatives of the original variables with respect to $s_j$ by a power
of $L$, we obtain a lower bound for the absolute value of at least one partial
derivative of each difference of sums with distinct labels. We can then estimate the
probability of a
small difference by integrating in the corresponding original variable.
We use the inverse spectral problem for a Jacobi matrix
(cf.~\cite[Lemma~2.5 of the preprint]{DE}). Our independent
variables are $h_i$ for $1\le i\le L$, $\xi_i$ for $1\le i<L$,
and $L^{100}\xi_0,L^{100}\xi_L$. Each is uniformly distributed on an interval of
length one. We work in the interior of this box.

Conjugate $TT\T$ by alternating signs to make its subdiagonal
positive. Denote the resulting matrix by $J$, its eigenvalues by $\alpha_i=s_i^2$,
and its spectral weights at the first
coordinate by $w_i$. The weights are positive since an eigenvector
vanishing at the first coordinate vanishes identically by the
three-term recursion. Fix the weights and all nodes except
$\alpha_j$, and vary $s_j$ at unit speed near its initial value.

For the measure $\sum_i w_i\delta_{\alpha_i}$, let $p_0,\ldots,p_L$ be
the orthonormal polynomials with positive leading coefficients in order
of increasing degree. For $a<b-1$, orthogonality gives
\begin{equation}
 \ip{p_a}{x p_b}=\ip{x p_a}{p_b}=0,\qquad
 \ip{p_{b-1}}{x p_b}=
 \frac{\text{leading coefficient of }p_{b-1}}
      {\text{leading coefficient of }p_b}>0 .
\end{equation}
Thus, multiplication by $x$ is represented by a Jacobi matrix. For the
original spectral data, the map $p\mapsto p(J)e_1$ is an isometry since
\begin{equation}
 \ip{p(J)e_1}{q(J)e_1}=\sum_i w_i\overline{p(\alpha_i)}q(\alpha_i).
\end{equation}
Number the coordinates of $J$ from one and put $b_i=J_{i+1,i}$.
Tridiagonality gives
\begin{equation}
 J^ae_1\in\operatorname{span}\{e_1,\ldots,e_{a+1}\},\qquad
 \ip{e_{a+1}}{J^ae_1}=\prod_{i=1}^a b_i>0.
\end{equation}
Orthonormalizing $e_1,Je_1,\ldots,J^Le_1$ therefore gives
$p_a(J)e_1=e_{a+1}$, so we recover $J$ itself. As the node moves,
the Gram matrices of the monomials remain positive definite since
the nodes are distinct and the weights positive. Thus, the coefficients
of the orthonormal polynomials vary smoothly. The new Jacobi matrix
is positive definite since its eigenvalues are the positive nodes.
Its Cholesky factor is lower bidiagonal and has positive diagonal.
At the original measure, this factor is $T$ with the negative signs
removed. Restoring the signs of the subdiagonal entries gives the
desired variation of $T$.

To estimate the velocity of this variation, let $J_k$ be the leading
principal submatrix of size $k$ and put
\begin{equation}\label{e:gramweights}
 d_S=\prod_{i\in S} w_i
       \prod_{\substack{i<j\\i,j\in S}}(\alpha_i-\alpha_j)^2,
 \qquad \Delta_k=\sum_{|S|=k} d_S,\qquad \Delta_0=1 .
\end{equation}
Let $C_k$ have as columns the coordinates of $1,x,\ldots,x^{k-1}$ in
$p_0,\ldots,p_{k-1}$. Taking inner products first in the polynomial basis
and then at the nodes, we obtain, for $0\le a,b<k$,
\begin{equation}
 (C_k\T C_k)_{a+1,b+1}=\sum_i w_i\alpha_i^{a+b},\qquad
 (C_k\T J_k C_k)_{a+1,b+1}=\sum_i w_i\alpha_i^{a+b+1},
\end{equation}
since the component of $x^{b+1}$ orthogonal to the first $k$ polynomials has
zero inner product with $x^a$. By Cauchy--Binet and the Vandermonde
determinant formula, for $r=0,1$,
\begin{equation}
 \det(C_k\T J_k^r C_k) =\sum_{|S|=k}\left(\prod_{i\in S}w_i\alpha_i^r\right)
 \det\big(\alpha_i^a\big)_{\substack{i\in S\\0\le a<k}}^2 =\sum_{|S|=k}d_S\prod_{i\in
 S}\alpha_i^r .
\end{equation}
In particular, $\det(C_k\T C_k)=\Delta_k$ and
$\det(C_k\T J_k C_k)=\Delta_k\det J_k$.

To recover the $b_i$, note that $C_k$ is upper triangular. The coefficient
of $p_a$ in $x^a$ is obtained by taking the subdiagonal at each of the
$a$ multiplications by $x$, starting with $p_0=1$. Thus,
\begin{equation}
 \Delta_k=(\det C_k)^2=\prod_{a=0}^{k-1}\left(\prod_{i=1}^a b_i\right)^2,
 \qquad
 \frac{\Delta_{k+1}}{\Delta_k}=\prod_{i=1}^k b_i^2 .
\end{equation}
Taking the two determinant ratios gives
\begin{equation}\label{e:gram}
 b_k^2=\frac{\Delta_{k+1}\Delta_{k-1}}{\Delta_k^2},
 \qquad \det J_k=\frac{1}{\Delta_k}
                         \sum_{|S|=k}d_S\prod_{i\in S}\alpha_i .
\end{equation}
These are the classical moment determinant formulas
\cite[Section~18.2(ix), (18.2.29)--(18.2.30)]{DLMF}, with the
monic orthogonal polynomial $\det(x\Id-J_k)$ evaluated at $x=0$
for the second identity.

For $i\ne j$, by \eqref{e:nodes} and $s_0\le2L^{-100}$,
\begin{equation}\label{e:logderivative}
 \left|\frac{\dd}{\dd s_j}\log|\alpha_j-\alpha_i|\right|
 \le\frac1{|s_j-s_i|}+\frac1{s_j+s_i}\le C L^{30},
 \qquad \frac{1}{\alpha_j}\frac{\dd\alpha_j}{\dd s_j}\le 2L^6.
\end{equation}
At most $L$ differences vary in any summand of \eqref{e:gram}. Since the weights are
fixed, \eqref{e:logderivative} gives $|\partial_{s_j}\log d_S|\le CL^{31}$. For
example,
\begin{equation}
 \partial_{s_j}\log\Delta_k
 =\sum_{|S|=k}\frac{d_S}{\Delta_k}\partial_{s_j}\log d_S,
 \qquad
 |\partial_{s_j}\log\Delta_k|\le CL^{31}.
\end{equation}
For the numerator in the expression for $\det J_k$, the same argument
applies since
\begin{equation}
 \partial_{s_j}\log\left(d_S\prod_{i\in S}\alpha_i\right)
 =\partial_{s_j}\log d_S+\frac{2}{s_j}\Id_{\{j\in S\}} .
\end{equation}
All the summands in each determinant sum are positive. Thus, the estimate
does not require a lower bound on the smallest weight. By \eqref{e:gram},
\begin{equation}
 \begin{aligned}
 2|\partial_{s_j}\log b_k|
 &\le |\partial_{s_j}\log\Delta_{k+1}|
 +|\partial_{s_j}\log\Delta_{k-1}|+2|\partial_{s_j}\log\Delta_k|
 \le CL^{31},\\
 |\partial_{s_j}\log\det J_k|&\le CL^{31}.
 \end{aligned}
\end{equation}
The diagonal entries of the Cholesky factor are $r_{k-1}$ for $1\le k\le L+1$.
Its entries in positions $(k+1,k)$ are $h_k$ for $1\le k\le L$. Since $\det J_k=\prod_{i=0}^{k-1}r_i^2$ and
$b_k=h_kr_{k-1}$, with $\det J_0=1$, we have
\begin{equation}
 \partial_{s_j}\log r_{k-1} =\tfrac12\big(\partial_{s_j}\log\det
 J_k-\partial_{s_j}\log\det J_{k-1}\big),\quad \partial_{s_j}\log h_k
 =\partial_{s_j}\log b_k-\partial_{s_j}\log r_{k-1}.
\end{equation}
Thus, the logarithmic derivatives of the nonzero entries of the
Cholesky factor are bounded by $CL^{31}$ in absolute value. Multiplication by a positive constant
leaves these logarithmic derivatives unchanged. In particular, for the original
variables, we have
\begin{equation}
 \begin{aligned}
 |\partial_{s_j}\xi_i|
 &=\xi_i|\partial_{s_j}\log r_i|\le CL^{31},&&1\le i<L,\\
 |\partial_{s_j}(L^{100}\xi_i)|
 &=L^{100}\xi_i|\partial_{s_j}\log r_i|\le2CL^{31},&&i=0,L,\\
 |\partial_{s_j}h_i|&=h_i|\partial_{s_j}\log h_i|\le CL^{31},&&1\le i\le L .
 \end{aligned}
\end{equation}
In particular, no inverse power of $\kappa$ occurs.

\smallskip
\noindent\emph{Estimating the small differences.}
Each difference of two sums with distinct labels is of the form
\begin{equation}\label{e:difference}
 f=2\sum_{j=1}^L e_j s_j,\qquad
          (e_1,\ldots,e_L)\in\{-1,0,1\}^L\setminus\{0\}.
\end{equation}
Choose $j$ with $e_j\ne0$. Along the variation with all weights and
the other nodes fixed, only the $j$th summand varies. Writing $v$
for a coordinate in the original box, we obtain by the chain rule
\begin{equation}\label{e:partial}
 \begin{aligned}
 2=|2e_j|=\left|\frac{\dd f}{\dd s_j}\right|
 &=\left|\sum_v(\partial_v f)\frac{\dd v}{\dd s_j}\right|
 \le C(2L+1)L^{31}\max_v|\partial_v f|,\\
 \max_v|\partial_v f|&\ge\frac{2}{C(2L+1)L^{31}}\ge L^{-33}
 \end{aligned}
\end{equation}
for large $L$. We used only the tangent vector to the variation at
the given point.

We now vary one original coordinate $v$, holding all the others
fixed. Divide its
interval into $L^{65}$ equal subintervals. Keep only those
containing a point of \eqref{e:nodes} at which
$|\partial_v f|\ge L^{-33}$. On each such subinterval, the eigenvalues $s_1,\ldots,s_L$ of
\begin{equation}\label{e:dilation}
       \mathcal T(v)=\begin{pmatrix}0&T\\T\T&0\end{pmatrix}
\end{equation}
remain simple and at distance at least $L^{-30}/2$ from the
rest of its spectrum. Indeed, the other eigenvalues are $s_0$
and the negatives of the singular values, and
$\|\mathcal T'(v)\|\le1$. The assertion follows by eigenvalue
comparison from the retained point.

For a normalized real eigenvector $u_j$ of $s_j$ chosen smoothly
locally, differentiation gives
\begin{equation}\label{e:differentiate}
 s_j'=\ip{u_j}{\mathcal T'u_j},\qquad
 (\mathcal T-s_j)u_j'=-(\mathcal T'-s_j')u_j,\qquad
 u_j'\perp u_j.
\end{equation}
Such a choice follows by projecting a fixed vector onto the
simple eigenspace and normalizing, using the resolvent on a small
circle about the eigenvalue. Inverting on $u_j^\perp$ and using
$\mathcal T''=0$, we obtain
\begin{equation}\label{e:secondderivative}
 \norm{u_j'}\le 2L^{30},\qquad
 |s_j''|=2|\ip{u_j'}{\mathcal T'u_j}|\le 4L^{30},
 \qquad |f''|\le 8L^{31}.
\end{equation}
Here, the first bound uses that the right-hand side of the
differentiated equation is the orthogonal projection of
$-\mathcal T'u_j$ onto $u_j^\perp$. If $v_0$ is the retained point
of a subinterval and $v$ belongs to the same subinterval, then
\begin{equation}
 |f'(v)-f'(v_0)|\le 8L^{31}L^{-65}=8L^{-34}
 \le\tfrac12 L^{-33}
\end{equation}
for large $L$. Thus, $f'$ has constant sign there. For any two points
$v,w$ of this subinterval at which $|f|<u$, we have
\begin{equation}
 \tfrac12 L^{-33}|v-w|\le |f(v)-f(w)|<2u .
\end{equation}
Thus, for a fixed difference and a fixed coordinate, the total
length of the sublevel set on the retained subintervals is at most
$L^{65}\cdot4L^{33}u$. By \eqref{e:partial}, each point of
\eqref{e:nodes} belongs to a retained subinterval for at least one
coordinate. Integrating over the remaining variables and summing
over the choices in \eqref{e:difference}, we obtain
\begin{equation}\label{e:union}
 \begin{aligned}
 &\PP\left(\text{\eqref{e:nodes} holds},\
        \min_{\sigma\ne\sigma'}|E_\sigma-E_{\sigma'}|<u\right)\\
 &\qquad\le\sum_{e\in\{-1,0,1\}^L\setminus\{0\}}
        \sum_v L^{65}\cdot4L^{33}u
 =4(3^L-1)(2L+1)L^{98}u .
 \end{aligned}
\end{equation}
As throughout the proof, we condition on the two endpoint restrictions.
For $u=L^{-102}3^{-L}$, the last bound is at most $4(2L+1)L^{-4}$.
For every $B_0>\log 3$,
\begin{equation}
 \frac{e^{-B_0L}}{u}=L^{102}e^{-(B_0-\log3)L}\longrightarrow0 .
\end{equation}
Combining the bounds for the inverse of $T'$, the two products in
\eqref{e:determinantbounds}, the separation in \eqref{e:nodes}, and \eqref{e:union},
we find that the conditional probability of the required event is at least
\begin{equation}
 1-CL^{-2}-2L^{-1}-CL^{-4}-CL^{-3}\ge\tfrac12
\end{equation}
for all sufficiently large $L$. This completes the proof of
Lemma~\ref{l:middle}. \qed

\subsection{The change of basis and spectral averaging}\label{s:averaging}

We work on the invariant subspace in \eqref{e:inside}, where
$B_l,B_r$ take values in $\{1,-1\}$. On the event of
Lemma~\ref{l:middle}, put
\begin{equation}
 \mathcal U=\sum_{a,b}\Id_{\{B_l=a,B_r=b\}}\otimes U_{ab},
 \qquad \norm{\mathcal U-\Id}=\max_{a,b}\norm{U_{ab}-\Id}\le L^{-80}.
\end{equation}
By \eqref{e:unit}, conjugating \eqref{e:inside} by $\mathcal U$ gives
\begin{equation}\label{e:trans}
          H'=G_l+G_r+W+\delta B_l B_r P_*
                    + V +t_l K_l+t_r K_r .
\end{equation}
Here, $V=V_l+V_r$, where, on the counter events of
Lemma~\ref{l:doublet},
\begin{equation}\label{e:support}
          V_i=K_i V_i K_i,\qquad \norm{V_i}\le C L^{-80}
                  \qquad (i=l,r).
\end{equation}
Indeed, let $x,x'$ and $y,y'$ be left and right counter configurations,
respectively, and put $a=B_l(x)$, $a'=B_l(x')$, $b=B_r(y)$ and $b'=B_r(y')$.
As operators on the intervening spins, the entries of the differences
$V_i=\mathcal U^*G_i\mathcal U-G_i$ are
\begin{equation}
 \begin{aligned}
 (V_l)_{(x,y),(x',y')}&=\Id_{\{y=y'\}}(G_l)_{x,x'}(U_{ab}^*U_{a'b}-\Id),\\
 (V_r)_{(x,y),(x',y')}&=\Id_{\{x=x'\}}(G_r)_{y,y'}(U_{ab}^*U_{ab'}-\Id).
 \end{aligned}
\end{equation}
The first entry vanishes if $a=a'$. If $a\ne a'$ and $(G_l)_{x,x'}\ne0$,
then both $x,x'$ satisfy \eqref{e:pattern}, so $K_l(x)=K_l(x')=1$.
This gives $V_l=K_lV_lK_l$, and similarly on the right. Since
$[\mathcal U,K_i]=0$, the last two terms of \eqref{e:inside} are unchanged.
Finally, by Lemma~\ref{l:doublet},
\begin{equation}
 \norm{V_i}\le\norm{(\mathcal U^*-\Id)G_i\mathcal U}
              +\norm{G_i(\mathcal U-\Id)}
 \le 2L^{-80}\norm{G_i}\le10s_iL^{-80}.
\end{equation}

For $Q$ as in \eqref{e:Q}, the support of $V_i$ gives a factor
$\sqrt{\delta}$ at each end of its compression. Indeed, by
\eqref{e:read} and \eqref{e:worst},
\begin{equation}
 \norm{Q^*V_iQ} \le\norm{V_i}\norm{K_iQ}^2
 \le\norm{V_i}\sum_{\alpha,\beta}\norm{K_iQ_{\alpha\beta}}^2 \le C_\gamma
 L^{-80}\delta/s_i \le C_\gamma L^{-80}m^6\delta .
\end{equation}
For the term involving the inverse in \eqref{e:small}, both factors
of $\sqrt\delta$ are already needed to obtain $\delta$. To avoid losing a factor
exponential in $L$ in estimating the inverse, we average the quadratic form with
respect to the coefficients of the two projections.

Set $\ell=L^{-30}$. Write $t_l=\lambda,\ t_r=\lambda+d$ and restrict to
\begin{equation}\label{e:diagonalwindow}
               \ell\le \lambda\le2\ell,\qquad 0\le d\le\ell .
\end{equation}
For fixed $\gamma$ and large $L$, the probability of \eqref{e:diagonalwindow} is $\ell^2/\gamma^{98}$.
Write $T$ for the map $x\mapsto(K_l x,K_r x)$ into the direct sum
of the two ranges. Then,
\begin{equation}\label{e:diagonalterms}
           V+t_l K_l+t_r K_r=T^* C(\lambda)T,\qquad
           C(\lambda)=C_0+\lambda\Id,\qquad C_0=V_l\oplus(V_r+d\Id)
\end{equation}
on the indicated ranges. In particular, $\norm{C_0}\le2\ell$.

\smallskip
\noindent\emph{An averaging lemma.}
We give both the norm and the scalar estimates needed for the elimination. The
distinction between them matters when the dimension is exponential.

\begin{lemma}\label{l:avg}
Fix $B_2>0$ and put $\ell=L^{-30}$. Let $D_0$ be an invertible Hermitian matrix
with $\norm{D_0^{-1}}\le e^{B_2 L}$. Let $S$ be a map of norm at most two into
a space of dimension at most $e^{B_2 L}$, and let $C(\lambda)=C_0+\lambda\Id$
there, with $C_0=C_0^*$ of norm at most $2\ell$. Put $\mathcal D(\lambda)=D_0+S^*C(\lambda)S$. Fix a matrix $Y$ with four columns in the target
space of $S$. Then, for all sufficiently large $L$, on a subset of $[\ell,2\ell]$ of
relative length at least $9/10$, we have
\begin{align}
       \norm{\mathcal D(\lambda)^{-1}}&\le e^{B_3 L},\label{e:crude}\\
       \norm{Y^*C(\lambda)S \mathcal D(\lambda)^{-1} S^*C(\lambda)Y}
                       &\le C\ell\norm{Y}^2 .\label{e:avg}
\end{align}
Here, $B_3$ depends only on $B_2$.
\end{lemma}

\begin{proof}
Put $M=SD_0^{-1}S^*$, let $R$ be the orthogonal projection onto
$\ran M$, and write $M_R=M|_{\ran R}$. By the identity
$\det(\Id+AB)=\det(\Id+BA)$,
\begin{equation}
 \det(\Id+MC(\lambda))
 =\det(\Id+D_0^{-1}S^*C(\lambda)S)
 =\frac{\det\mathcal D(\lambda)}{\det D_0}.
\end{equation}
Whenever $\mathcal D(\lambda)$ is invertible, the resolvent identity gives
\begin{equation}
 S\mathcal D(\lambda)^{-1}S^*
 =M-MC(\lambda)S\mathcal D(\lambda)^{-1}S^* .
\end{equation}
Consequently,
\begin{equation}\label{e:res}
 S\mathcal D(\lambda)^{-1}S^* =(\Id+MC(\lambda))^{-1}M
 =R\big(M_R^{-1}+RC_0R+\lambda\Id\big)^{-1}R ,
\end{equation}
where the last inverse acts on $\ran R$. Indeed, relative to
$\ran R\oplus\ker M$,
\begin{equation}\label{e:kernel}
 \Id+M C(\lambda)=
 \begin{pmatrix}
   M_R(M_R^{-1}+R C_0R+\lambda\Id)& M_R R C_0(1-R)\\
   0&\Id
 \end{pmatrix}.
\end{equation}
Multiplication of the inverse on the right by $M$ leaves only the
upper left block, which equals
\begin{equation}
 [M_R(M_R^{-1}+RC_0R+\lambda\Id)]^{-1}M_R
 =(M_R^{-1}+RC_0R+\lambda\Id)^{-1}.
\end{equation} If $M=0$, then
$S\mathcal D(\lambda)^{-1}S^*=0$ for every $\lambda$.

By \eqref{e:kernel} and the determinant identity, the exceptional
values of $\lambda$ are precisely the eigenvalues of
$-M_R^{-1}-RC_0R$ on $\ran R$. Remove the intervals of radius
$e^{-(B_2+2)L}$ about these points. Since $\dim\ran R\le e^{B_2L}$,
their total length is at most $2e^{B_2L}e^{-(B_2+2)L}=2e^{-2L}$.
On the remaining set, \eqref{e:res} gives
$\norm{S\mathcal D(\lambda)^{-1}S^*}\le e^{(B_2+2)L}$.
To pass to the full inverse, apply the resolvent identity twice,
first with $D_0^{-1}$ on the left and then on the right. We obtain
\begin{equation}\label{e:inverseidentity}
 \begin{aligned}
 \mathcal D(\lambda)^{-1} &=D_0^{-1}-D_0^{-1}S^*C(\lambda)S\mathcal D(\lambda)^{-1}\\
 &=D_0^{-1}-D_0^{-1}S^*C(\lambda)SD_0^{-1} +D_0^{-1}S^*C(\lambda) \big(S\mathcal
 D(\lambda)^{-1}S^*\big)C(\lambda)SD_0^{-1}.
 \end{aligned}
\end{equation}
Thus, by $\norm S\le2$ and $\norm{C(\lambda)}\le4\ell$,
\begin{equation}
 \begin{aligned}
 \norm{\mathcal D(\lambda)^{-1}}
 &\le e^{B_2L}
   +4e^{2B_2L}\big(4\ell+16\ell^2e^{(B_2+2)L}\big)
 \le e^{(3B_2+6)L}.
 \end{aligned}
\end{equation}
This proves \eqref{e:crude} with $B_3=3B_2+6$.

Write $b_j$ for the distinct eigenvalues of $-M_R^{-1}-RC_0R$ on
$\ran R$ and $\Pi_j$ for the corresponding spectral projections, extended by zero.
For any fixed $v$, by \eqref{e:res},
\begin{equation}
 \ip{v}{S\mathcal D(\lambda)^{-1}S^*v}
 =\sum_j\frac{a_j}{\lambda-b_j},
 \qquad a_j=\norm{\Pi_j v}^2,\qquad
 \sum_j a_j=\norm{Rv}^2\le\norm v^2.
\end{equation}
If all the residues vanish, there is nothing to estimate.
Otherwise, omit the zero residues and arrange the remaining poles in increasing
order. For $u>0$, let $x_j^\pm$ solve
$\sum_i a_i/(\lambda-b_i)=\pm u$ immediately to the right and left
of $b_j$, respectively. Indeed,
\begin{equation}
 \frac{\dd}{\dd\lambda}\sum_i\frac{a_i}{\lambda-b_i}
 =-\sum_i\frac{a_i}{(\lambda-b_i)^2}<0,\qquad
 \lim_{\lambda\to b_j^\pm}\sum_i\frac{a_i}{\lambda-b_i}=\pm\infty .
\end{equation}
Since the sum tends to zero at infinity, these solutions exist,
with $b_j<x_j^+<x_{j+1}^-<b_{j+1}$ between consecutive poles.
The set on which the modulus exceeds $u$ is the disjoint union
of $(x_j^-,b_j)$ and $(b_j,x_j^+)$. Clearing denominators gives
\begin{equation}
 \prod_j(\lambda-x_j^\pm)
 =\prod_j(\lambda-b_j)\mp\frac1u\sum_j a_j\prod_{i\ne j}(\lambda-b_i).
\end{equation}
Comparing the coefficients of the second highest power of $\lambda$, we find
$\sum_j x_j^\pm=\sum_j b_j\pm u^{-1}\sum_j a_j$. This proves
Boole's identity \cite{Boole} in the form
\begin{equation}
 \left|\left\{\lambda\in\R:
      \left|\sum_j\frac{a_j}{\lambda-b_j}\right|>u\right\}\right|
 =\sum_j(x_j^+-x_j^-)=\frac2u\sum_j a_j
 =\frac{2\norm{Rv}^2}{u}\le\frac{2\norm v^2}{u}.
\end{equation}

The vectors to which we wish to apply this estimate are the columns of $C(\lambda)Y$,
which themselves depend on $\lambda$. We therefore write
\begin{equation}
 C(\lambda)Y=\ell(C_0Y/\ell)+\lambda Y
\end{equation}
and work with the eight \emph{fixed} columns of $Y,C_0Y/\ell$. We may assume $Y\ne0$.
For each ordered pair $v_1,v_2$ of these columns and $0\le j\le3$, take $v=v_1+\ii^j v_2$.
Since $\norm v\le4\norm Y$, the total length excluded by taking $u=C\norm Y^2/\ell$
is at most
\begin{equation}\label{e:excludedlength}
             4\cdot8^2\cdot32\ell/C \le \ell/20
\end{equation}
for $C$ sufficiently large. Write $A=S\mathcal D(\lambda)^{-1}S^*$.
On the remaining set, by polarization,
\begin{equation}
 \big|\ip{v_1}{Av_2}\big|
 =\frac14\left|\sum_{j=0}^3(-\ii)^j
     \ip{v_1+\ii^j v_2}{A(v_1+\ii^j v_2)}\right|\le u .
\end{equation}
Writing $y_i$ for the columns of $Y$ and $w_i=C_0y_i/\ell$, we conclude that
\begin{equation}
 \norm{Y^*C(\lambda)A C(\lambda)Y} \le4\max_{i,j}\big|\ip{\ell w_i+\lambda y_i}{A(\ell
 w_j+\lambda y_j)}\big| \le4(\ell+\lambda)^2 u\le36C\ell\norm Y^2 .
\end{equation}
This proves \eqref{e:avg}. Including the intervals about the poles,
the total excluded length is at most $\ell/20+2e^{-2L}\le\ell/10$.
\end{proof}

\subsection{Separation and the two eigenstates for a given label}\label{s:counters}

The separation in \eqref{e:sep} holds for any $B_0>\log3$.
There are $4^L$ ordered pairs of middle labels. Thus, to exclude
intervals of size $e^{-B_1L}$ for each pair and preserve the
separation already obtained, we take $B_1>\max\{B_0,\log4\}$.
The dimension and inverse norm in Lemma~\ref{l:avg} will be bounded
by a polynomial in $L$ times $2^L$ and by $2e^{B_1L}$, respectively.
It therefore suffices to take
\begin{equation}
 B_2>\max\{\log2,B_1\},\qquad B_3=3B_2+6 .
\end{equation}
Finally, to apply \eqref{e:scalecheck} and to absorb the inverse
norm in \eqref{e:mixedterms} and \eqref{e:gibbstail}, we take
$A_0>\max\{4,2B_3\}$. Indeed,
\begin{equation}
 e^{B_3L}\delta\le e^{-(A_0-B_3)L},\qquad
 e^{B_3L}\sqrt\delta\le e^{-(A_0/2-B_3)L}.
\end{equation}
For definiteness, with $B_0=2$, take
\begin{equation}\label{e:order}
 B_1=B_0+11,\quad B_2=B_1+11,\quad B_3=3B_2+6,\quad
 A_0=10B_3+101.
\end{equation}
Thus, $B_3=78$, $A_0=881$, and we may fix
$\kappa_0=e^{-A_0-3}=e^{-884}$ in Lemma~\ref{l:middle},
independently of $n,\gamma,\beta$.

Condition on the endpoint restrictions and the event of that lemma.
Since $D\le L<4D+96$ and $e^{-C_\gamma L}\le\delta\le e^{-A_0L}$,
\eqref{e:scalecheck} gives \eqref{e:q} at both ends. Impose both events of
Lemma~\ref{l:doublet}, with the choice of vectors in Remark~\ref{r:exact}.

We may additionally impose, at a loss of at most a factor of two
in the conditional probability lower bound,
\begin{equation}\label{e:out}
  |E_{\sigma'}-E_\sigma+\lambda_l+\lambda_r|\ge e^{-B_1 L}
\end{equation}
whenever $\lambda_l,\lambda_r$ are counter eigenvalues and at least one lies
outside its selected pair.
Indeed, by \eqref{e:countersep}, on the intersection of the two counter events, we
have $|\lambda_l+\lambda_r|\ge c_\gamma m^{-9}$ for
these indices.

Fix the intervening variables. We integrate over the $p=O(m)$ fields and amplitudes
of the two counters, leaving out the two additional diagonal variables. Partition the
unit cube according to its largest coordinate, neglecting ties. On the part where
this coordinate is $x_i$, put $x_i=t$, $x_j=t y_j$ for $j\ne i$.
With the $i$th coordinate first, the Jacobian is
\begin{equation}
 \left|\det\frac{\partial x}{\partial(t,y)}\right|
 =\left|\det\begin{pmatrix}1&0\\y&t\Id_{p-1}\end{pmatrix}\right|=t^{p-1}.
\end{equation}

Along each such ray, both counter matrices are multiplied by $t$. For fixed indices
in the increasing order of the eigenvalues, we therefore have
\begin{equation}
 \lambda_l(t)+\lambda_r(t)=t\big(\lambda_l(1)+\lambda_r(1)\big).
\end{equation}
If the ray meets the two counter events at a value $t$ for which at least one of the
indicated levels lies outside its pair, then, by \eqref{e:countersep},
\begin{equation}
 |\lambda_l(1)+\lambda_r(1)|
 =t^{-1}|\lambda_l(t)+\lambda_r(t)|\ge c_\gamma m^{-9}.
\end{equation}
We need the estimates for the two counters only at this one point of the ray. For
any fixed $\sigma,\sigma'$,
the length excluded on the \emph{whole} ray by \eqref{e:out} is at most
\begin{equation}
 \frac{2e^{-B_1L}}{|\lambda_l(1)+\lambda_r(1)|}
 \le C_\gamma m^9e^{-B_1L}.
\end{equation}
For these fixed indices, let $\mathcal B_i(y)$ denote the set of excluded values of $t$
on the $i$th part, restricted to the two counter events with at least one
of the indicated levels outside its pair. The excluded volume is at most
\begin{equation}
 \sum_{i=1}^p\int_{[0,1]^{p-1}}\int_{\mathcal B_i(y)}
          t^{p-1}\,\dd t\,\dd y
 \le C_\gamma p m^9 e^{-B_1L}\le C_\gamma m^{10}e^{-B_1L}.
\end{equation}
By \eqref{e:dim}, there are $O((mD)^2)$ ordered pairs of
counter levels. Summing also over the middle labels, we bound
the excluded volume by
\begin{equation}\label{e:excludedvolume}
 C_\gamma m^{10}(mD)^2\,4^Le^{-B_1L} \le C_\gamma m^{12}L^2e^{-(B_1-\log4)L}
 =o\big(\exp(-C_\gamma' m\log m)\big)
\end{equation}
for every fixed $C_\gamma'>0$, since $B_1>\log4$ and $m\asymp\log L$.
Thus, we retain at least half the probability of the two counter events.

\smallskip
\noindent\emph{The two energies for a given label.}
Fix the middle and counter variables on the events above and $d\in[0,\ell]$.
For each middle label $\sigma$, take $w_{ab}=\varphi_\sigma$ in
\eqref{e:Q}, where $\varphi_\sigma$ is a unit joint eigenvector of $W,P_*$
with eigenvalues $E_\sigma,p_\sigma$, respectively. Thus,
\begin{equation}\label{e:labelcolumns}
 Q_{ab}=u_a^l\otimes u_b^r\otimes\varphi_\sigma,\qquad
 P=QQ^*=\Pi_l\otimes\Pi_r\otimes\pr{\varphi_\sigma}.
\end{equation}
By Remark~\ref{r:exact},
\begin{equation}
 \begin{aligned}
 &(G_l+G_r+W)Q_{ab} =E_\sigma Q_{ab}+\tau_l Q_{-a,b}+\tau_r Q_{a,-b},\\
 &P^\perp(G_l+G_r+W)Q=0,\qquad Q^*(G_l+G_r+W)Q=E_\sigma\Id+\tau_l X_l+\tau_r X_r .
 \end{aligned}
\end{equation}
Every eigenvalue of the complementary compression of $G_l+G_r+W$
is a sum $E_{\sigma'}+\lambda_l+\lambda_r$. If at least one counter
level is outside its selected pair, \eqref{e:out} applies. Otherwise,
$\sigma'\ne\sigma$ since \eqref{e:labelcolumns} accounts for all four
products at $\sigma$. In this case, by \eqref{e:sep} and \eqref{e:tau},
\begin{equation}
 \begin{aligned}
 |E_{\sigma'}+\lambda_l+\lambda_r-E_\sigma| &\ge |E_{\sigma'}-E_\sigma|-\tau_l-\tau_r
 \ge e^{-B_0L}-C\delta/m\\
 &\ge e^{-B_0L}\big(1-Cm^{-1}e^{-(A_0-B_0)L}\big)\ge e^{-B_1L}.
 \end{aligned}
\end{equation}

We apply Lemma~\ref{l:four} to $H'$ in \eqref{e:trans} with
$E=E_\sigma$ and $J=\delta p_\sigma$. Since $E_\sigma$ is independent of
$\lambda$, we can average at the center of the interval
$|z-E_\sigma|\le2\delta$. We use \eqref{e:avg} there. For the difference
of the resolvents at $z$ and $E_\sigma$, the factor $z-E_\sigma$ will
allow us to use \eqref{e:crude}.

In Lemma~\ref{l:avg}, take
\begin{equation}\label{e:reference}
 D_0=P^\perp(G_l+G_r+W-E_\sigma+\delta B_l B_r P_*)P^\perp,\qquad S=T|_{\ran
 P^\perp},\qquad Y=TQ .
\end{equation}
All three operators are independent of $\lambda$, and $D_0$ acts on
$\ran P^\perp$. By invariance of this space under $G_l+G_r+W$ and the
two cases above, for every unit vector $v\in\ran P^\perp$,
\begin{equation}
 \begin{aligned}
 \norm{D_0v}
 &\ge\norm{(G_l+G_r+W-E_\sigma)v}
      -\delta\norm{P^\perp B_lB_rP_*v}\\
 &\ge e^{-B_1L}-\delta
 \ge e^{-B_1L}\big(1-e^{-(A_0-B_1)L}\big).
 \end{aligned}
\end{equation}
Thus, by \eqref{e:order},
\begin{equation}\label{e:referenceinverse}
 \norm{D_0^{-1}}
 \le\frac{e^{B_1L}}{1-e^{-(A_0-B_1)L}}
 \le 2e^{B_1L}\le e^{B_2L}.
\end{equation}
By \eqref{e:dim} and $D\le L$, the dimension of the target of $S$
is at most
\begin{equation}
 2^{L+1}\big(2D(1+4m)\big)^2
 \le C L^2m^2 e^{(\log2)L}\le e^{B_2L}.
\end{equation}
Also, $\norm{Tx}^2=\norm{K_lx}^2+\norm{K_rx}^2\le2\norm x^2$,
so $\norm S\le\sqrt2$. By \eqref{e:read} and
\eqref{e:worst} with $t_0=\gamma^{48}/4$,
\begin{equation}\label{e:projectedmass}
 \norm Y^2 =\sup_{\norm v=1}\sum_{i=l,r} \left\|\sum_{a,b}v_{ab}K_iQ_{ab}\right\|^2
 \le\sum_{i=l,r}\sum_{a,b}\norm{K_iQ_{ab}}^2 \le C_\gamma\delta(s_l^{-1}+s_r^{-1})\le
 C_\gamma m^6\delta .
\end{equation}
By \eqref{e:trans} and \eqref{e:diagonalterms}, the operators
in \eqref{e:off} for $H'$ satisfy
\begin{equation}\label{e:coupling}
 \begin{aligned}
 D_\perp(E_\sigma)&=D_0+S^*C(\lambda)S=\mathcal D(\lambda),\\
 R_*&=P^\perp H'Q=R_0+S^*C(\lambda)Y,\qquad
 R_0\defeq\delta P^\perp B_lB_rP_*Q .
 \end{aligned}
\end{equation}
In particular, $\norm{R_0}\le\delta$.
Let $\mathcal G_\sigma$ be the set of $\lambda\in[\ell,2\ell]$ for which
$\mathcal D(\lambda)$ is invertible and \eqref{e:crude}--\eqref{e:avg} hold.
By Lemma~\ref{l:avg}, $|\mathcal G_\sigma|\ge9\ell/10$. Fix
$\lambda\in\mathcal G_\sigma$.

We first estimate the compression of $H'$. Since $P_*Q=p_\sigma Q$,
\begin{equation}
 Q^*H'Q-E_\sigma\Id-F
 =\delta p_\sigma Q^*(B_lB_rQ-QZ_lZ_r)+Y^*C(\lambda)Y .
\end{equation}
For each $a,b$, by \eqref{e:read},
\begin{equation}
 \begin{aligned}
 \norm{(B_lB_r-ab)Q_{ab}}
 &=\norm{\big(B_r(B_l-a)+a(B_r-b)\big)Q_{ab}}\\
 &\le \norm{(B_l-a)u_a^l}+\norm{(B_r-b)u_b^r}
 \le C_\gamma m^3\sqrt\delta .
 \end{aligned}
\end{equation}
Consequently, by \eqref{e:projectedmass},
\begin{equation}\label{e:bare}
 \norm{Q^*H'Q-E_\sigma\Id-F} \le
 \delta\left(\sum_{a,b}\norm{(B_lB_r-ab)Q_{ab}}^2\right)^{1/2} +4\ell\norm Y^2 \le
 C_\gamma(\delta m^3\sqrt\delta+\ell m^6\delta).
\end{equation}
For the second term in \eqref{e:small}, we will show that
\begin{equation}\label{e:self}
 \norm{R_*^*D_\perp(E_\sigma)^{-1}R_*} \le C_\gamma\big(\ell m^6\delta+
 e^{B_3L}(\delta^2+\ell m^3\delta^{3/2})\big).
\end{equation}
Indeed, expanding \eqref{e:coupling}, we have
\begin{equation}
 \begin{aligned}
 R_*^*\mathcal D(\lambda)^{-1}R_* &=Y^*C(\lambda)S\mathcal
 D(\lambda)^{-1}S^*C(\lambda)Y +R_0^*\mathcal D(\lambda)^{-1}R_0\\
 &\quad+R_0^*\mathcal D(\lambda)^{-1}S^*C(\lambda)Y +Y^*C(\lambda)S\mathcal
 D(\lambda)^{-1}R_0 .
 \end{aligned}
\end{equation}
By \eqref{e:avg} and \eqref{e:projectedmass}, the norm of the first term is
at most $C\ell\norm Y^2\le C_\gamma\ell m^6\delta$. By \eqref{e:crude},
the sum of the norms of the last three terms is at most
\begin{equation}\label{e:mixedterms}
 e^{B_3L}\left(\norm{R_0}^2+
                 2\norm{R_0}\norm S\norm{C(\lambda)}\norm Y\right)
 \le C_\gamma e^{B_3L}(\delta^2+\ell m^3\delta^{3/2}).
\end{equation}
To compare with \eqref{e:small}, divide the right-hand sides of \eqref{e:bare} and
\eqref{e:self} by $\delta$. By \eqref{e:sep} and \eqref{e:order},
\begin{equation}
 \begin{aligned}
 m^3\sqrt{\delta}+\ell m^6
 &\le m^3e^{-A_0L/2}+L^{-30}m^6,\\
 e^{B_3L}(\delta+\ell m^3\sqrt\delta)
 &\le e^{-(A_0-B_3)L}+\ell m^3e^{-(A_0/2-B_3)L}.
 \end{aligned}
\end{equation}
Both bounds are $O(m^{-12})$ since $A_0>2B_3$ and $m\asymp\log L$.
Had we used \eqref{e:crude} in place of \eqref{e:avg} for the first
term in the expansion, the corresponding estimate would have been
\begin{equation}
 \frac{\norm{Y^*C(\lambda)S\mathcal D(\lambda)^{-1}S^*C(\lambda)Y}}{\delta}
 \le \frac{\norm Y^2\norm{C(\lambda)}^2\norm S^2}{\delta}\,e^{B_3L}
 \le C_\gamma \ell^2m^6e^{B_3L}.
\end{equation}
The last bound grows exponentially, however large we take $A_0$.

For $|z-E_\sigma|\le2\delta$, we have
\begin{equation}
 D_\perp(z)=\mathcal D(\lambda)-(z-E_\sigma)\Id,\qquad
 |z-E_\sigma|\norm{\mathcal D(\lambda)^{-1}}
 \le 2e^{-(A_0-B_3)L}\le\tfrac12 .
\end{equation}
Consequently, by \eqref{e:crude}, \eqref{e:projectedmass}, and \eqref{e:coupling},
\begin{equation}
 \begin{aligned}
 \norm{D_\perp(z)^{-1}}
 &\le\frac{\norm{\mathcal D(\lambda)^{-1}}}
 {1-|z-E_\sigma|\norm{\mathcal D(\lambda)^{-1}}}
 \le 2e^{B_3L},\\
 \norm{R_*}&\le\delta+\norm S\norm{C(\lambda)}\norm Y
      \le\delta+C_\gamma\ell m^3\sqrt\delta .
 \end{aligned}
\end{equation}
To pass from $E_\sigma$ to $z$ in \eqref{e:self}, it suffices to prove
\eqref{e:tail}. Indeed, by the resolvent identity and self-adjointness of
$D_\perp(E_\sigma)$,
\begin{equation}\label{e:move}
 \begin{aligned}
 &\frac{\norm{R_*^*(D_\perp(z)^{-1}-D_\perp(E_\sigma)^{-1})R_*}}{\delta}
 =\frac{|z-E_\sigma|}{\delta}
 \left\|\big(D_\perp(E_\sigma)^{-1}R_*\big)^*D_\perp(z)^{-1}R_*\right\|\\
 &\qquad \le 2\norm{D_\perp(E_\sigma)^{-1}R_*} \norm{D_\perp(z)^{-1}R_*}.
 \end{aligned}
\end{equation}
By the preceding bounds, \eqref{e:sep}, and \eqref{e:order},
\begin{equation}\label{e:gibbstail}
 \begin{aligned}
 \sup_{|z-E_\sigma|\le2\delta}\norm{D_\perp(z)^{-1} R_*} &\le
 2e^{B_3L}\big(\delta+C_\gamma\ell m^3\sqrt\delta\big)\\
 &\le C_\gamma\big(e^{-(A_0-B_3)L}+\ell m^3e^{-(A_0/2-B_3)L}\big) \le C_\gamma
 m^{-10}.
 \end{aligned}
\end{equation}
This proves \eqref{e:tail}. Combining \eqref{e:bare}, \eqref{e:self},
and \eqref{e:move}--\eqref{e:gibbstail}, we obtain
\begin{equation}
 \begin{aligned}
 &\frac{\norm{Q^*H'Q-E_\sigma\Id-F}+\norm{R_*^*D_\perp(z)^{-1}R_*}}{\delta}\\
 &\qquad\le\frac{\norm{Q^*H'Q-E_\sigma\Id-F}+\norm{R_*^*D_\perp(E_\sigma)^{-1}R_*}}{\delta}
           +2(C_\gamma m^{-10})^2\\
 &\qquad\le C_\gamma m^{-12}+2C_\gamma^2m^{-20}\le C_\gamma' m^{-12}.
 \end{aligned}
\end{equation}
Thus, \eqref{e:small} holds on the entire interval for every
$\lambda\in\mathcal G_\sigma$.

Let $\psi_+,\psi_-$ be the two eigenstates of $H'$ given by
Lemma~\ref{l:four}. By invariance, $\mathcal U\psi_+,\mathcal U\psi_-$
are eigenstates of $H_n$. Since $A_i,A_j$ are diagonal on the counters,
\begin{equation}
 \mathcal U^* A_b\mathcal U=A_b\quad(b=i,j),\qquad
 \mathcal U^* A_iA_j\mathcal U=A_iA_j .
\end{equation}
Thus, \eqref{e:matrix} and \eqref{e:cov} hold with unchanged matrix
elements and covariances. By \eqref{e:actual} and \eqref{e:sep},
\begin{equation}
 e^{-C_\gamma n}\le c_\gamma m^{-2}e^{-C_\gamma' L}
 \le E_{\psi_+}-E_{\psi_-}
 \le C_\gamma m^{-2}e^{-A_0L}\le e^{-c_\gamma n}.
\end{equation}
For $\sigma'\ne\sigma$, the distance between the two intervals of radius
$2\delta$ about $E_\sigma,E_{\sigma'}$ is at least
$e^{-B_0L}-4e^{-A_0L}>0$. Hence, the pairs are disjoint.
Finally, $j-i\ge L=n-48(m+1)\ge n/2$ for large $n$.

\subsection{Gibbs weights and small spacings}\label{s:gibbsfinish}

We first check that the condition $\lambda\in\mathcal G_\sigma$ is
measurable in all the variables. For a simple
eigenvalue $\nu$ of a Hermitian matrix $H$, we may take
\begin{equation}
 P_\nu=\prod_{\substack{\mu\in\spec H\\\mu\ne\nu}}
                \frac{H-\mu\Id}{\nu-\mu},\qquad
 \frac{P_\nu e_k}{\norm{P_\nu e_k}},\quad
 k=\min\{i:\norm{P_\nu e_i}>0\},
\end{equation}
as the spectral projection and a normalized eigenvector, respectively.
Here, the product is over distinct eigenvalues. The ordered eigenvalues are continuous, so these choices are Borel
measurable. For the matrix $T$ in Section~\ref{s:wire}, use this prescription
to choose $Ue_j$ at the eigenvalue $s_j^2$ of $TT\T$ and set
$Ve_j=T\T Ue_j/s_j$. This determines the operators in \eqref{e:unit}
measurably. Apply the same prescription to $W$ at $E_\sigma$.
On each counter, $\Pi$ in Remark~\ref{r:exact} is the
sum of the two selected spectral projections. The even projection
$\Pi(\Id+\rev)/2$ has rank one. Normalize its first nonzero column
to obtain $u_+$ and take $u_-=Gu_+/\norm{Gu_+}$, so the coupling is
positive. Finally, the inverse of $D_\perp(E_\sigma)$ on $\ran P^\perp$,
extended by zero, is
\begin{equation}
 P^\perp\big(P+P^\perp(H'-E_\sigma)P^\perp\big)^{-1}P^\perp .
\end{equation}
Thus, the conditions defining $\mathcal G_\sigma$ are measurable
on the event constructed above.

For fixed $\lambda$, call $\sigma$ good if $\lambda\in\mathcal G_\sigma$.
Since there are $2^L$ labels, the estimate
$|[\ell,2\ell]\setminus\mathcal G_\sigma|\le\ell/10$ gives no useful lower
bound on the length of $\bigcap_\sigma\mathcal G_\sigma$. It suffices to bound from
below the Gibbs weight of the good labels. Fix $\beta\ge0$.
Since the $E_\sigma$ are independent of $\lambda$, we have
\begin{equation}\label{e:badweight}
 \frac1\ell\int_\ell^{2\ell} \frac{\sum_\sigma e^{-\beta E_\sigma}
 \Id_{\{\lambda\notin\mathcal G_\sigma\}}} {\sum_\sigma e^{-\beta
 E_\sigma}}\,\dd\lambda =\frac{\sum_\sigma e^{-\beta E_\sigma}
 |[\ell,2\ell]\setminus\mathcal G_\sigma|} {\ell\sum_\sigma e^{-\beta E_\sigma}}
 \le\frac1{10}.
\end{equation}
By Markov's inequality,
\begin{equation}
 \frac1\ell\left|\left\{\lambda\in[\ell,2\ell]:
 \sum_{\sigma:\,\lambda\in\mathcal G_\sigma}e^{-\beta E_\sigma}
 <\frac12\sum_\sigma e^{-\beta E_\sigma}\right\}\right|
 \le 2\cdot\frac1{10}=\frac15 .
\end{equation}
For $\lambda$ outside this exceptional set, which may depend on $\beta$,
let $\mathcal S$ consist of the upper member $\psi_\sigma$ of each good
pair. Since the pairs are disjoint and $E_{\psi_\sigma}\le E_\sigma+2\delta$,
\begin{equation}\label{e:selectedweight}
 \sum_{\psi\in\mathcal S}e^{-\beta E_\psi} =\sum_{\sigma:\,\lambda\in\mathcal
 G_\sigma}e^{-\beta E_{\psi_\sigma}} \ge
 e^{-2\beta\delta}\sum_{\sigma:\,\lambda\in\mathcal G_\sigma}e^{-\beta E_\sigma}
 \ge\tfrac12 e^{-2\beta\delta}\sum_\sigma e^{-\beta E_\sigma}.
\end{equation}
It remains to compare with the partition function on the \emph{full} spin space.
Extend $W_{++}$ by the identity on the $48(m+1)$ exterior spins. Counting
the exterior fields, the $2m$ pairs of cells, the two diagonal terms and
the two changes of boundary field, in this order, gives
\begin{equation}
 \begin{aligned}
 \norm{H_n-\Id\otimes W_{++}}
 &\le48(m+1)+2m+t_l+t_r+r_0\norm{B_l-\Id}+r_L\norm{B_r-\Id}\\
 &\le48(m+1)+2m+6\le Cm.
 \end{aligned}
\end{equation}
For the eigenvalues in increasing order, counted with multiplicities,
the min-max principle gives
\begin{equation}
 \lambda_k(H_n)\ge\lambda_k(\Id\otimes W_{++})-Cm,\qquad
 e^{-\beta\lambda_k(H_n)}
 \le e^{C\beta m} e^{-\beta\lambda_k(\Id\otimes W_{++})}.
\end{equation}
Summing over $1\le k\le2^n$ and using \eqref{e:unit}, we obtain
\begin{equation}\label{e:partition}
 \begin{aligned}
 \tr e^{-\beta H_n} &\le e^{C\beta m}2^{48(m+1)}\tr e^{-\beta W_{++}}
 =2^{48(m+1)}e^{C\beta m} \sum_\sigma e^{-\beta(E_\sigma+\delta p_\sigma)}\\
 &\le 2^{48(m+1)}e^{C\beta m+\beta\delta}\sum_\sigma e^{-\beta E_\sigma}.
 \end{aligned}
\end{equation}
Dividing \eqref{e:selectedweight} by \eqref{e:partition} and using $m\le C\log n$, we obtain
\begin{equation}\label{e:gibbsfraction}
 \sum_{\psi\in\mathcal S}\pi_\beta(\psi)
 \ge\frac{e^{-2\beta\delta}/2}{2^{48(m+1)}e^{C\beta m+\beta\delta}}
 =2^{-48(m+1)-1}e^{-C\beta m-3\beta\delta} \ge n^{-C'(1+\beta)}.
\end{equation}
To estimate the probability, recall that the two endpoint restrictions have
probability $L^{-200}$. Conditionally on these restrictions, the event in
Lemma~\ref{l:middle} has probability at least $1/2$. The conditional probability for
the two counters, including \eqref{e:out}, is at least $\exp(-C_\gamma m\log m)$
after adjusting the constant. Finally, the change of variables
$(\lambda,d)\mapsto(t_l,t_r)=(\lambda,\lambda+d)$ has determinant one.
Denoting by $\Lambda_d$ the retained set at $d$, we have
\begin{equation}
 \frac1{\gamma^{98}}\int_0^\ell\int_\ell^{2\ell}
      \Id_{\{\lambda\in\Lambda_d\}}\,\dd\lambda\,\dd d
 =\frac1{\gamma^{98}}\int_0^\ell|\Lambda_d|\,\dd d
 \ge\frac{4\ell^2}{5\gamma^{98}} .
\end{equation}
Multiplying the conditional bounds, we obtain a probability of at least
\begin{equation}\label{e:eventprob}
       \tfrac12 L^{-200}\exp(-C_\gamma m\log m)
                     \,\frac{4\ell^2}{5\gamma^{98}}
        \ge\exp(-C_\gamma'\log n\log\log n).
\end{equation}
This proves \eqref{e:main} for a finite box.

\smallskip
\noindent\emph{Small spacings with a shorter counter.}
Keep the same interaction and put $r=\gamma^{48}/4$. For
even $k$ with $2\le k\le m-2$, use a shorter counter in
the first $k+1$ cells. This is possible because the same rule, including the
transitions with the letter $E$, acts on every aligned pair
of the left counter. In the restriction to these $k+1$ cells,
there is no term of length $49$. In the \emph{full} volume, fix
the remaining $m-k$ cells of this counter to be all positive.
A positive string of length $24$ is not a coded word. In
particular, every edge across the cut or farther to the right
within this counter annihilates the resulting subspace, including
when the last letter of the shorter counter is $F$. The last
two original cells are both padding, so both $B_l$ and $K_l$
vanish. Leaving the spins beyond this padding unrestricted
therefore gives an invariant subspace on which the Hamiltonian is
\begin{equation}\label{e:shortcounter}
             G_k\otimes\Id+\Id\otimes H_{\rm rest}
                      +\text{a scalar},
\end{equation}
where $G_k$ is the shorter counter. For $J=[1,24(k+1)]$, the
restriction of $H_J$ to the counter space is $G_k$. Take two
orthogonal eigenvectors $u_\pm$ of $G_k$ realizing its minimum
spacing and any eigenvector $v$ of $H_{\rm rest}$. Then,
\begin{equation}
 \begin{aligned}
 \gap H_n&\le|E_{u_+\otimes v}-E_{u_-\otimes v}|
 =|(E_{u_+}+E_v)-(E_{u_-}+E_v)|=\gap G_k,\\
 \gap H_J&\le|E_{u_+}-E_{u_-}|=\gap G_k .
 \end{aligned}
\end{equation}
Consequently, by \eqref{e:bothgap}, for $q=(\e/r)^{1/2^k}\le1/2$,
\begin{equation}
 \begin{aligned}
 &\PP\big(\max(\gap H_J,\gap H_n)<\e\big) \ge\PP(\gap G_k<r q^{2^k})\\
 &\qquad \ge (2k)^{-k}\left(\frac{cr}{1000k(k+1)}\right)^{9(k+1)} (\e/r)^{9(k+1)/2^k}
 \ge c_{k,\gamma}\e^{9(k+1)/2^k}.
 \end{aligned}
\end{equation}
Given $\nu>0$, fix an even $k$ with $9(k+1)/2^k<\nu$. For every
sufficiently large fixed $n$, we have $m\ge k+2$. Dividing by
$\e^\nu$ and letting $\e\downarrow0$ rules out \eqref{e:weak}
already for the full volume.

For \eqref{e:all}, take $k=m-2$. By maximality of $m$,
\begin{equation}\label{e:length}
 n<4\cdot2^m+48(m+3)\le5\cdot 2^m,\qquad 2^k\ge n/20
\end{equation}
for large $m$. Taking $q=\min(1/2,e^{-20a})$, we have
\begin{equation}
 r q^{2^k}\le e^{-20a2^k}\le e^{-an},\qquad
 \PP(\gap H_n<e^{-an})\ge e^{-C_{a,\gamma} k\log k}
      \ge e^{-C_{a,\gamma}'\log n\log\log n}
\end{equation}
by \eqref{e:bothgap} and $k=O(\log n)$. This proves \eqref{e:all}.

\smallskip
\noindent\emph{One interaction on the half-line.}
To obtain a single interaction on the half-line, we concatenate boxes of lengths
$n_j$, choosing each $n_j$ greater than four times the sum of the preceding lengths.
Set all
interactions crossing a boundary between boxes to zero. On the initial interval
ending at box $j$, write $\phi$ for an eigenstate of the earlier boxes and $\psi$ for
one of the last box. Since
\begin{equation}
 E_{\phi\otimes\psi}=E_\phi+E_\psi,\qquad
 \sum_{\phi,\psi}e^{-\beta E_{\phi\otimes\psi}}
 =\left(\sum_\phi e^{-\beta E_\phi}\right)\left(\sum_\psi e^{-\beta E_\psi}\right),
\end{equation}
we obtain
\begin{equation}
 \pi_\beta(\phi\otimes\psi)
 =\pi_\beta^{\rm earlier}(\phi)\,\pi_\beta^{\rm last}(\psi),
 \qquad
 \sum_\phi\sum_{\psi\in\mathcal S}\pi_\beta(\phi\otimes\psi)
 =\sum_{\psi\in\mathcal S}\pi_\beta^{\rm last}(\psi).
\end{equation}
Here, $\mathcal S$ is the set selected in the last box. For each $\phi$, pair $\phi\otimes\psi$
with $\phi\otimes\psi'$. These pairs are disjoint and have the same energy
differences as in the last box. For $A=A_i,A_j,A_iA_j$ and $\chi=\psi,\psi'$,
\begin{equation}
 \ip{\phi\otimes\chi}{(\Id\otimes A)(\phi\otimes\psi)}
 =\ip{\phi}{\phi}\ip{\chi}{A\psi}=\ip{\chi}{A\psi},
\end{equation}
and similarly with $\psi,\psi'$ interchanged. Thus, the matrix elements and
connected correlations are unchanged. Writing $n$ for the total length,
\begin{equation}
 n=n_j+\sum_{i<j}n_i<\tfrac54 n_j,\qquad
 \frac{L}{n}\ge\frac45\left(1-\frac{48(m+1)}{n_j}\right)>\frac12
\end{equation}
for all sufficiently large $j$. In particular, the distance between the bonds is at
least $n/2$. Since $4n/5<n_j\le n$, the spacing and weight satisfy
\begin{equation}
 \begin{aligned}
 e^{-C_\gamma n}&\le e^{-C_\gamma n_j}\le E_\psi-E_{\psi'}
       \le e^{-c_\gamma n_j}\le e^{-4c_\gamma n/5},\\
 \sum_\phi\sum_{\psi\in\mathcal S}\pi_\beta(\phi\otimes\psi)
 &\ge n_j^{-C(1+\beta)}\ge n^{-C(1+\beta)} .
 \end{aligned}
\end{equation}
The event in the last box has probability at least
$\exp(-C_\gamma\log n_j\log\log n_j)\ge\exp(-C_\gamma\log n\log\log n)$,
and $\log n_j\asymp\log n$. This gives \eqref{e:main} and the two
deficit estimates on the initial interval.

Tensoring with a fixed eigenstate of the earlier boxes gives
$\gap H_n\le\gap H_{\rm last}$. Hence, \eqref{e:ninepower} holds for
each admissible $k$ in the last box, ruling out \eqref{e:weak}.
For \eqref{e:all}, we have
\begin{equation}
 \PP(\gap H_n<e^{-an})
 \ge\PP(\gap H_{\rm last}<e^{-5an_j/4})
 \ge\exp(-C_{a,\gamma}\log n\log\log n)
\end{equation}
by applying the finite-box bound with $5a/4$. This completes
the proof of Theorem~\ref{t:gibbs}. \qed

\begin{remark}\label{r:cut}
One can also keep the \emph{entire} left counter as the interval
$J$ in Theorem~\ref{t:gibbs}. In this case, $H_J$ retains the perturbation
$t_l K_l$, which commutes with $\rev$ and hence destroys the
anticommutation. We therefore construct two orthogonal trial vectors.
Fix $m$ and put $D=2^m$ and $r=\gamma^{48}/4$. For $0<q\le1/2$,
impose \eqref{e:v} on the left counter. By the field restrictions in
Section~\ref{s:gap} and \eqref{e:nine},
\begin{equation}
 \PP\big(\text{\eqref{e:v} holds}\big)
 \ge (2m)^{-m}\left(\frac{cqr}{1000m(m+1)}\right)^{9(m+1)}
 \ge c_{m,\gamma}q^{9(m+1)} .
\end{equation}
Before adding the perturbation, we solve the recursion in Section~\ref{s:stable}
starting from the left end and the transposed recursion starting from the right end.
Indeed, reversing the indices in
$N\T$ gives the same bounds \eqref{e:tri}. The coefficients
are bounded by $q^j$ and $q^{D-1-j}$, respectively. Lift the
first in the $p_j$ basis and the second in the $q_j$ basis and
normalize. The resulting vectors $u,v$ are orthogonal by parity
and have residuals at most $rq^D/4$ for $G$. The projection $K_l$ vanishes outside
the paths joining $k-1$ to $k$, where $k=D/2$.
For a terminal vector $w$, let $w_j$ denote its two coordinates at $j$.
In \eqref{e:lift}, the interior inverse acts separately on each
path. Thus, only the columns of $R\T$ at $k-1,k$ contribute to
$K_l\mathcal L w$. By Lemma~\ref{l:graph}, each terminal has four
neighbors, all with edge coefficients of modulus $r_1$, and distinct
terminals have disjoint sets of neighbors. Thus,
\begin{equation}
 RR\T=4r_1^2\Id,\qquad \norm R=2r_1\le 2r .
\end{equation}
By \eqref{e:v} and \eqref{e:pathinv},
\begin{equation}
 \norm{K_l\mathcal Lw} \le \norm{(C_0+V_1)^{-1}}\norm R
 (\norm{w_{k-1}}^2+\norm{w_k}^2)^{1/2}
 \le\frac{8m}{1-4q/1000}(\norm{w_{k-1}}^2+\norm{w_k}^2)^{1/2}.
\end{equation}
For the two terminal vectors, the sums on the right are bounded, respectively, by
\begin{equation}
 q^{2(k-1)}+q^{2k},\qquad
 q^{2(D-k)}+q^{2(D-1-k)}=q^{2k}+q^{2(k-1)}.
\end{equation}
Since the two lifts have norm at least one,
\begin{equation}\label{e:cutresidual}
 \norm{K_l u}+\norm{K_l v}\le C_{m,\gamma}q^{D/2-1}.
\end{equation}
For $|a|^2+|b|^2=1$, we therefore have
\begin{equation}
 \norm{(G+t_lK_l)(au+bv)} \le (|a|+|b|)rq^D/4+|t_l|(\norm{K_lu}+\norm{K_lv}) \le
 C_{m,\gamma}q^{D/2-1}.
\end{equation}
By the min-max principle applied to $(G+t_lK_l)^2$ on this
two-dimensional space, at least two eigenvalues of $G+t_lK_l$ lie in
$[-C_{m,\gamma}q^{D/2-1},C_{m,\gamma}q^{D/2-1}]$. Thus, on
\eqref{e:v}, uniformly in $0\le t_l\le\gamma^{49}$,
\begin{equation}
 \gap H_J\le\gap(G+t_lK_l)\le 2C_{m,\gamma}q^{D/2-1}.
\end{equation}
For sufficiently small $\e$ at fixed $m$, take
$q=(\e/(3C_{m,\gamma}))^{1/(D/2-1)}\le1/2$. We obtain
\begin{equation}
 \PP(\gap H_J<\e) \ge\PP\big(\text{\eqref{e:v} holds}\big) \ge c_{m,\gamma}q^{9(m+1)}
 \ge c_{m,\gamma}'\e^{9(m+1)/(2^{m-1}-1)} .
\end{equation}
The exponent again tends to zero as $m\to\infty$.
\end{remark}

\section{Time evolution of the bond observables}\label{s:dyn}

\subsection{Proof of Corollary~\ref{t:dyn}}\label{s:partner}

The matrices $H_n,A_i,A_j$ are real in the physical spin basis. Outside the null set
on which the spectrum fails to be simple, we choose a real orthonormal eigenbasis.
Changing the phases of the two eigenstates does not affect our estimates.
Write $\omega_\psi=E_\psi-E_{\psi'}$. Inserting the resolution of the identity
between the two observables and using that the matrix elements are real, we obtain
\begin{equation}
 \begin{aligned}
 \ip{\psi}{A_i(t)A_j\psi}
 &=\sum_\phi e^{\ii t(E_\psi-E_\phi)}
              \ip{\phi}{A_i\psi}\ip{\phi}{A_j\psi},\\
 \ip{\psi}{A_jA_i(t)\psi}
 &=\sum_\phi e^{-\ii t(E_\psi-E_\phi)}
              \ip{\phi}{A_i\psi}\ip{\phi}{A_j\psi}.
 \end{aligned}
\end{equation}
Subtracting, we find
\begin{equation}\label{e:sine}
 \begin{aligned}
 \frac{1}{2\ii}\ip{\psi}{D(t)\psi} &=\sum_{\phi\ne\psi}\sin((E_\psi-E_\phi)t)
 \ip{\phi}{A_i\psi}\ip{\phi}{A_j\psi}\\
 &=\sin(\omega_\psi t)\ip{\psi'}{A_i\psi}\ip{\psi'}{A_j\psi} +O_\gamma(1/m).
 \end{aligned}
\end{equation}
Indeed, by Cauchy--Schwarz, \eqref{e:remainder} and \eqref{e:matrix},
the absolute value of the sum over the remaining states is at most
\begin{equation}\label{e:spectralremainder}
 \begin{aligned}
 &\sum_{\phi\ne\psi,\psi'}|\ip{\phi}{A_i\psi}\ip{\phi}{A_j\psi}|
 \le\prod_{b\in\{i,j\}}
 \left(\sum_{\phi\ne\psi,\psi'}|\ip{\phi}{A_b\psi}|^2\right)^{1/2}\\
 &\qquad =\prod_{b\in\{i,j\}}
 \left(1-|\ip{\psi}{A_b\psi}|^2-|\ip{\psi'}{A_b\psi}|^2\right)^{1/2}\\
 &\qquad \le\prod_{b\in\{i,j\}} \big(2(1-|\ip{\psi'}{A_b\psi}|)\big)^{1/2}\le
 C_\gamma/m .
 \end{aligned}
\end{equation}

By \eqref{e:matrix},
\begin{equation}
 0\le 1-\prod_{b\in\{i,j\}}|\ip{\psi'}{A_b\psi}|
 \le\sum_{b\in\{i,j\}}(1-|\ip{\psi'}{A_b\psi}|)\le C_\gamma/m .
\end{equation}
Combining this with \eqref{e:sine} and \eqref{e:spectralremainder}, we obtain
\begin{equation}
 \left|\,|\ip{\psi}{D(t)\psi}|-2|\sin(\omega_\psi t)|\,\right|
 \le (1+|\sin(\omega_\psi t)|)C_\gamma/m
\end{equation}
uniformly in $t$. This proves \eqref{e:sineabs} since $m\asymp\log n$.

For a single pair, the first maximum of the sine occurs at $\pi/(2\omega_\psi)$.
In Theorem~\ref{t:gibbs}, $\mu_+,\mu_-$ depend on $J$ only through $J^2=\delta^2$.
Thus, the same $\omega_0$ works for every label $\sigma$. By
\eqref{e:actual} and \eqref{e:omega},
\begin{equation}\label{e:commonfrequency}
 \sup_{\psi\in\mathcal S}\left|\frac{\omega_\psi}{\omega_0}-1\right|
 =\frac{\sup_{\psi\in\mathcal S}|\omega_\psi-\omega_0|}{\omega_0}
 \le \frac{C_\gamma m^{-12}\delta}{c m^{-2}\delta}
 \le C_\gamma' m^{-10}.
\end{equation}
Consequently, at the sample-dependent time $t_*=\pi/(2\omega_0)\asymp m^2/\delta$,
\begin{equation}
 1-\sin(\omega_\psi t_*)
 =1-\cos\left(\frac\pi2\left(\frac{\omega_\psi}{\omega_0}-1\right)\right)
 \le\frac{\pi^2}{8}\left(\frac{\omega_\psi}{\omega_0}-1\right)^2
 \le C_\gamma m^{-20}.
\end{equation}
Hence, \eqref{e:dynamic} holds at $t_*$ simultaneously for all $\psi\in\mathcal S$.
For initial intervals of the half-line family, the same calculation applies with
$\omega_0$ from the last box. At much later times, we use the exact $\omega_\psi$.

\subsection{Prescribing the time before sampling the disorder}\label{s:time}
Fix $t\ge e^{K_\gamma n}$. Let $x$ consist of all fields and those amplitudes
multiplying a nonzero interaction, each in $[0,1]$. In
Theorem~\ref{t:cov}, only intervals of length $72$ carry an interaction.
In Theorem~\ref{t:gibbs}, only lengths $2,48,49$ occur. Thus, the dimension
of this cube satisfies $p\le n+3n=4n$. We dilate all these variables
by the same factor (cf.~\cite[Section~11.2.5]{DHH} for a dilation
of the disorder on a block). For
\begin{equation}\label{e:scaling}
              r\in I_n=[1-1/n,1],\qquad n\ge2,
\end{equation}
each term of $H_n$ is linear in its own coordinate. Thus,
\begin{equation}
 H_n(rx)\psi=rH_n(x)\psi=rE_\psi(x)\psi,\qquad
 \omega_\psi(rx)=r\omega_\psi(x),\qquad A_i(t;rx)=A_i(rt;x).
\end{equation}
Here, the second argument denotes the sample. This dilation preserves the
covariances, the matrix elements at time zero, and membership in the neutral sector.
Since $1/2\le r\le1$, \eqref{e:split} persists with adjusted constants.

Take $x$ in the event of either Theorem~\ref{t:cov} or Theorem~\ref{t:gibbs}.
For each selected $\psi$, write
\begin{equation}\label{e:phaseinterval}
    I_\psi=\{r\in I_n:\ \dist(r\omega_\psi t,\pi/2+\pi\mathbb Z)
                                           \le m^{-1/2}\}.
\end{equation}
Choose $K_\gamma$ greater by at least one than the constant in
the lower bound of \eqref{e:split}. The interval of phases has length
$\omega_\psi t|I_n|\ge e^n/n$. Discarding the two incomplete periods at the
endpoints decreases this length by at most $2\pi$. Each complete period
of length $\pi$ contributes $2m^{-1/2}$, so
\begin{equation}\label{e:phase}
 \frac{|I_\psi|}{|I_n|}
 \ge\frac{2}{\pi\sqrt m}\left(1-\frac{2\pi}{\omega_\psi t|I_n|}\right)
 \ge\frac{2}{\pi\sqrt m}(1-2\pi n e^{-n})
 \ge\frac{c}{\sqrt m}
\end{equation}
for large $n$. For $r\in I_\psi$, by \eqref{e:sineabs},
\begin{equation}
 \begin{aligned}
 |\ip{\psi}{D(t;rx)\psi}|
 &=|\ip{\psi}{D(rt;x)\psi}|
 \ge2|\sin(r\omega_\psi t)|-C_\gamma/\log n\\
 &\ge 2\cos(m^{-1/2})-C_\gamma/\log n
 \ge 2-1/m-C_\gamma/\log n .
 \end{aligned}
\end{equation}
This gives \eqref{e:dynamic} in the scaled sample.

For Theorem~\ref{t:cov}, we retain this pair whenever $r\in I_\psi$.
For Theorem~\ref{t:gibbs}, the sets $I_\psi$ need not have a large
intersection. We estimate the fraction of the Gibbs weight retained
at $r$. Put
\begin{equation}
 w=\sum_{\psi\in\mathcal S}\pi_\beta(\psi;x),\qquad
 f(r)=\frac1w\sum_{\psi\in\mathcal S}\pi_\beta(\psi;x)\Id_{\{r\in I_\psi\}} .
\end{equation}
By \eqref{e:phase} and $0\le f\le1$,
\begin{equation}\label{e:retainedfraction}
 \frac c{\sqrt m} \le\frac1w\sum_{\psi\in\mathcal S}\pi_\beta(\psi;x)
 \frac{|I_\psi|}{|I_n|} =\frac1{|I_n|}\int_{I_n} f(r)\,\dd r \le\frac{c}{2\sqrt m}
 +\frac{|\{r\in I_n:f(r)\ge c/(2\sqrt m)\}|}{|I_n|}.
\end{equation}
Thus, $f(r)\ge c/(2\sqrt m)$ on a set of relative length at
least $c/(2\sqrt m)$.

To compare the Gibbs weights at $x$ and $rx$, we use that, for every $\phi$,
\begin{equation}
 (1-r)|E_\phi(x)|\le\frac{\norm{H_n(x)}}n
 \le\frac1n\left(\sum_{i=1}^n h_i+
      \sum_{I:\,W_I\ne0}\gamma^{|I|}\xi_I\norm{W_I}\right)
 \le\frac pn\le4 .
\end{equation}
Dividing numerator and denominator by the partition function at $x$, we obtain
\begin{equation}\label{e:weightratio}
 \frac{\pi_\beta(\psi;rx)}{\pi_\beta(\psi;x)}
 =\frac{\exp((1-r)\beta E_\psi(x))}
       {\sum_\phi\pi_\beta(\phi;x)\exp((1-r)\beta E_\phi(x))}
 \ge\frac{e^{-4\beta}}{e^{4\beta}}=e^{-8\beta}.
\end{equation}
For $f(r)\ge c/(2\sqrt m)$, by \eqref{e:main} and \eqref{e:weightratio},
\begin{equation}\label{e:retainedweight}
 \begin{aligned}
 \sum_{\psi\in\mathcal S:\,r\in I_\psi}\pi_\beta(\psi;rx)
 &\ge e^{-8\beta}\sum_{\psi\in\mathcal S}\pi_\beta(\psi;x)\Id_{\{r\in I_\psi\}}
 =e^{-8\beta}w f(r)\\
 &\ge e^{-8\beta}n^{-C(1+\beta)}\frac{c}{2\sqrt m}
 \ge n^{-C'(1+\beta)}.
 \end{aligned}
\end{equation}
The retained pairs remain disjoint. For the half-line construction,
we scale the active variables in the entire initial interval.

Let $\mathcal A$ denote the original event and $\mathcal B_t$ the
event claimed in the corollary, with the adjusted constants. Off
the null set of multiple eigenvalues, both events are measurable by
ordering the eigenvalues and using their spectral projections, since
there are only finitely many choices of pairs. By \eqref{e:phase},
\eqref{e:retainedfraction}, and \eqref{e:retainedweight}, decreasing $c$ if necessary, we have
\begin{equation}
 \frac1{|I_n|}\int_{I_n}\Id_{\mathcal B_t}(rx)\,\dd r
 \ge\frac{c}{\sqrt m}\Id_{\mathcal A}(x).
\end{equation}
This pointwise inequality requires no choice of pairs as functions
of $x$. Integrating in $x$ and changing variables $y=rx$, we find
\begin{equation}\label{e:scaledprob}
 \frac{c}{\sqrt m}\PP(\mathcal A) \le\frac1{|I_n|}\int_{I_n}\int_{[0,1]^p}
 \Id_{\mathcal B_t}(rx)\,\dd x\,\dd r =\frac1{|I_n|}\int_{I_n}r^{-p}\int_{[0,r]^p}
 \Id_{\mathcal B_t}(y)\,\dd y\,\dd r \le e^8\PP(\mathcal B_t),
\end{equation}
since $-p\log r\le-p\log(1-1/n)\le 2p/n\le8$.
Thus, by \eqref{e:prob} and $m\asymp\log n$,
\begin{equation}
 \PP(\mathcal B_t)\ge\frac{ce^{-8}}{\sqrt m}
           e^{-C_\gamma\log n\log\log n}
 \ge e^{-C_\gamma'\log n\log\log n}.
\end{equation}
This finishes the proof of Corollary~\ref{t:dyn}. \qed

On $\mathcal B_t$, take $\mathcal S$ satisfying
\eqref{e:main} and \eqref{e:dynamic}. By Cauchy--Schwarz,
\begin{equation}\label{e:tracebound}
 \begin{aligned}
 \frac{\tr(e^{-\beta H_n}D(t)^*D(t))}{\tr e^{-\beta H_n}}
 &=\sum_{\psi}\pi_\beta(\psi)\norm{D(t)\psi}^2 \ge\sum_{\psi\in\mathcal
 S}\pi_\beta(\psi)|\ip{\psi}{D(t)\psi}|^2\\
 &\ge\left(2-\frac{C_\gamma}{\log n}\right)^2 \sum_{\psi\in\mathcal S}\pi_\beta(\psi)
 \ge n^{-C(1+\beta)}\left(2-\frac{C_\gamma}{\log n}\right)^2,
 \end{aligned}
\end{equation}
which proves \eqref{e:squared}.

For each prescribed $t\ge e^{K_\gamma n}$, we have
\begin{equation}
 \begin{aligned}
 \EE\norm{D(t)}
 &\ge\EE\big[\Id_{\mathcal B_t}\norm{D(t)}\big]
 \ge (2-C_\gamma/\log n)\PP(\mathcal B_t),\\
 \EE\tr(\rho_\beta D(t)^*D(t))
 &\ge n^{-C(1+\beta)}(2-C_\gamma/\log n)^2\PP(\mathcal B_t),
 \end{aligned}
\end{equation}
where the two lines refer to Theorems~\ref{t:cov} and~\ref{t:gibbs},
respectively. Taking the infimum in $t$ and using the uniform probability
bound proves \eqref{e:normdyn} and \eqref{e:avdyn}.

On the other hand, by quantum recurrence
(cf.~\cite{BL} and \cite[Theorem~6]{Wal}), for \emph{every}
realization and every $T>0$,
\begin{equation}\label{e:recurrence}
                     \inf_{t\ge T}\norm{D(t)}=0 .
\end{equation}
Indeed, for a positive integer $M$, partition the unit cube in
dimension $2^n$ into $M^{2^n}$ equal cubes. Two of the first
$M^{2^n}+1$ nonnegative integer multiples of the vector
$(E_\phi/(2\pi))_{\phi\in\mathcal E_n}$, reduced modulo one,
belong to the same cube. For the positive difference $q$ of the two
integers, there exist integers $k_\phi$ such that
\begin{equation}
 \max_\phi |qE_\phi-2\pi k_\phi|\le 2\pi/M,\qquad
 \norm{e^{\ii qH_n}-\Id}=\max_\phi|e^{\ii(qE_\phi-2\pi k_\phi)}-1|\le2\pi/M .
\end{equation}
If the $q$ are unbounded, pass to a subsequence along which $q\to\infty$.
Since $[A_i,A_j]=0$, we have
\begin{equation}
 \norm{D(q)} \le2\norm{A_i(q)-A_i} \le 2\norm{(e^{\ii qH_n}-\Id)A_i e^{-\ii qH_n}}
 +2\norm{A_i(e^{-\ii qH_n}-\Id)} \le 8\pi/M\longrightarrow0.
\end{equation}
Otherwise, some fixed $q$ occurs for arbitrarily large $M$, whence
$e^{\ii qH_n}=\Id$ and $D(kq)=0$ for every positive integer $k$.
This proves \eqref{e:recurrence}.

\subsection*{An open question on Gibbs sampling}

The interaction in Theorem~\ref{t:cov} is translation-covariant.
In the interval between the two counters, we used a single excitation,
so that even for uniform sampling the subspace used in the proof
has exponentially small weight. In Theorem~\ref{t:gibbs}, we kept
all the intervening spins, but specified by position where the
counters end and the Ising chain begins. Concatenating boxes removes
the dependence on the volume along a subsequence and leaves the
dependence on position.

Can one obtain the sampled correlation bound of Theorem~\ref{t:gibbs}
with a single translation-covariant interaction of fixed finite range?
More precisely, can one choose such an interaction independently
of $n,\gamma,\beta$ and two bond indices $i,j$ depending only on $n$,
with $j-i\ge n/2$, such that for every fixed $0<\gamma\le1$ and
$0\le\beta<\infty$,
\begin{equation}\label{e:question}
 \PP\left(
    \sum_{\substack{\psi\in\mathcal E_n\\
       |\Cov_\psi(A_i,A_j)|\ge 1-C_\gamma/\log n}}
      \pi_\beta(\psi)\ge n^{-C(1+\beta)}\right)
       \ge e^{-C_\gamma\log n\log\log n}
\end{equation}
for all sufficiently large $n$? Here, $\beta=0$ corresponds to
uniform sampling. One may further ask that the interaction preserve
total magnetization.

\appendix
\section{Single-spin flips with local constraints}\label{s:single}

We give two versions of the construction in which each nonzero
off-diagonal entry flips just one spin. The second has independent
transverse strengths and all the nearest-neighbor Ising bonds.
In both examples, the other spins in a neighborhood determine
whether a given spin can flip.

\begin{theorem}\label{t:single}
There exist interactions of the following two forms for which
\eqref{e:exp} holds, with a possibly different numerical constant $C$.
\begin{enumerate}
\item In \eqref{e:H}, use a single real symmetric contraction of length $38$ and
its translates. Every nonzero entry is $-1/4$ and connects words differing at
just one spin.
\item Take
\begin{equation}\label{e:projected}
 \widehat H_n=\sum_i h_i Z_i+\sum_{i<n}J_iZ_i Z_{i+1}
                  -\gamma\sum_i \Gamma_i X_i\Pi_i .
\end{equation}
The $h_i,J_i,\Gamma_i$ are mutually independent and uniformly distributed on
$[-1,1]$. Each $\Pi_i$ is
a diagonal orthogonal projection depending only on the other spins at distance
at most $37$, given by one translated rule restricted to intervals contained in
the box. It commutes with $X_i$.
\end{enumerate}
In both models, \eqref{e:lla} fails even with arbitrary finite prefactors
depending on $n$. In the second model, we may equally well take the $\Gamma_i$
uniformly distributed on $[0,1]$, giving nonpositive off-diagonal entries
throughout.
\end{theorem}

In \eqref{e:projected}, put $U=\prod_{i:\Gamma_i<0} Z_i$. Since
$Z_iX_iZ_i=-X_i$ and $[U,\Pi_i]=0$, we have
\begin{equation}
 U\widehat H_n U^*
 =\sum_i h_i Z_i+\sum_{i<n}J_iZ_i Z_{i+1}
          -\gamma\sum_i|\Gamma_i|X_i\Pi_i .
\end{equation}
Indeed, the independent coefficients $|\Gamma_i|$ satisfy
\begin{equation}
 \PP(|\Gamma_i|\le u)=\tfrac12\int_{-u}^u\dd t=u,\qquad 0\le u\le1.
\end{equation}
In the spin basis, both models are \emph{stoquastic} \cite{BDOT},
the second after conjugation by $U$. We need the projections, absent
in \cite[(1.1)]{I}, where the exterior spins are frozen.

\subsection{The finite subdivision}
We retain the alphabet and the undirected edges in
\eqref{e:step}--\eqref{e:turn}, discarding their signs. Call $T,H,F$ head
symbols. An oriented symbol is now represented by a byte, i.e., a word of eight
bits. Negative orientation is bitwise complementation of positive orientation.
The byte is placed in a cell of length $19$ as
\begin{equation}
                      110\,a_1 0\,a_2 0\,\cdots\,a_8 0 .
\end{equation}
Here, $a_1$ is the most significant bit. We call the eight $a_i$ the
variable bits. Measured from the beginning of the cell, their positions are
\begin{equation}
 \{2i+2:1\le i\le8\}=\{4,6,8,10,12,14,16,18\}.
\end{equation}
Both neighbors of every variable bit are fixed zeros. Thus, in any
concatenation followed by zero padding, the only occurrences of $11$
are at the starts of cells, regardless of the values of the variable bits.

We replace each of the $160$ unordered edges on a pair of symbols by a path of
single-bit flips on its two bytes. Besides realizing the transition by single-spin
flips, the subdivision allows us to choose the sign of the resulting matrix element.
Indeed, for a path of $2a+1$ steps, each of coefficient $-\tau$, \eqref{e:ratio}
gives
\begin{equation}
 (-1)^a\frac{(-\tau)^{a+1}}{(-\tau)^a}=(-1)^{a+1}\tau .
\end{equation}
Thus, changing the length from $1$ to $3$ modulo four reverses the sign. This
explains the exception in the next lemma. The complete data are given in
Section~\ref{a:paths}. The range-$28$ example uses no such table.

\begin{lemma}\label{l:sub}
There is a choice of distinct bytes and paths with the following properties.
\begin{enumerate}
 \item The parity of the number of ones of $T(z)$ is $z$. For $U,E$, it is zero. Both statements hold in either orientation.
 \item The paths are simple and disjoint in their interiors, with exactly the required endpoints. The set of paths is closed under simultaneous complementation. Every length is at most $17$ and congruent to $1$ modulo $4$, with the following exception. Use length $3$ modulo $4$ for the first step of addition with old bit zero and $b=1$.
 \item At each interior vertex, neither byte is a head byte and at least one byte is outside the alphabet. Among all paths, the nonalphabet bytes occurring on the left and those occurring on the right form disjoint sets.
\end{enumerate}
\end{lemma}
\begin{proof}
The $33$ bytes listed in Section~\ref{a:paths} are distinct and
lie between $\mathtt{00}$ and $\mathtt{7f}$. Their complements lie
between $\mathtt{80}$ and $\mathtt{ff}$, giving $66$ distinct oriented
letters. The numbers of ones in the bytes for $E,T(0),U(0),T(1),U(1)$
are $4,4,4,3,4$, respectively. Complementation replaces $a$ ones by
$8-a$ ones and hence preserves the parity.

In \eqref{e:step} and \eqref{e:last}, the numbers of choices of
$(d,b,c,z)$ are $8$ for $f=1$ and $16$ for $f=0$. Including the
orientation and the choices of $U(0),U(1),E$, then adding \eqref{e:turn},
gives
\begin{equation}
 (8+16)\cdot2\cdot3+2^4=160
\end{equation}
unordered edges. To recognize the exception from the endpoints, consider
a step out of $T(0)_o$. By \eqref{e:bit}, with $c=1$,
\begin{equation}
 (x,\alpha)=
 \begin{cases}
 (0,(-1)^bo),&d=+1,\\
 (1,o),&d=-1 .
 \end{cases}
\end{equation}
Hence, precisely the exceptional edges have left bytes $T(0)_o$ and
$P(1,0,1)_{-o}$. For instance, the first path in the left column of the
table is, in reverse order,
\begin{equation}
 \mathtt{354e}\to\mathtt{314e}\to\mathtt{3146}\to\mathtt{3144}
 \to\mathtt{3145}\to\mathtt{b145}\to\mathtt{f145}\to\mathtt{f165}.
\end{equation}
Here, the left bytes are $\mathtt{35}$ and $\mathtt{ff}-\mathtt{0e}=\mathtt{f1}$.
This is an exceptional edge of length seven.

For each entry in the table, let $v_0$ be the initial pair of bytes
and $s_1,\ldots,s_l$ the indicated bit positions. Using bitwise addition modulo two, form
\begin{equation}
 v_i=v_{i-1}\oplus 2^{s_i}\quad(1\le i\le l),\qquad
 \bar v_i=65535-v_i\quad(0\le i\le l).
\end{equation} For each path, remove its unordered pair
of endpoints from the set of edges above, checking membership before
removal. The counts, including complements, are
\begin{equation}
 \begin{array}{c|rrrrrr}
 \text{length }l&5&7&9&11&13&17\\ \hline
 \text{number }n_l&26&4&80&2&42&6
 \end{array}
 \qquad
 \sum_l n_l=160,\qquad \sum_l(l-1)n_l=1388.
\end{equation}
The remaining set is empty, and the four paths of length seven and two of
length eleven are precisely those with the exceptional endpoints.

For each interior vertex, write $v=256x+y$, with $0\le x,y<256$.
The $1388$ integers so obtained are distinct, and neither byte of
any of them is a head. Comparing with the $66$ oriented letters gives
\begin{equation}
 \begin{array}{c|rr}
    &y\text{ in the alphabet}&y\text{ outside the alphabet}\\ \hline
 x\text{ in the alphabet}&0&496\\
 x\text{ outside the alphabet}&264&628
 \end{array}
\end{equation}
In particular, no interior vertex can be an endpoint. Denoting by
$L,R$ the sets of distinct nonalphabet bytes $x,y$, respectively,
we find
\begin{equation}
 |L|=84,\qquad |R|=92,\qquad
 |L\cap R|=|L|+|R|-|L\cup R|=84+92-176=0 .
\end{equation}
The program \texttt{Single\_Check.py} verifies the three assertions of the
lemma using integer arithmetic. The four counts in the last table are
checked in \texttt{Check\_revision.py}.
\end{proof}

On the $38$ physical spins, define $W$ by the unordered consecutive steps of
these paths, each with matrix element $-1/4$ in both directions, all other
entries zero. Each interior vertex has degree two and the endpoint
degrees are at most four. By symmetry,
\begin{equation}
 \norm W\le\max_x\sum_y |W_{xy}|\le 4\cdot\tfrac14=1.
\end{equation}
For \eqref{e:projected}, let $\Pi_i$ be the indicator that, on some
interval of length $38$ in the box, the other $37$ spins agree with
a listed step flipping $i$. For a fixed configuration $\eta$ of all
sites other than $i$, the restriction to the two values of spin $i$ is
\begin{equation}
 \Pi_i\big|_\eta=\Pi_i(\eta)\Id,\qquad
 X_i\Pi_i\big|_\eta=\Pi_i(\eta)\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\end{equation}
In particular, $[X_i,\Pi_i]=0$.

Use the terminals \eqref{e:terminal} with the new cells and zero padding.
In either model, every allowed step is aligned with a pair of cells.
Indeed, even for the projection rule, the two occurrences of $11$
are prescribed among the unchanged spins. At an original word, only
paths starting at an edge incident to the unique head can be entered.

At an interior word, there is no head, so any allowed step must start
at an interior vertex of a listed path. In particular, its pair must
contain a nonalphabet byte. If such a byte is at cell $i$, the first
cell of a pair containing it must be
\begin{equation}
 \begin{cases}
 i,&\text{if the byte belongs to }L,\\
 i-1,&\text{if the byte belongs to }R .
 \end{cases}
\end{equation}
Since $L\cap R=\varnothing$, either nonalphabet byte, when present,
determines the original pair. On this pair, the interior vertex
occurs just once, so only the preceding and following steps of its
path are possible. This proves invariance and identifies the graph
in both models with the subdivision of that in Lemma~\ref{l:graph}.

\subsection{Signs and small spacings}
Let $\mathcal V$ be the set of $8(m+1)$ variable sites and let
$\sigma_j$ be the spin at each fixed site $j$. In \eqref{e:projected},
every bond incident to $\mathcal V$ has exactly one endpoint in
$\mathcal V$. Thus, after subtracting the contribution of the fixed
spins, the diagonal on the invariant space is
\begin{equation}
 V=\sum_{i\in\mathcal V}
       (h_i+J_{i-1}\sigma_{i-1}+J_i\sigma_{i+1})Z_i .
\end{equation}
In the first model, take $J_i=0$. Write $G$ for the resulting
restriction, with off-diagonal part $G-V$. Let $C$ complement all
variable bits, and let $D_0$ multiply a word with $a$ variable ones by
$(-1)^a$. Since $(-1)^{|\mathcal V|-a}=(-1)^a$, $C$ and $D_0$ commute.
Complementary steps have identical coefficients, since they use the same
interval in the first model and flip the same spin in the second. Each
step changes $a$ by one in absolute value. Consequently,
\begin{equation}
 \begin{aligned}
 CVC&=-V,& C(G-V)C&=G-V,\\
 D_0VD_0&=V,&D_0(G-V)D_0&=-(G-V),\\
 (CD_0)G(CD_0)&=C(2V-G)C=-G .
 \end{aligned}
\end{equation}
By the parity assertion of Lemma~\ref{l:sub}, only the first byte of
\eqref{e:terminal} contributes to the parity, and $x_1\equiv j\bmod 2$.
Thus, $CD_0$ acts on the terminals by
\begin{equation}
                    \ket{j,o}\longmapsto(-1)^j\ket{j,-o}.
\end{equation}
Thus, the terminal vectors of parities $+1$ and $-1$ are, respectively,
\begin{equation}
 p_j=\frac{\ket{j,+}+(-1)^j\ket{j,-}}{\sqrt2},\qquad
 q_j=\frac{\ket{j,+}-(-1)^j\ket{j,-}}{\sqrt2}.
\end{equation}

Write $\tau=\gamma^{38}/4$ in the first model and $\tau=\gamma/2$ in
the second. First, take every step coefficient equal to $-\tau$ and $V=0$.
For the path from $(j,o)$ to $(j+1,p)$, we have $p=(-1)^bo$.
The outward sweep performs addition, and the return sweep reverses subtraction.
Hence, the only possible exception in Lemma~\ref{l:sub}
is the first step out of $(j,o)$. The subdivided length $l$ satisfies
\begin{equation}
 l\equiv 2m+1+2\Id_{\{j\ {\rm even},\,p=-o\}}
 \equiv 1+2\Id_{\{j\ {\rm even},\,p=-o\}}\pmod4 .
\end{equation}
A path to a vertex of degree one has even length since it consists of
$m$ odd lengths. All interior matrices therefore have even size.
By \eqref{e:ratio}, the entry between $(j,o)$ and $(j+1,p)$ is
$(-1)^{(l+1)/2}\tau$, i.e., $+\tau$ in the exceptional case and
$-\tau$ otherwise. Thus, the block with rows $j$ and columns $j+1$ is
\begin{equation}
 -\tau\begin{pmatrix}1&(-1)^{j+1}\\(-1)^{j+1}&1\end{pmatrix}
 =-\tau\binom{1}{-(-1)^j}\begin{pmatrix}1&(-1)^{j+1}\end{pmatrix}
 =-2\tau\ket{q_j}\bra{p_{j+1}} .
\end{equation}
For $N_{jk}=\ip{q_j}{Sp_k}$, we obtain
\begin{equation}
 N_{j,j+1}=-2\tau,\qquad
 N_{j+1,j}=-2\tau\ip{q_{j+1}}{p_{j+1}}\ip{q_j}{p_j}=0 .
\end{equation}

We next estimate the effect of the random coefficients. Put $M_0=17(2m+1)$,
an upper bound for each path length, and suppose
\begin{equation}\label{e:closeness}
  \left|\frac{|e|}{\tau}-1\right|\le\frac{q^2}{10^4 M_0}
       \quad\text{for every step }e<0,\qquad
  \max(\norm{V_0},\norm{V_1})\le v=\frac{q\tau}{10^4 M_0},
\end{equation}
where $0<q\le1/2$, all steps are required to be negative and $V_0,V_1$
are the terminal and interior restrictions of $V$. Denote by $T$ the
transmission in \eqref{e:ratio} for $l$ successive edges at $V=0$.
Since $|\log(1+x)|\le2|x|$ for $|x|\le1/2$, we have
\begin{equation}
 \left|\log\frac{|T|}{\tau}\right|
 =\left|\sum_{i=1}^l(-1)^{i+1}\log\frac{|e_i|}{\tau}\right|
 \le\frac{2lq^2}{10^4M_0}\le\frac{2q^2}{10^4}.
\end{equation}
The sign is unchanged. Thus, $\big||T|-\tau\big|
\le\tau(e^{2q^2/10^4}-1)$. On each path, let $C_0$ denote the
zero-field interior matrix. In the odd and even ordering of
Section~\ref{s:stable}, each nonzero entry of $C_0^{-1}$ contains
$a$ edge factors in the numerator and $a+1$ in the denominator,
where $2a+1\le M_0$. Thus,
\begin{equation}
 \begin{aligned}
 \big|\log(\tau|(C_0^{-1})_{ij}|)\big|
 &\le (2a+1)\max_e|\log(|e|/\tau)|\le 2q^2/10^4
       &&\text{if }(C_0^{-1})_{ij}\ne0,\\
 \norm{C_0^{-1}}&\le M_0\tau^{-1}e^{2q^2/10^4}\le2M_0/\tau,\\
 \norm{C_0^{-1}f}^2&\le M_0\tau^{-2}e^{4q^2/10^4}\le4M_0/\tau^2
 \end{aligned}
\end{equation}
for every coordinate vector $f$. In particular, $\norm{C_0^{-1}V_1}
\le2M_0v/\tau=2q/10^4<1$. For an edge $e$ from a terminal to $f$,
the contribution to the absolute value of the diagonal correction
is bounded by
\begin{equation}
 \begin{aligned}
 |e|^2\big|\ip{f}{((C_0+V_1)^{-1}-C_0^{-1})f}\big|
 &\le (2\tau)^2\norm{C_0^{-1}f}^2v
       \sum_{a\ge0}(2M_0v/\tau)^a\\
 &\le\frac{16M_0v}{1-2M_0v/\tau}
 =\frac{16q\tau}{10^4(1-2q/10^4)}<\frac{q\tau}{500}.
 \end{aligned}
\end{equation}
For the two interior endpoints $f,g$ on a path between successive
integers, $C_0^{-1}f$ and $C_0^{-1}g$ are supported on opposite
parities. Since $V_1$ is diagonal, $\ip{C_0^{-1}f}{V_1C_0^{-1}g}=0$.
Thus, the sum for the change in transmission starts at $a=1$.
Including the error at zero field, we find
\begin{equation}
 \begin{aligned}
 \left|S_{(j,o),(j+1,p)}-(-1)^{(l+1)/2}\tau\right|
 &\le\tau(e^{2q^2/10^4}-1)
          +16M_0v\sum_{a\ge1}(2M_0v/\tau)^a\\
 &\le\frac{4q^2\tau}{10^4}+\frac{q\tau}{500}\frac{2q}{10^4}
 <\frac{q^2\tau}{1000}.
 \end{aligned}
\end{equation}
There are at most four paths incident to each terminal, and no path
connects its two orientations at the same integer. For a neighboring
block, each entry after the change of basis is a signed sum of four
entries divided by two. Consequently,
\begin{equation}
 \begin{aligned}
 |N_{jj}|&\le v+4q\tau/500<q\tau/8,\\
 |N_{j,j+1}|&\ge2\tau-2q^2\tau/1000>\tau/2,\\
 |N_{j+1,j}|&\le2q^2\tau/1000<q^2\tau/8.
 \end{aligned}
\end{equation}
These are \eqref{e:tri} with $r=\tau$. Since $CD_0$ preserves terminals
and interiors separately, $S$ anticommutes with its terminal restriction.
Thus, for $w=\sum_j w_jp_j$ with $w_0=1$ and the first $D-1$ rows of
$Nw=0$ solved as in Section~\ref{s:stable}, we obtain $|w_j|\le q^j$ and
\begin{equation}
 \begin{aligned}
 \min_{\lambda\in\spec G}|\lambda|
 &\le\frac{\norm{G\mathcal L w}}{\norm{\mathcal L w}}
 \le\norm{S w}
 =|N_{D-1,D-1}w_{D-1}+N_{D-1,D-2}w_{D-2}|\\
 &\le(q\tau/8)q^{D-1}+(q^2\tau/8)q^{D-2}=\tau q^D/4 .
 \end{aligned}
\end{equation}
Nonzero eigenvalues occur in opposite pairs. Since $C$ pairs the basis
vectors without fixed points, the dimension is even, so zero has even
multiplicity as well. Restoring the subtracted constant translates both
levels by the same amount. Their separation is at most $\tau q^D/2$,
strictly less than $\tau q^{2^m}$ in either model.

It remains to estimate the probability of \eqref{e:closeness}. In the
first model, take $0\le h_i\le v/(8(m+1))$ on $\mathcal V$ and
$1-q^2/(10^4M_0)\le\xi_I\le1$ on the $m$ aligned pairs. Since
$|e|/\tau=\xi_I$ and $\norm V\le\sum_{i\in\mathcal V}|h_i|\le v$,
independence gives
\begin{equation}
 \PP(\gap H_n<\tau q^{2^m})
 \ge \left(\frac{v}{8(m+1)}\right)^{8(m+1)}
       \left(\frac{q^2}{10^4M_0}\right)^m .
\end{equation}

In the second model, impose, at every $i\in\mathcal V$,
\begin{equation}
 \left|\Gamma_i-\tfrac12\right|\le\frac{q^2}{2\cdot10^4M_0},
 \qquad |J_{i-1}|,|J_i|\le\tfrac14 .
\end{equation}
Then $|e|/\tau=2\Gamma_i$. Conditional on the bonds, require
\begin{equation}
 |h_i+J_{i-1}\sigma_{i-1}+J_i\sigma_{i+1}|\le\frac{v}{8(m+1)} .
\end{equation}
The center lies in $[-1/2,1/2]$. Thus, conditionally on the bonds,
the probability of the field restriction is
$\tfrac12\cdot2v/(8(m+1))$, and
\begin{equation}
 \norm V\le\sum_{i\in\mathcal V}
 |h_i+J_{i-1}\sigma_{i-1}+J_i\sigma_{i+1}|
 \le 8(m+1)\frac{v}{8(m+1)}=v .
\end{equation}
There are $16(m+1)$ distinct incident bonds, since no two variable
sites are consecutive. Each bond restriction has probability $1/4$.
Multiplying the probabilities, we obtain
\begin{equation}
 \PP(\gap\widehat H_n<\tau q^{2^m})
 \ge 4^{-16(m+1)}
   \left(\frac{q^2}{2\cdot10^4M_0}\frac{v}{8(m+1)}\right)^{8(m+1)} .
\end{equation}
If the $\Gamma_i$ are uniformly distributed on $[0,1]$, then the probability of each
transverse restriction doubles. To compare the two bounds, use $M_0\le51m$ and
$\tau\ge\gamma^{38}/4$ to obtain
\begin{equation}
 \begin{aligned}
 \log\frac{8(m+1)}v+\log\frac{2\cdot10^4M_0}{q^2}
 &=\log\frac{16\cdot10^8(m+1)M_0^2}{\tau q^3}\\
 &\le C+3\log m+38|\log\gamma|+3|\log q| .
 \end{aligned}
\end{equation}
In either model, the negative logarithm of the probability of the
imposed restrictions is bounded by $16(m+1)\log4$ plus $8(m+1)$
times the last bound. Thus, uniformly in the padding,
\begin{equation}\label{e:projprob}
 \PP\big(\text{\eqref{e:closeness} holds}\big)
 \ge \exp[-C m(1+\log m+|\log\gamma|+|\log q|)] .
\end{equation}
For \eqref{e:exp}, take $q=1/2$ and the smallest positive even $m$
with $2^m\log 2\ge u$. Then,
\begin{equation}
 \tau 2^{-2^m}\le e^{-u},\qquad
 m\le 2+\log_2(u/\log2),\qquad
 19(m+1)\le C\log(2+u).
\end{equation}
For $n\ge C\log(2+u)$, the cells fit in the box and the exponent in
\eqref{e:projprob} satisfies
\begin{equation}
 Cm(1+\log m+|\log\gamma|+\log2)
 \le C'\log(2+u)(1+|\log\gamma|+\log\log(3+u)).
\end{equation}
This proves \eqref{e:exp}. Finally, at fixed $m$ and $n=19(m+1)$, take
$q=(\e/\tau)^{1/2^m}\le1/2$. By \eqref{e:projprob}, the probability of a spacing less than $\e$ is
at least
\begin{equation}
 e^{-Cm(1+\log m+|\log\gamma|)}(\e/\tau)^{Cm/2^m}
 =c_{m,\gamma}\e^{Cm/2^m}.
\end{equation}
Given $\nu>0$, first take $m$ even with $Cm/2^m<\nu$ and then let
$\e\downarrow0$ at this fixed length. This contradicts \eqref{e:weak} for every finite prefactor.
This proves Theorem~\ref{t:single}. \qed

\clearpage
\subsection{Byte and path certificate}\label{a:paths}
Use the following order of symbols. Start with $E$, then $T(0),U(0),T(1),U(1)$.
For each $(d,c)$ in lexicographic order with $+1$ first and $0$ first, list
$F(d,c)$ followed by the four $H(d,b,c,z)$ in lexicographic order of $(b,z)$.
End with the eight $P(f,x,c)$ in lexicographic order. The positive bytes in
hexadecimal notation are
\begin{center}\ttfamily
4e 35 17 0d 3a 65 69 5c 06 41 7e 6a 24 12 60 52 75\\
54 2a 3e 6b 7c 40 26 0b 02 25 4c 34 4a 0e 3c 2d
\end{center}
The entries of the following table may be read in any order. Each item gives the
starting pair of bytes in hexadecimal, left byte first, then the sequence of
bit positions to flip, one hexadecimal digit per flip. Position zero is the
least significant bit of the right byte and position \texttt{f} the most
significant bit of the left byte. Include the bitwise complement of each path as
well. The last vertex is the other endpoint. This specifies all the nonzero
entries without reference to the search for the table.
\begin{center}
\small\ttfamily
\renewcommand{\arraystretch}{0.97}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}ll@{\hspace{2em}}ll@{}}
f165&5ef013a&cbd9&05ea9ac4e\\
f1c1&38239&fd8a&158c9ae6d\\
d27e&4c9bafe58&cb12&2b58f5ed908e8\\
f106&4ef606a&b38a&157edcbead76a\\
f18a&19568&fda3&2d9168e5b\\
f19a&09d581c3b&da41&63514bcfe8c08\\
d26b&341c79b69&fdad&24150\\
d2d9&0c54b&cbf4&0e292c45e\\
f141&6ef351c4c0a&fdd5&0d828354b\\
d2db&748d71238&da8a&2125a8d6e\\
f1ad&24839&fd65&38c9dbe05313f\\
f152&08517f69f&b365&5e09c31fd\\
f1ab&629e8513e&cb65&14502\\
f1a3&2196dc85b&b3a3&2169c5f9f\\
d283&2c51c0c3296b9&cbbf&3b457a1a8e678\\
d2bf&3c1694b59&dac1&321a19d3b\\
d281&4ca5edcae&b39a&05e1e9c39\\
f1d5&203757849&fd06&084c94d40be0f\\
d260&717cea98b0530465f&cb81&4bc5b\\
d212&2c0a8fb9e&b341&1e430bf69dc5b\\
d294&5c9bd902d&b365&14502\\
d295&3048d5b26f8bf&da96&654b821ca9e3c\\
d2f4&54c9bd90d&fd65&14502\\
f196&654943dc829b1d94d&cb7e&4bcd98f5c\\
cb83&25e10326b&cbad&304b352b1\\
da06&0bcef8c48&daab&62a85d13e\\
cb6b&7164e39ce&b3ad&2edc41be3ad1a\\
b352&0159ec76d&fd41&18d4c39b0e65f\\
da65&030b0cef185c8&fdc1&3d23b\\
b396&65321fc4f&daad&04521\\
b3c1&392c1e13d&cbdb&73bc1702d4d0b\\
fdab&6851c91a12e3d&da9a&0b38ca916e65c\\
da65&12450&b3ad&04521\\
fdad&38ca9e42d&da52&3a90d3175cb6c\\
fd52&059d9176b&dad5&20a3594db\\
daad&241a183de&b306&4e0bf9dcb\\
cb95&30542bc6b&b3d5&09ce2354d\\
b3ab&619e9dc5b2e3d&fd96&65e4f92bd1f38\\
daa3&2b81ca8689e5c&fd9a&3ef90b3d3f518\\
cb94&6b208e568&cb60&1b0489543406bdf5b\\
\end{tabular}
\end{center}

\end{document}